\documentclass[10pt]{amsart}
\IfFileExists{baskervald.sty}{\usepackage{baskervald}}{}
\usepackage[english]{babel}
\usepackage{url}
\usepackage[hmargin=3.3cm,vmargin=3.5cm]{geometry}
\usepackage{amsmath}

\usepackage[pdfusetitle,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Weil's Pairing and Determinant Lines at Split and Inert Primes in Quadratic Fields},
  pdfauthor={Adrian Diaconu}
}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage[shortlabels]{enumitem}
\usepackage{array,booktabs}
\usepackage{euscript}
\renewcommand{\mathcal}{\EuScript}
\swapnumbers
\theoremstyle{plain}
\makeatletter
\def\swappedhead#1#2#3{%
	\thmnumber{\@upn{\the\thm@headfont#2\@ifnotempty{#1}{.\kern.4em}}}%
	\thmname{#1}%
	\thmnote{ {\the\thm@notefont(#3)}}}
\makeatother
\newtheorem{thm}{Theorem}[subsection]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{examplex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}

\newtheorem{para}[thm]{}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbf Q}

\newcommand{\R}{\mathbf R}

\newcommand{\Z}{\mathbf Z}

\newcommand{\one}{\mathbf{1}}
\allowdisplaybreaks[2]
\title[Weil's pairing and determinant lines]{Weil's Pairing and Determinant Lines\texorpdfstring{\\}{ }at Split and Inert Primes in Quadratic Fields}
\author{Adrian Diaconu}
\address{School of Mathematics \\ University of Minnesota \\
127 Vincent Hall \\ 206 Church St.\ SE \\ Minneapolis MN 55455 \\ USA}
\email{cad@umn.edu}
\date{}

\usepackage{needspace}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip20\p@}{}{}
\patchcmd{\@setauthors}{\@topsep30\p@}{\@topsep20\p@}{}{}
\patchcmd{\section}{.7\linespacing\@plus\linespacing}
  {.58\linespacing\@plus.10\linespacing}{}{}
\patchcmd{\section}{.5\linespacing}{.4\linespacing}{}{}
\patchcmd{\subsection}{.5\linespacing\@plus.7\linespacing}
  {.44\linespacing\@plus.08\linespacing}{}{}
\def\thm@space@setup{%
  \thm@preskip=.44\baselineskip plus 1pt minus .5pt\relax
  \thm@postskip=\thm@preskip}
\apptocmd{\th@plain}{%
  \thm@headsep=.6em\relax
  \spaceskip=.38em plus .13em minus .035em\relax
  \mathsurround=.045em\relax
  \relpenalty=9500\relax \binoppenalty=9500\relax}{}{}
\apptocmd{\th@definition}{\thm@headsep=.6em\relax}{}{}
\makeatother
\pretocmd{\section}{\needspace{6\baselineskip}}{}{}
\pretocmd{\subsection}{\needspace{4\baselineskip}}{}{}
\usepackage{multicol}
\makeatletter
\newcommand{\contentsintwocolumns}{%
  \begingroup
  \setTrue{toc}%
  \par\removelastskip\vskip\z@skip
  \setlength{\columnsep}{2em}%
  {\centering\contentsnamefont\contentsname\par}\nobreak\vspace{-.5\linespacing}%
  \begin{multicols}{2}
  \makeatletter
  \@input{\jobname.toc}%
  \if@filesw
    \@xp\newwrite\csname tf@toc\endcsname
    \immediate\@xp\openout\csname tf@toc\endcsname \jobname.toc\relax
  \fi
  \global\@nobreakfalse
  \end{multicols}%
  \endgroup}
\makeatother
\begin{document}
\raggedbottom

\begin{abstract}
How much of Weil's pairing is needed to locate the zeros of the Dedekind zeta function of a quadratic field? For the field $\Q(\sqrt2)$ we start with one interval of length $\log 2$ and its translates. Averaging a differentiated theta series over one period of the units and normalizing gives a strictly positive function $r$. Replacing a test function $h$ by $h-r*h$ removes both of its degrees and preserves the pairing of any two translates. This is the counterpart of subtracting the two fiber classes from a graph of Frobenius. We recover the supremum of the distances of the non-trivial zeros from the critical line in two ways. The first uses the integral of the negative part of the pairing of the interval with a translate. The second uses only translations by logarithms of split primes. On successive blowups of the projective line over $\Z$ we compare the invariant and anti-invariant parts of a divisor class under inversion. We give bounds for individual zeros up to a prescribed height and express a further criterion in terms of successive restrictions of determinant lines. For a quadratic field of discriminant $D$, two restrictions of one determinant line give $(1\pm\chi_D(p^j))\log p$ at a prime power $p^j$. With the minus sign, the exponent at inert primes measures how far from the critical line the orders of $\zeta(s)$ and $L(s,\chi_D)$ can differ. A first moment rules out a zero to the right of the line shared by $\zeta(s)$ and every member of the family. We thus deduce the Riemann Hypothesis for $\zeta(s)$ and all quadratic Dirichlet $L$-functions from two-interval cases of an inequality of Baiying Liu.
\end{abstract}

\maketitle

\begingroup
\vspace{-12pt}
{\fontsize{8}{8.1}\selectfont\contentsintwocolumns\removelastskip\par}
\newpage
\endgroup

\section{Introduction}\label{sec:intro}

\noindent
The object of this paper is to determine how much of Weil's pairing has to be known in order to locate the zeros of the Dedekind zeta function of a quadratic field, and to express the answer by intersection numbers on an arithmetic surface. Unless otherwise specified, the zeros of a zeta function or of an $L$-function are its non-trivial zeros, those in the critical strip $0<\Re(s)<1$. The critical line is the line $\Re(s)=1/2$, and the Riemann Hypothesis for the function is the assertion that all these zeros lie on it. The arithmetic surfaces which occur are the projective line over $\Z$ and the surfaces obtained from it by successive blowups.

In Weil's proof of the Riemann Hypothesis for a curve over a finite field \cite{Weil48}, in the form obtained by Grothendieck \cite{Gro58} from the argument of Mattuck and Tate \cite{MT58}, subtracting the two fiber degrees of a graph of Frobenius accounts for the terms $1+q^n$ in the point count. The Hodge index theorem then bounds the intersection of the resulting class with the corresponding class of the diagonal. For a number field, Weil \cite{Weil52} wrote the explicit formulas of the theory of prime numbers as a distribution on the id\`ele class group, and he showed that the Riemann Hypothesis for the $L$-functions of the unitary Hecke characters of the field is equivalent to the positivity of the Hermitian form which this distribution defines. We call this form \emph{Weil's pairing}. Bombieri \cite[\S V]{Bombieri} asks explicitly about an index theorem which would give this positivity. We study both operations, the subtraction of the two degrees and the comparison which on a curve is given by the index theorem, for the field $\Q(\sqrt2)$. We then show how the comparison changes when we pass from one field to the family of all quadratic fields.

Our starting point is the intersection formula for Weil's pairing in \cite{D}. In \cite[Thms.~3.21 and~3.22]{D} the pairing attached to $\zeta(s)$, or to a primitive quadratic Dirichlet $L$-function, is represented by intersections on successive blowups of the projective line over $\Z$. There are two chains of exceptional curves, over zero and over infinity, and inversion, the map $Z\mapsto1/Z$ of the projective line, exchanges them.

On a single chain the pullback by $Z\mapsto Z^n$, divided by $\sqrt n$, takes the slope function attached to $h$ to the one attached to $\tau_{\log n}h$. Here $\tau_t h(u)=h(u-t)$. On either chain over $p$ we mark each component by a pair $(d,a)$. These are the orders along that component of $p$ and of the coordinate at the chosen point, $Z$ at zero and $1/Z$ at infinity. On a finite model we multiply the coefficient of each vertical component by $\sqrt{\log p}/d$ and interpolate the resulting values at $a/d$ by a piecewise affine function, constant beyond the last point. Its derivative is the \emph{slope function}. In the completion it may be any element of $L^2(0,\infty)$. For the single chain attached to $h$ it is $x^{-1/2}h(-\log x)$, as we explain in Proposition~\ref{prop:rvmodel} and~Corollary~\ref{cor:slope}.

In the representation of Weil's pairing the two chains carry different weights. Translation of $h$ by $\log n$ then acts by this normalized pullback multiplied by $n^\sigma$ on the first chain and by $n^{-\sigma}$ on the second, where $\Re(s)=1/2+\sigma$ is the line of integration in the explicit formula. When both arguments are translated by the same amount, the factors cancel in each of the two mixed terms. We give the formulas and explain the projection to a finite model in \S\S~\ref{par:translation} and~\ref{par:projection}. For a real, compactly supported function $h$ of bounded variation, and for $\eta$ the completed function of $\zeta(s)$ or of the $L$-function, the formula for the self-pairing is
\[
             \mathcal W_\eta(h,h)=-E\cdot\iota^*E
                 =\|E^+\|^2-\|E^-\|^2,\qquad
 E^\pm=\tfrac12(E\pm\iota^*E),\qquad \|E\|^2=-E\cdot E .
\]
Here $\mathcal W_\eta$ is Weil's pairing for $\eta$, and its value $\mathcal W_\eta(h,h)$ is the \emph{self-pairing} of $h$; the completed functions are recalled in \S~\ref{par:completions}. Further, $E$ is the class attached to $h$ for $\eta$, as in \S~\ref{par:inversionfamily}, $\iota$ is inversion, and the two components $E^+$ and $E^-$ are orthogonal for the negative of the intersection form. That form gives a squared length to each component. The component $E^+$ is invariant under inversion, and $E^-$ is anti-invariant. For each of these functions Weil's criterion asserts that its Riemann Hypothesis is equivalent to $\|E^-\|\le\|E^+\|$ for every class $E$ attached to a real test function. We prove the corresponding equivalence for the product in Corollary~\ref{cor:zwlsign}. The intersection form alone cannot give this comparison on the entire space, since a non-zero class with $\iota^*E=-E$ has $E^+=0$.

Can we recover the location of the zeros by intersecting the class of a single interval with its translates by logarithms of primes?

For $\Q(\sqrt2)$ we take the interval $[0,\log 2)$ and first change its representative so that both degrees vanish. In Proposition~\ref{prop:zwlbridge} we extend the intersection formula to the exponentially decreasing functions needed after this subtraction. The change commutes with translation, hence with the normalized pullbacks before projection. It then suffices to compare the lengths for the sum of this representative and one translate, at the logarithms of split primes alone. The growth exponent of the maximal positive excess of the anti-invariant squared length over the invariant one gives the supremum of the distances of the zeros from the critical line. The formulas \eqref{eq:introrate} and \eqref{eq:introsplit} below give this exponent. In Theorems~\ref{thm:introline}, \ref{thm:introapprox} and~\ref{thm:introwindow} we give further criteria using determinant lines and approximation by translates. No hypothesis on the zeros is needed to establish these results.

For the family we use two copies of the real line, one for each element of the Galois group. We put the interval on one copy and its translate on the other. At each odd power of an unramified prime the two restrictions of a single determinant line in Proposition~\ref{prop:zwpdet} distinguish the two Frobenius elements. At an even power their indices are independent of the splitting of the prime. In the mixed term, passing to the non-identity element changes the sum of the orders of vanishing of the two factors of the Dedekind zeta function into their difference. An intersection that depends only on the difference of two orders of vanishing cannot distinguish a common simple zero from a point at which neither function vanishes. We shall see how varying the field resolves this ambiguity.

\emph{Why begin with $\chi_8$?} This is the character of $\Q(\sqrt2)$. The two real embeddings of this field allow us to carry out the subtraction of the degrees explicitly. Since the class number is one, integration over one period of the units gives a sum over all non-zero integral ideals. The inequality $2\pi/\sqrt8>2$ gives the sign of each summand after differentiation for $u\ge0$. Reflection gives the sign for $u<0$. Moreover, $2$ is the only ramified prime. For $X\ge2$ its powers contribute exactly $(\log 2)/2$ to the sum $S(X)$ of \S~\ref{par:polarization}. We explain these facts in \S~\ref{par:thetasign} and~Lemma~\ref{lem:liuid}. The proof for the family in Sections~\ref{sec:fields} and~\ref{sec:inert} starts afresh. It uses neither the sign of this average nor a conclusion about the zeros for $\chi_8$.

\emph{The Riemann Hypothesis.} For $\zeta(s)$ and $L(s,\chi_8)$ the assertion is stated in Corollary~\ref{cor:intro} and proved in Section~\ref{subsec:proofintro}. For $\zeta(s)$ and all quadratic Dirichlet $L$-functions it is stated in Theorem~\ref{thm:introfamily} and proved in Section~\ref{subsec:allfields}. In each case we specify the two-interval instances of Liu's inequality \cite[Thm.~2.1]{Liu} from which we deduce the assertion. This is where the arithmetic bound on the signed intersection enters. The ordinary intersection inequality on the exceptional curves gives a squared length to each component separately. It does not order the two lengths. We use neither the conclusion about the zeros in \cite[Thm.~1.12]{D} nor any statement about zeros in \cite{Liu}.

Two calculations enter the proofs. At the finite places, that is, at the primes, we obtain successive sublattices of a determinant line. At the real places we use translates of a positive function obtained from the units. The identity \eqref{eq:link} in Proposition~\ref{prop:link} relates these calculations. We first state our results, in the order in which they are proved, and then describe the ideas of the proofs.

\subsection{Summary of results}\label{intro:results}

We introduce the field, the pairing and the interval which are used throughout the paper, and we state our five main results.

\begin{para}\label{intro:field}
\emph{The field.} Let $K=\Q(\sqrt2)$, with ring of integers $\mathcal O=\Z[\sqrt2]$ and discriminant eight. We use both real embeddings of $K$, given by $\sqrt2\mapsto\sqrt2$ and $\sqrt2\mapsto-\sqrt2$; they are the two real places of $K$. The character $\chi_8$ vanishes on even integers and has values $1,-1,-1,1$ on $1,3,5,7$ modulo eight. An odd prime $p$ splits in $K$ if $\chi_8(p)=1$ and is inert if $\chi_8(p)=-1$: indeed $Z^2-2$ has two distinct roots or no root modulo $p$, respectively, by the supplementary law for $2$. The prime $2$ ramifies. Multiplication of the Euler factors gives
\[
           \zeta_K(s)=\zeta(s)L(s,\chi_8).
\]
In Sections~\ref{sec:intro} to~\ref{sec:liu} we let $\rho$ run over the non-trivial zeros of this product, each repeated according to its multiplicity; thus a common zero of the two factors is counted with the sum of its two multiplicities.
\end{para}

\begin{para}\label{intro:pairing}
\emph{Weil's pairing.} For real test functions $h,l$ in the class specified in \S~\ref{par:tests} put
\[
 \Phi_h(s)=\int_\R h(u)e^{(s-1/2)u}\,du,\qquad
 \mathcal W_K(h,l)=\sum_\rho\Phi_h(\rho)\Phi_l(1-\rho).
\]
On real test functions of compact support this agrees with the sum of the two Weil pairings in \cite{D}, for $\zeta(s)$ and $L(s,\chi_8)$. Here we also need functions of unbounded support. The class consists of the real functions $h$ of bounded variation for which $|h(u)|\,du$ and the total variation of the measure $dh$ are integrable against $e^{a|u|}$ for some $a>1/2$; it contains the characteristic functions of bounded intervals, and the series converges absolutely for all $h,l$ in it. If all the zeros $\rho$ lie on the critical line, then $\Phi_h(1-\rho)=\overline{\Phi_h(\rho)}$ and $\mathcal W_K(h,h)\ge0$ for every test function $h$; the converse, which is Weil's criterion \cite{Weil52} in the present setting, is contained in Corollary~\ref{cor:zwlsign}. We call $\Phi_h(1),\Phi_h(0)$ the two \emph{degrees} of $h$, and $\Phi_h$ itself the \emph{transform} of $h$. Write $\tau_t h(u)=h(u-t)$ for the translate of $h$ by a real number $t$.
\end{para}

\begin{para}\label{intro:interval}
\emph{One interval.} We set
\begin{equation}\label{eq:test}
 L=\log2,\qquad f(u)=e^{-u/2}\one_{[0,L)}(u),\qquad
 C(t)=\mathcal W_K(\tau_t f,f).
\end{equation}
We refer to the function $f$ as the \emph{interval}. The corresponding interval in the coordinate $e^{-u}$ is $(1/2,1]$. Its successive dilates by powers of two partition the positive half-line up to endpoints, and this accounts for a particularly simple contribution from the ramified prime. The function $C$ is real, even and continuous. We shall see in \S~\ref{par:pairingprops} that
\[
 C(t)=\sum_\rho K_0(\rho)e^{(\rho-1/2)t},\qquad
 K_0(s)=\Phi_f(s)\Phi_f(1-s)=\frac{1-2^{s-1}}{1-s}\,\frac{1-2^{-s}}{s},
\]
and that the weight $K_0$ has no zero in the open critical strip. Thus every zero contributes to $C$, and a zero to the right of the critical line contributes a term which grows exponentially with $t$. We call $C(t)$ the \emph{mixed pairing} of the interval with its translate by $t$.
\end{para}

\begin{para}\label{intro:degrees}
\emph{The subtraction of the two degrees.} Multiplication by the fundamental unit $1+\sqrt2$, which together with $-1$ generates the group of units of $\mathcal O$, expands one absolute value of an element of $K$ and contracts the other by the same factor. Multiplying the mean of a differentiated Gaussian lattice sum over a period of this action by $e^{u/2}$ gives the function $r$ in Theorem~\ref{thm:zwddegrees}. It is strictly positive and even, has both degrees equal to one, and has transform zero at every $\rho$; more precisely, $\Phi_r(s)$ is a constant multiple of the completed zeta function of $K$, the entire function $\Xi_K$ of Theorem~\ref{thm:zwddegrees}. Put
\[
 g=f-r*f,\qquad (r*f)(u)=\int_\R r(v) f(u-v)\,dv .
\]
Since convolution multiplies transforms, $\Phi_g(1)=\Phi_g(0)=0$ and $\Phi_g(\rho)=\Phi_f(\rho)$. In particular
\[
              \mathcal W_K(\tau_tg,\tau_vg)=C(t-v)\qquad(t,v\in\R).
\]
Thus the self-pairing of $g+\tau_tg$ is $2C(0)+2C(t)$. This is the quantity whose sign we shall study. On the square of a curve the corresponding operation is the subtraction of the classes of the two fibers from the graph of a power of Frobenius; see \S~\ref{par:curve}. We shall also see, in Corollary~\ref{cor:zwdRH}, that the Riemann Hypothesis for $\zeta(s)$ and $L(s,\chi_8)$ is equivalent to a bound on one side only: for every $\epsilon>0$ the function $C(t)e^{-\epsilon t}$ is bounded below on $t\ge0$.
\end{para}

\begin{para}\label{intro:detlines}
\emph{Determinant lines.} To compare self-pairings we repeatedly replace a test function $h$ by two test functions $Ph,Qh$. Set $b=3/5$ and put
\[
 Ph(u)=\int_0^\infty b e^{-bv}h(u-v)\,dv,\qquad Qh=h-Ph,\qquad
 h_{n,j}=\binom nj^{1/2}P^jQ^{n-j}g .
\]
The sum of the two new self-pairings is the original self-pairing. The binomial coefficient counts the orders in which the $j$ applications of $P$ and the $n-j$ applications of $Q$ can occur. With $R_h(v)=\int_\R h(u)h(u+v)\,du$ consider
\begin{equation}\label{eq:zweprime}
 D_{n,j}=2\sum_{\substack{\exp(\sqrt n)<p\le\exp(140n)\\
                               \chi_8(p)=1}}
              \frac{\log p}{\sqrt p}R_{h_{n,j}}(\log p).
\end{equation}
Here $p$ runs over primes. For a free $\Z$-module of rank $d$, the determinant line is its $d$-th exterior power. A sublattice of finite index induces a sublattice of the same index on this line. In Section~\ref{sec:geometry} the factor $2\log p$ is half the logarithm of such an index in rank four, for the sublattice given by what we call the restriction at $p$. On a single chain, $R_h(\log p)$ is the negative of the intersection of the class with slope function $x^{-1/2}h(-\log x)$ with its normalized pullback by $Z\mapsto Z^p$. We call $D_{n,j}$ a \emph{determinant degree}; it is a limit of normalized differences $(\log I^+-\log I^-)/(2l)$, where $I^\pm$ are the indices of two sublattices of the same determinant line and $l$ clears the denominators of the approximating weights. See \S\S~\ref{par:kernels} and~\ref{par:finiteindices}. For fixed $n$ the numbers $D_{n,j}$, $0\le j\le n$, form the $n$-th \emph{row}, and each of them is an \emph{entry} of this row. The constant $140$ is chosen only to make the discarded tail exponentially small. Write $x_+=\max(x,0)$.
\end{para}

Our first result is a criterion for the Riemann Hypothesis for $\zeta_K$ in which at most $m(m-1)$ entries of the $n$-th row are used.

\begin{thm}\label{thm:introline}
Let $m=m(n)\ge2$ be integers tending to infinity with $m^2=o(n)$. For all sufficiently large $n$ take $\mathcal J_n$ to consist of the $m$ consecutive integers beginning at $\lfloor nc/m\rfloor$ for each integer $c$ with $1\le c<m$. Then
\[
 \lim_{n\to\infty}\frac1n
       \log\left(1+\max_{j\in\mathcal J_n}(D_{n,j})_+\right)
 =\log\sup_\rho\frac{b^2+|\rho-1/2|^2}{|b^2-(\rho-1/2)^2|}.
\]
The right hand side is zero precisely when every $\rho$ is on the critical line.
\end{thm}

In particular the number of entries inspected in each row can grow as slowly as desired. A bound by $e^{o(n)}$ for their positive parts on one unbounded sequence of rows suffices for the Riemann Hypothesis for $\zeta_K$. The proof in Section~\ref{sec:split} explains the use of adjacent entries. Suppose there is a zero off the critical line. After grouping $\rho$ with $1-\rho$, we find an interval of values of $j/n$ on which two conjugate terms dominate and their absolute values grow exponentially. Their sum may be small at one index. Among a bounded number of consecutive indices in this interval there is one for which their sum is negative and exponentially large in absolute value.

\begin{para}\label{intro:approx}
\emph{The approximation at infinity.} For a complex measure $\nu$ on $\R$ let $|\nu|$ denote its total variation, and put $\|\nu\|_*=\int e^{|u|/2}\,d|\nu|(u)$. When this integral is finite we call $\|\nu\|_*$ the \emph{weighted norm} of $\nu$. The weight is the larger of the two weights giving the degrees. Denote the Dirac measure at zero by $\delta_0$. Let
\[
 B(u)=\tfrac b2 e^{-b|u|},\quad
 \mu_\alpha=\delta_0+(e^{i\alpha}-1)B(u)\,du,\quad
 w(v)=\frac{b^2}{b^2-v^2}.
\]
Here $\alpha$ is a real number, which we call the \emph{angle}, and we write $\mu_\alpha^{*k}$ for the $k$-th convolution power of $\mu_\alpha$, that is, for the convolution of $k$ copies of this measure. Applying $P$ to both arguments of the pairing convolves the function of their relative displacement with $B$. Applying $Q$ to both convolves it with $\delta_0-B$. By Proposition~\ref{prop:link}, integration of $C$ against $\mu_\alpha^{*k}$ therefore gives the sum of the self-pairings $\mathcal W_K(h_{k,j},h_{k,j})$ with coefficients $e^{ij\alpha}$. It is $-2D_{k,j}$ that approximates each self-pairing. In Lemma~\ref{lem:cut} we bound the sum of the absolute errors over the whole row. Subtracting a finite linear combination of translates of $r$ leaves the integral of the convolution power against $C$ unchanged, since the integral of every translate of $C$ against $r$ is zero.

\needspace{6\baselineskip}
The question is how small a norm we can obtain in this way. The following theorem answers it up to a factor $\exp(O(\log^2N))$, where $N=2+k\alpha$.
\end{para}

\begin{thm}\label{thm:introapprox}
Let $0<\alpha<1$, $k\ge1$ an integer, $N=2+k\alpha$, and $M_\alpha=\max(1,\sup_\rho|1+(e^{i\alpha}-1)w(\rho-1/2)|)$. Then
\[
 M_\alpha^k\le
 \inf_{c_l,a_l}\left\|\mu_\alpha^{*k}-\sum_l c_l\tau_{a_l}r\right\|_*
          \le M_\alpha^k\exp(O(\log^2 N)),
\]
where the infimum is over finite sums with complex coefficients $c_l$ and real translations $a_l$. There is a sum satisfying the upper estimate with $O(N^2)$ terms and $|a_l|\ll N$.
\end{thm}

The lower bound comes from the Dirac measure $\delta_0$, which occurs in $\mu_\alpha^{*k}$ with coefficient one, and from the values of the transform at the zeros. For the upper bound we must divide by a function with two gamma factors, each exponentially small at large imaginary part. A second use of the average over the units gives the same exponential decay in the numerator. The coefficients can be calculated from integrals on a line of absolute convergence of the Euler product, so that the sum is specified without locating any zero.

\begin{para}\label{intro:sign}
\emph{What one sign measures.} The same integral kernel that gives the upper bound also counts zeros in a disk by integration against the mixed pairing. One consequence, proved in Theorem~\ref{thm:zwicount}, is the equality
\begin{equation}\label{eq:introrate}
  \lim_{T\to\infty}\frac1T
   \log\left(1+\int_0^T(-C(t))_+\,dt\right)
                    =\sup_\rho|\Re(\rho)-1/2|.
\end{equation}
More precisely, for all sufficiently large $T$ and each zero with $|\Im(\rho)|\le T$ we prove
\[
 T|\Re(\rho)-1/2|\le
  \log\left(1+\int_0^T(-C(t))_+\,dt\right)+O(\log^2(2+T)).
\]
Thus the integral of the negative part of the mixed pairing over a finite interval bounds the distance from the critical line of every zero up to the corresponding height; here the \emph{height} of a zero $\rho$ is $|\Im(\rho)|$. In the contour integral of Lemma~\ref{lem:zwiinteger} we divide by $K_0(1/2+v)(e^{vt}+e^{-vt})$, with $K_0$ as in \S~\ref{intro:interval}. Each enclosed zero then contributes its multiplicity, whatever the distances between the zeros.
\end{para}

Combined with Theorem~\ref{thm:introapprox}, this estimate relates the approximation by translates to one sign of the mixed pairing on a finite interval. The result is as follows.

\begin{thm}\label{thm:introwindow}
For some fixed $A_1,A_2>0$, put $T_\alpha=A_2\alpha^{-1}\log^2(2/\alpha)$. For sufficiently small $\alpha>0$, if
\[
       \int_0^{T_\alpha}(-C(t))_+\,dt\le\exp\big(\log^2(2/\alpha)\big),
\]
then for every integer $k\ge A_1\alpha^{-2}\log^2(2/\alpha)$ one can choose a finite sum as in Theorem~\ref{thm:introapprox} with
\begin{equation}\label{eq:zwftangent}
      \left\|\mu_\alpha^{*k}-\sum_l c_l\,\tau_{a_l}r\right\|_*
                                       <e^{k\alpha^2}.
\end{equation}
Conversely, if \eqref{eq:zwftangent} holds along any sequence $\alpha\downarrow0$, with $k$ allowed to depend on $\alpha$, then all the zeros $\rho$ lie on the critical line and
\[
               \liminf\frac{k\alpha^2}{\log(1/\alpha)}
                         \ge\frac16 .
\]
\end{thm}

\begin{para}\label{intro:split}
\emph{Split primes.} The passage from all real $t$ to a discrete set of translates is made in Corollary~\ref{cor:splitprimes}. For $y>0$ let $k(y)$ be the function which is equal to $1-1/(2y)$ on $[1/2,1]$, to $1/y-1/2$ on $[1,2]$ and to zero elsewhere, and for $X,Y\ge2$ put
\[
 S_1(X)=2\sum_{\chi_8(p)=1} k(p/X)\log p,\qquad
 M(Y)=\max_{\substack{p\le Y\\ \chi_8(p)=1}}
        \left(\frac{S_1(p)-\kappa p}{\sqrt p}\right)_+ ,\qquad \kappa=\tfrac12\log2,
\]
where $p$ runs over primes and the maximum is zero if there is no split prime up to $Y$. By the explicit formula, $-C(\log X)$ differs from $(S_1(X)-\kappa X)/\sqrt X$ by a bounded non-negative quantity. We prove in Corollary~\ref{cor:splitprimes} that
\begin{equation}\label{eq:introsplit}
 \lim_{Y\to\infty}\frac{\log(1+M(Y))}{\log Y}=\sup_\rho|\Re(\rho)-1/2| .
\end{equation}
Thus the supremum is determined by the values of a sum over split primes at the split primes themselves. The reason for the choice of split primes is elementary. As a function of $X=e^t$, the contribution of the first power of a split prime $p$ is piecewise linear, and its slope decreases only at $X=p$. Between successive split primes a comparison with a chord therefore gives an upper bound from the two endpoint values. In Corollary~\ref{cor:zwlsign} the same exponent is expressed by the two components under inversion of the classes attached to $g+\tau_{\log p}g$. We take the positive part of the excess of the squared length of the anti-invariant component over that of the invariant component, and then its maximum over split primes $p\le Y$. Here and below, by the \emph{growth exponent} of a non-negative quantity $\varphi(Y)$ we mean the limit of $\log(1+\varphi(Y))/\log Y$ as $Y\to\infty$, as in \eqref{eq:introsplit} for $\varphi=M$; in Corollary~\ref{cor:inertgrowth} the limit is replaced by an upper limit.
\end{para}

\begin{para}\label{intro:liu}
\emph{The interval inequality of Liu.} The arithmetic inequality which we use is \cite[Thm.~2.1]{Liu}; it is stated there for every finite Galois extension of $\Q$. We recall it for a quadratic field, which is the only case used in this paper. Let $D\ne1$ be a fundamental discriminant, that is, the discriminant of a quadratic field, $K_D=\Q(\sqrt D)$, and $\chi_D$ the primitive quadratic character attached to $K_D$. We identify the two elements of $\operatorname{Gal}(K_D/\Q)$ with $1,-1$. Fix a real number $B$, the \emph{cutoff}, at least as large as every prime dividing $D$. Suppose given finitely many intervals $[t_i,t_i+b_i)$ with $t_i\ge0$ and $b_i>0$, each with a group element $\tau_i\in\{1,-1\}$ and a height $n_i\ge0$, such that the intervals with the same group element are pairwise disjoint. We call $t_i$ the \emph{start} and $b_i$ the \emph{width} of the $i$-th interval, and we say that this interval lies on the \emph{component} indexed by $\tau_i$; the component of $1$ is the identity component. For $\tau=\pm1$ put $h_\tau=\sum_{\tau_i=\tau}n_i\one_{[t_i,t_i+b_i)}$, and
\begin{align*}
 \mathcal P&=\sum_{\substack{q>B\\ j\ge1}}(\log q)\sum_{\tau=\pm1}
       \int_\R h_\tau(u-j\log q)\,h_{\chi_D(q)^j\tau}(u)\,e^{-u}\,du,\\
 \mathcal M&=\tfrac12\left(\sum_{\tau=\pm1}\int_\R h_\tau(u)\,du\right)
           \left(\sum_{\tau=\pm1}\int_\R h_\tau(u)e^{-u}\,du\right),
\end{align*}
where $q$ runs over primes. Liu's inequality is
\begin{equation}\label{eq:introliu}
 \mathcal P-\mathcal M\le\sum_i n_i^2e^{-t_i}\,C_D(b_i),
\end{equation}
where
\[
 C_D(b)=\frac{1-e^{-b}}{2}\left(\frac{\log|D|}{2}-\gamma_E-\log(2\pi)-\log(1-e^{-b})+\frac{b}{e^b-1}\right)
\]
and $\gamma_E$ denotes Euler's constant. For $q>B$ the translate by $j\log q$ of an interval on the component $\tau$ contributes to $\mathcal P$ through its overlap with intervals on the component $\chi_D(q)^j\tau$. Each overlap is integrated against $e^{-u}\,du$ and multiplied by the two heights and by $\log q$. Thus $\mathcal M$ is half the product of the two degrees of the function $e^{-u/2}(h_1+h_{-1})$. For the deductions about zeros, we shall need \eqref{eq:introliu} only for two intervals of width $L=\log2$ which start at $0$ and at $\log p$ for a prime $p$, with the heights $1$ and $\sqrt p$. For these heights the two terms on the right of \eqref{eq:introliu} are equal, and the inequality reads $\mathcal P-\mathcal M\le2C_D(L)$. We refer to these as the \emph{two-interval cases}. For $K=K_8$ we take the cutoff $B=2$. With these conventions our first deduction about the zeros reads as follows.
\end{para}

\begin{cor}\label{cor:intro}
Assume the interval inequality \eqref{eq:introliu} of \cite[Thm.~2.1]{Liu} for $K/\Q$ with cutoff $2$, only on the identity component and for the intervals
\[
      [0,L),\quad [\log p,\log p+L)
       \qquad\text{of respective heights}\qquad 1,\sqrt p,
\]
where $p$ runs over the split rational primes. Then the Riemann Hypothesis holds for $\zeta(s)$ and $L(s,\chi_8)$, and
\[
      |C(t)|\le C(0)=3\log3-\tfrac32\log2-\log\pi-\gamma_E
               \quad(t\in\R).
\]
\end{cor}

Here ``only on the identity component'' means that both intervals carry the group element $1$. In the notation of \S~\ref{intro:split}, the inequality assumed in Corollary~\ref{cor:intro} gives an upper bound for $S_1(p)-\frac12p\log2$ by a constant multiple of $\sqrt p$ at every split prime $p$; see the proof in Section~\ref{subsec:proofintro}.

\begin{para}\label{intro:family}
\emph{Varying the field.} For a separable double cover of smooth curves over a finite field one can compare the diagonal with the graph of Frobenius or with the graph of Frobenius followed by the covering involution. In the latter count the roles of split and inert points are interchanged at the first power. Over a quadratic field the corresponding change replaces the sum of the two Weil pairings, for $\zeta(s)$ and for $L(s,\chi_D)$, by their difference in the mixed term, the term of the explicit formula which involves both intervals. This has a consequence for the family, which is the last of our main results.
\end{para}

\begin{thm}\label{thm:introfamily}
For each quadratic field $K_D=\Q(\sqrt D)$ of discriminant $D$, assume the interval inequality \eqref{eq:introliu} of \cite[Thm.~2.1]{Liu} for all sufficiently large rational primes $p$ inert in $K_D$, with the two intervals placed as follows.
\[
\begin{array}{ccl}
 \text{Group element}&\text{Interval}&\text{Height}\\[2pt]
 \hline
 \text{identity}\rule{0pt}{2.6ex} &[0,\log 2)&1\\
 \text{non-identity}&[\log p,\log p+\log 2)&\sqrt p
\end{array}
\]
The cutoff may be fixed separately for each field at any integer at least two and at least as large as every ramified prime. Then the Riemann Hypothesis holds for $\zeta(s)$ and every quadratic Dirichlet $L$-function. For $\zeta$ and each primitive quadratic Dirichlet $L$-function, Weil's Hermitian pairing, defined in \S~\ref{par:hermitian}, is positive semidefinite on compactly supported complex functions of bounded variation.
\end{thm}

In fact, for each field it suffices to bound the difference between the prime sum $\mathcal P$ and half the product of the two degrees from above by a constant, as in \eqref{eq:inertweak}. The constant may depend on the field. For a fixed field this bound holds if and only if $\zeta(s)$ and $L(s,\chi_D)$ have the same zeros, with the same multiplicities, in $1/2<\Re(s)<1$; this is Theorem~\ref{thm:orders}. More generally, Corollary~\ref{cor:inertgrowth} gives the exact growth exponent of the positive part of the difference in terms of the zeros whose multiplicities differ. The same exponent measures the excess of the squared length of the anti-invariant component over that of the invariant component under inversion. One may even omit all powers of exponent at least two in this growth formula. Thus both the primes entering the sum and the primes at which it is evaluated may be required to be inert.

If the bound holds in every field, a zero of $\zeta$ to the right of the critical line would be shared by every primitive quadratic $L$-function. We exclude this by computing a first moment at the proposed zero, in Lemma~\ref{lem:zwrmoment}. In particular we need neither a positive average over the units of an arbitrary field nor a preliminary exclusion of real zeros of its $L$-function. As we explain in \S~\ref{par:familygrowth}, taking the supremum of the individual growth exponents recovers the supremum of the distances from the critical line of the zeros in the entire family, including the zeros of $\zeta$.

\subsection{Outline of the argument}\label{intro:outline}

We describe the main ideas of the proofs, and at the end of the subsection the organization of the paper.

\begin{para}
\emph{The positive function.} The function $r$ of Theorem~\ref{thm:zwddegrees} is obtained from the theta functions of the lattice of integers of $K$ in $\R^2$, for the quadratic forms $e^tx_1^2+e^{-t}x_2^2$. Multiplication by the fundamental unit translates $t$ by $b_0=2\log(1+\sqrt2)$, and we integrate over one period. By Poisson summation the resulting function $A(u)$, with the contribution of the zero lattice point removed and $u$ equal to the logarithm of the id\`ele norm, satisfies a reflection formula, in which the two degrees appear through the functions $1$ and $e^{-u}$. The operator $d^2/du^2+d/du$ annihilates these two functions, and it takes a Gaussian $e^{-z}$ of our family to $z(z-2)e^{-z}$. Every non-zero element of the lattice gives $z\ge2\pi/\sqrt8>2$ when $u\ge0$; hence the result is strictly positive, and this numerical inequality is where the discriminant eight enters the argument for the sign. The transform of the function so obtained is computed by unfolding the integral over the period, as in Hecke's proof of the functional equation of $\zeta_K$; see \cite[Ch.~VII, \S5]{Neu}.
\end{para}

\begin{para}
\emph{One sign.} The function $r$ is positive, and its transform vanishes at every zero; hence $\int_\R C(t+u)r(u)\,du=0$ for every real $t$. It follows that the positive and negative parts of $C$ have the same integral against every translate of $r$, so that a lower bound for $C$ gives an upper bound for the integral of $|C|$ over an interval of length one. For $\Re(z)>1/2$ the Laplace transform $\int_0^\infty C(t)e^{-zt}\,dt$ is given by the series $\sum_\rho K_0(\rho)/(z-(\rho-1/2))$, and $K_0(\rho)\ne0$. A zero to the right of the critical line therefore gives a pole in the half-plane $\Re(z)>0$, which is incompatible with a lower bound $C(t)\ge-B_\epsilon e^{\epsilon t}$ for every $\epsilon>0$. This is the criterion of Corollary~\ref{cor:zwdRH}. The quantitative form \eqref{eq:introrate} requires more: we integrate $C$ against a kernel $J_v$, depending on a complex parameter $v$, whose bilateral Laplace transform at $\rho-1/2$ is $1/(v-(\rho-1/2))+1/(v+(\rho-1/2))$, and, after division by the denominator in \eqref{eq:zwiinteger}, we integrate in $v$ around a small circle centered at $\rho-1/2$ for a zero $\rho$ to the right of the critical line. The kernel is constructed from $r$ in Lemma~\ref{lem:zwhkernel}, and it decreases doubly exponentially; this allows us to use the values of $C$ on a finite interval only.
\end{para}

\begin{para}
\emph{The explicit formula and the split primes.} We apply the explicit formula, in the form recalled in \cite{BF}, to the sum of the interval and its translate by $t=\log X$, and we subtract the two diagonal terms. The prime sum for the self-pairing of the interval vanishes. For $X\ge2$ we obtain $C(\log X)$ as a finite sum over the prime powers between $X/2$ and $2X$, together with elementary terms from the two degrees and from the two real places; this is Proposition~\ref{prop:mixed}. In the prime sum $S(X)$ of \S~\ref{par:polarization}, before division by $\sqrt X$, the powers of two and the higher powers of odd primes contribute a non-negative quantity of order $O(\sqrt X)$. The inert primes do not contribute at the first power. What remains is the sum $S_1(X)$ of \S~\ref{intro:split}. As a function of $X$ it is piecewise linear, and between two consecutive split primes it is convex. An upper bound of the form $\frac12X\log2+A\sqrt X$, with $A\ge0$, at the split primes therefore holds for every $X\ge2$. The bounding function is concave, and we may adjoin the left endpoint $2$ since $S_1(2)=0$. Together with the criterion of Corollary~\ref{cor:zwdRH} this proves Corollary~\ref{cor:intro}, and together with \eqref{eq:introrate} it proves \eqref{eq:introsplit}.
\end{para}

\begin{para}
\emph{Rows of determinant degrees.} The operators $P$ and $Q$ of \S~\ref{intro:detlines} are convolution operators, and $h\mapsto(Ph,Qh)$ is an isometry of $L^2(\R)$ into the direct sum of two copies of this space. On the curve the corresponding operators are $(1\pm S)/2$, where $S$ is the shift induced by Frobenius on the classes $v_j$ of \S~\ref{par:curve}. After $n$ steps the self-pairing of $g$ is the sum of the self-pairings $H_{n,j}$ of the functions $h_{n,j}$, and
\[
 H_{n,j}=\binom nj\sum_\rho K_0(\rho)\,w_\rho^j(1-w_\rho)^{n-j},\qquad w_\rho=\frac{b^2}{b^2-(\rho-1/2)^2}.
\]
The number $w_\rho$ lies in the interval $[0,1]$ if $\rho$ is on the critical line, and the contribution of this zero is then non-negative. There is no real zero by Theorem~\ref{thm:zwddegrees}. Thus a zero off the line gives a non-real $w_\rho$ with $|w_\rho|+|1-w_\rho|>1$. We first combine reflected zeros, which have the same $w_\rho$ and the same weight. Near a suitable proportion $j/n$ a single conjugate pair of values $w,\bar w$ dominates the other terms in absolute size. Increasing $j$ by one changes the argument of the term for $w$ by $\arg(w/(1-w))$. Within a bounded number of steps we can therefore make the sum of the two dominant terms negative and of exponential size. By the explicit formula, $-H_{n,j}$ differs from twice the determinant degree $D_{n,j}$ by at most $e^{o(n)}$, uniformly in $j$. This gives Theorem~\ref{thm:introline}.
\end{para}

\begin{para}
\emph{The approximation by translates.} The transform of $\mu_\alpha^{*k}$ is the $k$-th power of $1+(e^{i\alpha}-1)w$. By inversion we express the density of $\mu_\alpha^{*k}-\delta_0$ as a weighted integral of $e^{-v|u|}$ along a vertical line on which the Euler product converges absolutely. We estimate the two tails separately. On the central segment we use \eqref{eq:zwhkernel} to write $e^{-v|u|}$ as the sum of $J_v(u)$ and a convolution with $r$. The convolution gives an integral of translates of $r$. We move the contour only for the term containing $J_v$. On the arcs surrounding the zeros the power is bounded by $M_\alpha^k$ up to the factor in Theorem~\ref{thm:introapprox}. In the opposite direction, a sequence of approximations satisfying \eqref{eq:zwftangent} first places every zero on the critical line. If $k$ is too small, the density of these zeros then makes the Fourier transform of the remaining measure approximate an oscillating exponential on a long interval. An estimate for the resulting oscillatory integral contradicts the bound for the total variation. This gives the lower bound for the number of powers in Theorem~\ref{thm:introwindow}.
\end{para}

\begin{para}
\emph{The family.} For the field $K_D$ we place the interval on the identity component and its translate on the other component. The mixed term of the explicit formula is then
\[
 C_{D,-}(t)=\sum_{\xi(\rho)=0}K_0(\rho)e^{(\rho-1/2)t}-\sum_{\xi_D(\rho)=0}K_0(\rho)e^{(\rho-1/2)t},
\]
where the sums are over the zeros of the completed functions $\xi$ of $\zeta(s)$ and $\xi_D$ of $L(s,\chi_D)$. Among the unramified primes only the inert ones contribute to it at the first power, and the interpolation used for split primes in Corollary~\ref{cor:splitprimes} applies to them. Suppose that $C_{D,-}$ is bounded below. Choose $A>0$ so that $A+C_{D,-}$ is non-negative. Its Laplace transform differs from that of $C_{D,-}$ by $A/z$. If its abscissa of convergence were positive, Landau's argument would give a pole at that real point. Such a pole could come only from a real zero of $L(s,\chi_D)$, and its residue would be negative. The transform would then tend to $-\infty$ as the real argument decreased to the abscissa, contradicting non-negativity. Thus the transform of $C_{D,-}$ is holomorphic in $\Re(z)>0$, and the two functions have the same zeros with the same multiplicities to the right of the critical line. Finally, the average over odd $m$ of the Dirichlet $L$-functions of the characters $(8m/\,\cdot\,)$, at a fixed point $s$ with $1/2<\Re(s)<1$, has a non-zero limit, so that the zeros of $\zeta(s)$ in this region cannot be zeros of all these functions.
\end{para}

\begin{para}\label{intro:organization}
\emph{Organization of the paper.} We recall the two fiber degrees in Section~\ref{sec:zwdstart} and remove their arithmetic counterparts in Section~\ref{sec:theta}. In Section~\ref{sec:geometry} we extend the intersection formula of \cite{D} to the test functions needed here. The determinant calculation in that section leads to the sparse set of degrees in Section~\ref{sec:split}. In Section~\ref{sec:zwhstart} we construct the finite sum of Theorem~\ref{thm:introapprox}. In Sections~\ref{sec:zwistart} and~\ref{sec:zwkstart} we prove the two parts of Theorem~\ref{thm:introwindow}. The mixed pairing is expressed by primes in Section~\ref{sec:liu}, where Corollary~\ref{cor:intro} is proved, and the family of all quadratic fields is treated in Sections~\ref{sec:fields} and~\ref{sec:inert}.

The reader interested first in the sign can pass from Sections~\ref{sec:theta} and~\ref{sec:geometry} to Section~\ref{sec:liu}. The interpolation between split primes and the one-sided criterion of Corollary~\ref{cor:zwdRH} suffice for Corollary~\ref{cor:intro}. The estimates of Section~\ref{sec:zwistart} are needed for the quantitative assertion about the two components of inversion in Corollary~\ref{cor:zwlsign}.

For the family one can pass directly from the intersection and explicit formulas in Section~\ref{sec:geometry} and the calculation of the interval weights in Section~\ref{sec:liu} to Sections~\ref{sec:fields} and~\ref{sec:inert}. There we construct the two restrictions of the power maps for each quadratic field, interpret the change of component and prove Theorem~\ref{thm:introfamily}.
\end{para}

\subsection{Relation to other work}\label{intro:other}

We compare our results with earlier work on Weil's criterion, we describe what is used from the papers of Liu, and we mention related criteria for the Riemann Hypothesis.

\begin{para}
\emph{Weil's criterion.} Weil's explicit formula and his positivity criterion are in \cite{Weil52, Weil72}. For the Riemann zeta function the restriction of Weil's quadratic functional to test functions with support in a short interval was studied by Yoshida \cite{Yos92}, who showed that it is positive definite when the interval is sufficiently short and treated in detail the interval of length $\log2$; see also Bombieri \cite{Bom00} and Connes and Consani \cite{CC21}. For such test functions no prime contributes to the explicit formula. The interval of length $\log2$ used here is of this kind: its self-pairing $C(0)$ is the constant computed in Proposition~\ref{prop:explicit}, and the primes enter only through its translates. For the interpretation of the explicit formula as a trace formula on the id\`ele class space we refer to Connes \cite{Connes}, Meyer \cite{Meyer} and Connes, Consani and Marcolli \cite{CCM}; the last paper considers the two degrees of a function on this space, and its discussion motivates the subtraction of Theorem~\ref{thm:zwddegrees}.
\end{para}

\begin{para}
\emph{Liu's inequality and its proof.} The arithmetic inequality used in Sections~\ref{sec:liu} and~\ref{sec:inert} is the interval inequality of Liu \cite[Thm.~2.1]{Liu}. His companion paper \cite[Thm.~2.1 and \S\S5--7]{LiuShort} gives a shorter account of the same inequality and its proof. For two intervals of equal width starting at $0,t$ the choice of heights $1,e^{t/2}$ makes the two diagonal terms equal, independently of $t$. Liu uses this observation and a Laplace transform in \cite[\S7]{Liu} and \cite[\S3]{LiuShort}.

In \cite[\S4, pp.~11--17]{Liu}, Liu applies the volume comparison for filtered jets of OpenAI \cite[Thm.~8.4, (8.3)]{OAI} over a totally imaginary Galois extension of $\Q$. In one local parameter a jet of length $a$ records the coefficients of degrees $0$ through $a-1$ of a power series. At level $j$ the filtration is the span of the rows whose orders are at least $j$. In this application each successive block is one-dimensional and the weights on the finite flags are zero. The three auxiliary results of \cite{OAI} used here are Lemma~6.18(a), which allows one to compute the local volume one coefficient at a time, Lemma~9.10, which lifts the successive bases to rows respecting the filtration, and Lemma~9.6, which gives the two vanishing limits for the auxiliary step functions. Liu then counts the contacts between lifts of group elements to return to the original field.
\end{para}

\begin{para}
\emph{The cases of the inequality which are used.} In \cite[Lem.~7.1]{Liu} and \cite[Lem.~3.1]{LiuShort} Liu uses the bound for every group element and every separation greater than the chosen width. Summing over the group allows him to use the logarithmic derivative of $\zeta$. Here we keep the first interval on the identity component. For $\Q(\sqrt2)$ it suffices to put the second on that same component at the logarithms of split primes. In Theorem~\ref{thm:introfamily} we put it on the other component at the logarithms of inert primes. We explain in Section~\ref{sec:inert} why the latter choice leads to a difference of orders of vanishing and where the first moment is needed.

Spencer-Buff and K\"orner \cite[\S11, (7)]{Opera} also specialize \cite[Thm.~2.1]{LiuShort} to $[0,h)$ and $[y,y+h)$ with respective heights $1$ and $e^{y/2}$. They work in cyclotomic fields of varying conductor with $0<h\le1/10$. We take $h=\log 2$ and $y=\log p$ in a fixed quadratic field and prescribe the splitting of $p$. The interpolation between consecutive primes of the prescribed type is given in Corollary~\ref{cor:splitprimes} and~Lemma~\ref{lem:inertinterp}.

Scott \cite[Thm.~11.1]{Scott} gives an exact formula for the difference between the two sides of Liu's inequality. We compare it term by term with Lemma~\ref{lem:inertslack} below. For the two intervals in Theorem~\ref{thm:introfamily} his sum over zeros is half the difference of the squared lengths in \eqref{eq:signedindex} with $\delta=-1$. This identifies the part of the comparison whose sign the ordinary intersection form leaves undetermined.
\end{para}

\begin{para}
\emph{Growth exponents.} A related growth formula in \cite[Cor.~12.4]{Liu} takes a supremum over group elements and separations for two short intervals. For a quotient of entire functions of order at most one satisfying his hypothesis (1.1), Nilsson \cite[Thm.~4.1]{Nilsson} uses a test function positive in the interior of its support. A limit superior involving a weighted integral in the dual variable gives the supremum of zero and the real parts of the zeros and poles. Here we choose the width $\log2$ because of the ramified prime. We obtain a limit by integrating one sign of a single pairing over the translation parameter, and recover the same limit from first powers of split primes. For $\zeta(s)$, Danesh \cite[Thm.~4]{Danesh} varies two smooth test functions on separated intervals whose widths may tend to zero. A zero to the right of the line gives exponential growth of the absolute value of the normalized pairing along a sequence of separations. In \eqref{eq:introrate} both functions are translates of one fixed function and only the negative part of the pairing enters the limit.
\end{para}

\begin{para}
\emph{Sequences formed from the zeros.} There is related work on moments of zeros. The classical instance is the criterion of Li \cite{Li97}, by which the Riemann Hypothesis is equivalent to the non-negativity of a sequence of numbers formed from the zeros; Bombieri and Lagarias \cite{BL99} related it to Weil's explicit formula. Zhang \cite[Cors.~6 and~7]{Zhang} gives criteria using the Hausdorff moment problem. For $\zeta$ a growth formula for the variation of a full row of related moments is given in \cite[Appendix~H, Thm.~H.3]{Tamburini}. Spencer-Buff and K\"orner \cite[Thms.~I and~J]{Andante} study the growth of rows formed from the zeros of all the Dirichlet $L$-functions of a fixed modulus. The same expression for the radius at each zero occurs in Theorem~\ref{thm:introline}. Our question is how few entries of each row one needs when only one sign is available and the entries are to be computed from restrictions at split primes. We compare the two constructions in Section~\ref{subsec:compare} and the prime weights in Section~\ref{subsec:splitprimes}.
\end{para}

\begin{para}\label{intro:status}
\emph{The Riemann Hypothesis.} Alp\"oge \cite{Alp26} has announced a proof of the Riemann Hypothesis and its generalization to Dirichlet $L$-functions and reports a formalization in Lean. The main theorem stated in \cite{OAI26} is the Riemann Hypothesis for the Dedekind zeta function of every number field. See also \cite{Liu,LiuShort} and \cite[Thm.~1.12]{D}. We use none of these conclusions about zeros as a premise. The point of Corollary~\ref{cor:intro} and~Theorem~\ref{thm:introfamily} is to identify which two-interval cases of Liu's inequality suffice. The corresponding comparisons of squared lengths are given in Corollaries~\ref{cor:zwlsign} and~\ref{cor:familypositive}. The intersection formulas, the approximation estimates and the identities for the growth exponents are established without assuming the Riemann Hypothesis. In Proposition~\ref{prop:zwknecessary} we first deduce it for $\zeta_K$ from the assumed sequence of approximations and then use that consequence to bound $k$ from below. In the converse direction of Theorem~\ref{thm:allfields} the critical line is the explicit hypothesis.
\end{para}

\subsection{Conventions}\label{intro:conventions}

We fix the notation and the conventions which are used throughout the paper.

\begin{para}
Throughout, $L=\log2$ and $\kappa=L/2$; the letter $L$ with an argument, as in $L(s,\chi)$, denotes a Dirichlet $L$-function. We write $x_+=\max(x,0)$ for a real number $x$, and $C_-(t)=(-C(t))_+$. The characteristic function of a set $I$ is $\one_I$, and $\gamma_E$ is Euler's constant. For a test function $h$ we use the transform $\Phi_h(s)=\int_\R h(u)e^{(s-1/2)u}\,du$, the translates $\tau_th(u)=h(u-t)$, and the function $R_h(v)=\int_\R h(u)h(u+v)\,du$; thus $\Phi_h(1/2+iy)$ is the Fourier transform $\widehat h(y)=\int_\R e^{iyu}h(u)\,du$ used in \cite{D}. For a measure $\nu$, including a density viewed as a measure, we use the bilateral Laplace transform $\widehat\nu(v)=\int_\R e^{vu}\,d\nu(u)$ wherever the integral converges absolutely. If $d\nu(u)=h(u)\,du$, the value $\widehat\nu(iy)$ is the Fourier transform $\widehat h(y)$ in the preceding convention. Zeros are always counted with multiplicity, and sums over zeros are over the non-trivial zeros unless the contrary is stated.
\end{para}

\begin{para}
The letter $p$ denotes a prime, and so does $q$ with the exceptions listed below. Implied constants may depend on fixed test functions and on parameters specified in context or by subscripts. Lower bounds on the indices may also depend on a sequence fixed in the statement. The constants in the estimates of Sections~\ref{sec:zwhstart} to~\ref{sec:zwkstart} denoted by $A_j,C_j,a_j,c_j$ are positive. The nodes $a_l$ and the coefficients $c_l$ of an approximating sum have no sign restriction. Theorems, formal statements of other kinds and numbered paragraphs share one sequence of numbers in each subsection; for instance, \S~\ref{par:chain} is a numbered paragraph and Proposition~\ref{prop:rvmodel} is the proposition that follows it.
\end{para}

\begin{para}\label{intro:overloads}
A few letters have more than one meaning; we list the main instances. The letter $U$ denotes the lattice of \S~\ref{par:restriction} and~Proposition~\ref{prop:zwpdet}, whereas $U(z)$ is the transform of a measure in Section~\ref{sec:zwkstart}. The operators $V_t$ are the dilations of Proposition~\ref{prop:rvmodel}, while $V$ is a fiber class in \S\S~\ref{par:curve} and~\ref{par:twographs} and $V(z)$ a function in Section~\ref{sec:zwkstart}. The letter $S$ is the shift of \S~\ref{par:splitcurve} and an auxiliary quantity in the proof of Theorem~\ref{thm:zwicount}; with an argument, as in $S(X)$, $S_1(X)$ and $S_{D,\delta}(X)$, it denotes a sum over prime powers. The letter $T$ is a real parameter in Section~\ref{sec:zwistart} and the product $k\alpha$ in Section~\ref{sec:zwkstart}, and $T(X)$ is the sum of \S~\ref{par:polarization}. The letter $k$ is an integer, the number of convolution powers, in Theorems~\ref{thm:introapprox} and~\ref{thm:introwindow} and in Sections~\ref{sec:zwhstart} to~\ref{sec:zwkstart}; in \S~\ref{intro:split} and from Section~\ref{sec:liu} on it is the function $k(y)$ of \S~\ref{par:polarization}. In the discussion of curves over $\F_q$, the letter $q$ denotes the cardinality of the ground field. In the proof of Lemma~\ref{lem:zwrmoment} it denotes the conductor of a primitive character. The letter $F$ denotes the transform of $r$ in Sections~\ref{sec:zwhstart} to~\ref{sec:zwkstart}, a number field in \S~\ref{par:BF}, and the Frobenius map in \S~\ref{par:twographs}. The letter $\eta$ is a positive number in the proof of Corollary~\ref{cor:zwdRH}, a density in Section~\ref{subsec:proofapprox}, a coordinate on a disk in the proof of Proposition~\ref{prop:zwknecessary}, and one of the completed functions $\xi$, $\xi_D$ in the introduction and in Sections~\ref{sec:fields} and~\ref{sec:inert}. Finally the letters $a$, $d$, $m$, $B$, $D$ and $M$ are used with several meanings, each of which is stated where the letter occurs; in particular $D$ is a fundamental discriminant in \S~\ref{intro:liu} and in Sections~\ref{sec:fields} and~\ref{sec:inert}, while $D(h)$, $D_{n,j}$ and $D_v$ are defined in \S~\ref{par:kernels}, in \eqref{eq:zweprime} and in Lemma~\ref{lem:zwhkernel}.
\end{para}

\begin{para}\label{intro:terminology}
\emph{Terminology.} The transform and the two degrees are defined in \S~\ref{intro:pairing}, the interval and the mixed pairing in \S~\ref{intro:interval}. For the weighted norm, the height of a zero and the growth exponent see \S\S~\ref{intro:approx}, \ref{intro:sign} and~\ref{intro:split}, respectively. The local count of zeros is recalled in \S~\ref{par:tests}.

The geometric terminology is collected in Section~\ref{sec:geometry}. The marks of the components of a fiber give the slopes used to describe a chain and its refinements in Section~\ref{subsec:chain}. The restrictions on a determinant line are defined in Section~\ref{subsec:restriction}. For the relation with the rows of determinant degrees see \S~\ref{intro:detlines}. The two branches and their mixed intersections are described in Section~\ref{subsec:branches}.

For the components indexed by the Galois group, the width and height of an interval, and the cutoff in the prime sum, see \S~\ref{intro:liu}. The allowed cutoffs for the family are specified in \S~\ref{par:inertinput}.
\end{para}

\section{The two degrees}\label{sec:zwdstart}

\noindent
For curves the two degrees are intersection numbers with fibers. For a function of the id\`ele norm they are two integrals. In this section we recall the comparison on the square of a curve which serves as our model, we specify the class of test functions and the basic properties of the pairing $\mathcal W_K$, and we identify the two degrees with integrals over the id\`ele class group. We give the normalizations side by side, since the term they contribute to the explicit formula will also occur in the comparison at split primes. For the general background on Weil's pairing and the Hodge index theorem we refer to \cite[\S\S2.2--2.4]{D}.

\subsection{The model on the square of a curve}\label{subsec:curve}

We first recall Weil's question about positivity and the role of the Hodge index theorem for a curve.

\begin{para}\label{par:weilquestion}
\emph{Weil's question.} In his paper of 1952, Weil assembled the explicit formulas for Hecke characters into a distribution on the id\`ele class group. In the unitary convention the positivity one seeks is that this distribution takes non-negative values on the functions $h*h^*$, with $h^*(x)=\overline{h(x^{-1})}$. In the conclusion following (12) and (13) of \cite{Weil52} he discusses the difficulty of proving positivity and writes the parallel formula for a curve. Twenty years later, at the end of \cite[\S16]{Weil72}, he drew attention to the strength of the analogy between the explicit formulas in the two characteristics as evidence for the conjectures over number fields. The discussion there includes Artin's holomorphy conjecture. Bombieri \cite[\S V]{Bombieri} asks explicitly about an index theorem for the classical Riemann Hypothesis.
\end{para}

\begin{para}\label{par:curve}
\emph{The comparison on the square of a curve.} Following \cite{Weil48}, let $Y$ be a smooth projective geometrically connected curve of genus $g$ over $\F_q$. On the geometric surface $Y\times Y$ write $H=Y\times\{x\}$, $V=\{x\}\times Y$ and let $\Gamma_i$ be the graph of the $i$-th power of the $q$-power Frobenius, including the diagonal for $i=0$. Since $H^2=V^2=0$, $H\cdot V=1$ and the intersections of $\Gamma_i$ with $V,H$ are $1,q^i$, respectively, the class
\[
                 v_i=q^{-i/2}(\Gamma_i-H-q^iV)
\]
is orthogonal to both fibers. Its square is $-2g$, since the normal bundle to the graph is the pullback of the target tangent bundle, of degree $q^i(2-2g)$: thus $\Gamma_i^2=q^i(2-2g)$, and $(\Gamma_i-H-q^iV)^2=\Gamma_i^2-2q^i$. For $j>i$,
\[
        -v_i\cdot v_j=q^{-(j-i)/2}
             \big(1+q^{j-i}-\#Y(\F_{q^{j-i}})\big).
\]
To compute the multiplicity, project the intersection of the graphs to the first factor. The resulting scheme is the inverse image under the $i$-th power of Frobenius of the fixed point scheme of the $(j-i)$-th power. Each fixed point is simple, since the differential of this last map is zero. A local parameter at the fixed point pulls back to a unit times the $q^i$-th power of a parameter $t$ at its preimage. Thus the local ring of the intersection has basis $1,t,\ldots,t^{q^i-1}$ over $\overline{\F_q}$. In particular the number of geometric points is independent of $i$ for fixed $j-i$, whereas each contributes $q^i$ to the intersection. Thus $\Gamma_i\cdot\Gamma_j=q^i\#Y(\F_{q^{j-i}})$, and subtracting the fiber classes replaces this intersection by $\Gamma_i\cdot\Gamma_j-q^i-q^j$ before normalization. The Hodge index theorem applies on the orthogonal complement of the ample class $H+V$ \cite[Ch.~V, Thm.~1.9]{Hartshorne}: the intersection form is negative semidefinite there. In particular $(v_0+v_j)^2\le0$ gives $-v_0\cdot v_j\ge-2g$; this one sign is the one we seek. The other sign, $-v_0\cdot v_j\le2g$, follows in the same way from $(v_0-v_j)^2\le0$, and the two together are the bound $|\#Y(\F_{q^n})-1-q^n|\le2gq^{n/2}$ of Weil. Mattuck and Tate \cite{MT58} deduced the Castelnuovo--Severi inequality from Riemann--Roch on a surface. Grothendieck \cite{Gro58} showed how the Hodge index theorem gives the inequality used here. See also \cite[Ch.~V, Exercise~1.10]{Hartshorne}. Three features of this argument will have counterparts below: the subtraction of the two fiber classes, the fact that $-v_i\cdot v_j$ depends only on $j-i$, and the part played by the single sign $-v_0\cdot v_j\ge-2g$.
\end{para}

\subsection{Test functions and the pairing}\label{subsec:tests}

Here we define the class of test functions and establish the properties of the pairing $\mathcal W_K$ and of the function $C$ which are used throughout.

\begin{para}\label{par:tests}
\emph{The class of test functions.} We use real functions $h$ of bounded variation for which, for some $a>1/2$,
\[
       \int_\R e^{a|u|}\big(|h(u)|\,du+d|dh|(u)\big)<\infty .
\]
Here $dh$ is the distributional derivative, a signed measure, and $|dh|$ its total variation measure. Values at endpoints do not affect the integrals. A function of bounded variation has limits at $+\infty$ and at $-\infty$, and for an integrable function these limits are zero. At a continuity point $u\ge0$ we have $|h(u)|\le |dh|([u,\infty))$, and for $u<0$ we use $|dh|((-\infty,u])$ instead. Thus $|h(u)|\ll_h e^{-a|u|}$ almost everywhere. For $0\le\Re(s)\le1$ and $s\ne1/2$, integration by parts gives
\[
 \Phi_h(s)=-\frac1{s-1/2}\int_\R e^{(s-1/2)u}\,dh(u),\qquad\text{whence}\qquad
 \Phi_h(s)\ll_h(1+|\Im(s)|)^{-1}
\]
in $0\le\Re(s)\le1$; the boundary terms vanish because $a>1/2$, and for bounded $\Im(s)$ we use the integral defining $\Phi_h$ directly. There are $O(\log(2+|y|))$ zeros per unit interval of ordinates at height $y$, by Jensen's formula as in Lemma~\ref{lem:zwhdisk}. Here the ordinate of a zero is its imaginary part, and we refer to this bound as the \emph{local count} of the zeros. Thus the series defining the pairing $\mathcal W_K(h,l)$ of \S~\ref{intro:pairing} converges absolutely.
\end{para}

\begin{para}\label{par:pairingprops}
\emph{Properties of the pairing.} The pairing is symmetric and real by reflection and complex conjugation: the set of zeros, with multiplicities, is invariant under $\rho\mapsto1-\rho$ by the functional equation and under $\rho\mapsto\bar\rho$, and $\Phi_h(\bar s)=\overline{\Phi_h(s)}$ for real $h$. Simultaneous translation preserves it, since $\Phi_{\tau_t h}(s)=e^{(s-1/2)t}\Phi_h(s)$. In particular the function $C$ of \eqref{eq:test} is continuous, real and even; the evenness follows from $C(-t)=\mathcal W_K(\tau_{-t}f,f)=\mathcal W_K(f,\tau_tf)=C(t)$. Direct integration of $\Phi_f(s)=\int_0^Le^{(s-1)u}\,du$ gives
\begin{align}
 K_0(s)&=\Phi_f(s)\Phi_f(1-s)
     =\frac{1-2^{s-1}}{1-s}\frac{1-2^{-s}}s,\notag\\
 C(t)&=\sum_\rho K_0(\rho)e^{(\rho-1/2)t},\qquad
                   g_0=C(0).                         \label{eq:zwdC}
\end{align}
The removable values are $K_0(0)=K_0(1)=L/2$, and $K_0(1-s)=K_0(s)$. Neither numerator vanishes inside the strip: the zeros of the first lie on the line $\Re(s)=1$ and those of the second on the line $\Re(s)=0$. This last property is used repeatedly: in the sum for $\zeta_K$ each distinct zero contributes its multiplicity times a non-zero weight. Since $K_0(s)=O(|s|^{-2})$ in the strip, we have $\sum_\rho|K_0(\rho)|<\infty$, and
\begin{equation}\label{eq:Ctrivial}
 |C(t)|\le e^{|t|/2}\sum_\rho|K_0(\rho)|\qquad(t\in\R),
\end{equation}
because $|\Re(\rho)-1/2|<1/2$. If all the zeros lie on the critical line, then $K_0(\rho)=|\Phi_f(\rho)|^2\ge0$ and $|e^{(\rho-1/2)t}|=1$, so that $|C(t)|\le C(0)=g_0$.
\end{para}

\subsection{The two degrees on the id\`ele class group}\label{subsec:idele}

We express the two degrees of a test function as integrals over the id\`ele class group of $K$, as in \cite{CCM}.

\begin{para}\label{par:idele}
\emph{The id\`ele norm.} Connes, Consani and Marcolli \cite[\S\S6--7]{CCM} consider superpositions of graphs of dilations and their two degrees. Their discussion of changing a representative while preserving a trace pairing motivates our subtraction. For the trace formula and the representation of the id\`ele class group see also \cite{Connes,Meyer}. We need only functions of the norm.

An id\`ele $x$ is a family of non-zero local elements, units at almost all finite places. Its norm $|x|$ is the product of their normalized absolute values. By the product formula it descends to the quotient by $K^\times$. We give the subgroup of classes of norm one total measure one and use the measure $du$ in the coordinate $u=\log|x|$. For the function $|x|^{-1/2}h(\log|x|)$ the integrals against $|x|$ and against one are exactly $\Phi_h(1)$ and $\Phi_h(0)$. These are the degree and codegree in the convention of \cite[\S7.1]{CCM}. In particular the interval $f$ has degrees $L$ and $1/2$, since $\Phi_f(1)=\int_0^L du$ and $\Phi_f(0)=\int_0^Le^{-u}\,du$. The construction of the next section removes both simultaneously.
\end{para}

\section{A positive average over the two real places}\label{sec:theta}

\noindent
In this section we construct a positive function $r$ for which $h-r*h$ has both degrees zero, and we derive from it a criterion for the Riemann Hypothesis which involves one sign only. With the normalization of the two completed functions in \cite[\S1.1]{D}, namely
\[
 \xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad
 \xi(s,\chi_8)=(8/\pi)^{s/2}\Gamma(s/2)L(s,\chi_8),
\]%
the entire completion used below is $\Xi_K(s)=2\xi(s)\xi(s,\chi_8)$. The factor two comes from the factor $1/2$ in $\xi(s)$. The zeros of $\Xi_K$ are the non-trivial zeros $\rho$ of $\zeta_K$, with the same multiplicities. We shall need the value at $s=1$ as well as the zeros of $\Xi_K$.

Multiplication by a unit translates the logarithm of the ratio of the two absolute values. We integrate over a period of this action. The strict positivity needed later follows from the inequality $2\pi/\sqrt8>2$.

\subsection{The positive function}\label{subsec:positive}

We seek a function $r$ for which $r*f$ has the same two degrees as $f$ and pairs to zero with every translate of $f$. The following theorem gives such a function and describes the effect of replacing $f$ by $g=f-r*f$. Here $f$ is the function in \eqref{eq:test} and $C(t)=\mathcal W_K(\tau_t f,f)$.

\begin{thm}\label{thm:zwddegrees}
There is a strictly positive even smooth function $r$ with
$r(u)\ll\exp(-c'e^{|u|})$ for some $c'>0$ such that
\[
  \Phi_r(s)=\Xi_K(s)/b_0,\qquad
  \Xi_K(s)=s(s-1)8^{s/2}\pi^{-s}\Gamma(s/2)^2\zeta_K(s),\qquad
  b_0=2\log(1+\sqrt2).
\]
Its two degrees are one. For $g=f-r*f$ we have
\begin{align}
 \Phi_g(0)&=\Phi_g(1)=0,\qquad
       \mathcal W_K(\tau_tg,\tau_vg)=C(t-v),\label{eq:zwdsub}\\
 \int_\R C(t+u)r(u)\,du&=0\qquad(t\in\R). \label{eq:zwdnull}
\end{align}
In particular $\Xi_K$ has no real zeros.
\end{thm}

The proof occupies \S\S~\ref{par:metrics} to~\ref{par:thetaend}. We first define an average of theta functions over a period of the units and prove its reflection formula. We then apply a differential operator of the second order which removes the two terms coming from the degrees, and show that the result is positive. Finally we compute its transform.

\begin{para}\label{par:metrics}
\emph{The two metrics.} For $\alpha\in\mathcal O$ write $\alpha_1,\alpha_2$ for its two real images. Let $\varepsilon=1+\sqrt2$, $b_0=2\log\varepsilon$ and put
\[
 \Theta_t(u)=\sum_{\alpha\in\mathcal O}
       \exp\left(-\frac{\pi e^u}{\sqrt8}
            \big(e^t\alpha_1^2+e^{-t}\alpha_2^2\big)\right),
 \qquad
 A(u)=\int_0^{b_0}(\Theta_t(u)-1)\,dt .
\]
Multiplication by $\varepsilon$ increases $t$ by $b_0$ in each summand, up to reindexing: the two images of $\varepsilon$ are $\varepsilon$ and $-\varepsilon^{-1}$, so that
\[
 e^t(\varepsilon\alpha)_1^2+e^{-t}(\varepsilon\alpha)_2^2
    =e^{t+b_0}\alpha_1^2+e^{-t-b_0}\alpha_2^2 ,
\]
and $\Theta_{t+b_0}=\Theta_t$. Thus the integral is over one period. The covolume of the lattice with basis $(1,1),(\sqrt2,-\sqrt2)$ is $\sqrt8$. Its dual has basis $(1/2,1/2),(1/\sqrt8,-1/\sqrt8)$, so it is the image of $(1/\sqrt8)\mathcal O$, where the two images of $\sqrt8=2\sqrt2$ have opposite signs. Poisson summation of the Gaussian therefore gives
\begin{equation}\label{eq:reflection}
       \Theta_t(u)=e^{-u}\Theta_{-t}(-u),\qquad
       A(u)=e^{-u}A(-u)+b_0(e^{-u}-1).
\end{equation}
Indeed the determinant of the diagonal matrix in the Gaussian is $e^{2u}/8$. Its inversion exchanges $t$ with $-t$ and restriction to the dual lattice divides the squared coordinates by eight. In detail, for a lattice $\Lambda\subset\R^2$ of covolume $c_\Lambda$ with dual lattice $\Lambda^*$, and for a positive definite symmetric matrix $M$, the Poisson summation formula is
\[
 \sum_{x\in\Lambda}e^{-\pi\,{}^t\!xMx}
   =\frac1{c_\Lambda\sqrt{\det M}}\sum_{y\in\Lambda^*}e^{-\pi\,{}^t\!yM^{-1}y}.
\]
Here $M$ is the diagonal matrix with entries $e^{u+t}/\sqrt8$ and $e^{u-t}/\sqrt8$, so that $c_\Lambda\sqrt{\det M}=e^u$, and for the image $y$ of $\beta/\sqrt8$, $\beta\in\mathcal O$, we have ${}^t\!yM^{-1}y=(e^{-u}/\sqrt8)(e^{-t}\beta_1^2+e^t\beta_2^2)$. This proves the claimed normalization in the first formula of \eqref{eq:reflection}. The second follows by integration over $0\le t\le b_0$, since $\int_0^{b_0}\Theta_{-t}(-u)\,dt=\int_0^{b_0}\Theta_t(-u)\,dt$ by periodicity. All differentiations on compact intervals are justified by Gaussian decay, uniformly for $0\le t\le b_0$.
\end{para}

\begin{para}\label{par:thetasign}
\emph{The sign.} Every non-zero ideal of $\mathcal O$ is principal. To see this, approximate the two rational coefficients in $x+y\sqrt2\in K$ by the nearest integers. The absolute norm of the difference is at most $1/2$, because it is $|x'^2-2y'^2|$ with $|x'|,|y'|\le1/2$; this proves the Euclidean division property for the absolute norm. The units are $\pm\varepsilon^j$, $j\in\Z$. Indeed one can multiply a unit by one of these to put its first image $a$ in $[1,\varepsilon)$. Its other image is $\pm1/a$. The coefficient of $\sqrt2$ is then non-negative and at most $(a+1/a)/(2\sqrt2)<1$, since $a+1/a<\varepsilon+1/\varepsilon=2\sqrt2$. It is an integer, hence zero, and $a=1$.

Let $a(n)$ count ideals of norm $n$. The factorization $\zeta_K(s)=\zeta(s)L(s,\chi_8)$ gives $a(n)=\sum_{d\mid n}\chi_8(d)$, in particular $0\le a(n)\le\sum_{d\mid n}1$ and $a(1)=1$. For a generator $\alpha$ of such an ideal put $v=t+\log|\alpha_1/\alpha_2|$. Its quadratic expression in the exponential is $2n\cosh v$, because $|\alpha_1\alpha_2|=n$ and
\[
 e^t\alpha_1^2+e^{-t}\alpha_2^2=|\alpha_1\alpha_2|\big(e^{v}+e^{-v}\big).
\]%
As we run through the generators, translation by the powers of the unit unfolds the period into the real line: the generators of the ideal are $\pm\varepsilon^j\alpha$, and replacing $\alpha$ by $\varepsilon\alpha$ adds $b_0$ to $v$. The two signs of the generator contribute a factor two. By evenness in $v$,
\begin{equation}\label{eq:zvvunfold}
  A(u)=4\sum_{n\ge1}a(n)\int_0^\infty
          e^{-z}\,dv,\qquad
     z=\frac{2\pi n}{\sqrt8}e^u\cosh v .
\end{equation}
Since $\partial z/\partial u=z$, we have $(\partial_u^2+\partial_u)e^{-z}=z(z-2)e^{-z}$. It follows that
\[
  A''(u)+A'(u)=4\sum_{n\ge1}a(n)
                    \int_0^\infty z(z-2)e^{-z}\,dv .
\]
For $u\ge0$ this is strictly positive because $2\pi/\sqrt8>2$: then $z\ge2\pi/\sqrt8$ in every term, the coefficients $a(n)$ are non-negative and $a(1)=1$. This numerical inequality is where the discriminant eight enters the sign argument. In fact one can see the sign even before summing over ideals. For $0\ne\alpha\in\mathcal O$ we have
\[
 e^t\alpha_1^2+e^{-t}\alpha_2^2\ge 2|\alpha_1\alpha_2|\ge 2.
\]
We have used principality to obtain the sum over \emph{all} the ideals in \eqref{eq:zvvunfold}, as will be needed in computing the Mellin transform. The operator $d^2/du^2+d/du$ annihilates $1$ and $e^{-u}$ and sends $e^{-u}A(-u)$ to $e^{-u}(A''(-u)+A'(-u))$. Thus, by the second formula of \eqref{eq:reflection}, the function
\begin{equation}\label{eq:zvvweight}
    \theta(u)=\frac{A''(u)+A'(u)}{b_0},\qquad \theta(-u)=e^u \theta(u)
\end{equation}
is positive everywhere.

This sign calculation explains the role of the discriminant. For a real quadratic field of discriminant $D$ the corresponding Gaussian for the generator $1$ of the unit ideal has $z=2\pi/\sqrt D$ at $u=v=0$. Strict positivity of $z(z-2)$ there requires $D<\pi^2$. The only positive quadratic field discriminants in this range are $5$ and $8$, and only $8$ is divisible by $2$. For $D\ge12$ this one integrand is already negative near $u=v=0$. This observation concerns the termwise argument only.

\end{para}

\begin{para}\label{par:thetadecay}
\emph{Decay and the two integrals.} For $u\ge0$, $A$ and each fixed number of derivatives are $O(\exp(-c e^u))$ for some $c>0$. Indeed the polynomial in $z$ from differentiation is absorbed by $e^{z/2}$, and $\cosh v\ge1+v^2/2$ bounds the remaining integral by a convergent Gaussian integral times an exponentially decreasing function of $ne^u$. The reflected identity $\theta(-u)=e^u\theta(u)$ implies the decay for $\theta$ at the other end. As $u\to-\infty$, $A'(u)+A(u)\to-b_0$, by the formula for $A$ under reflection, which shows that $A'(u)+A(u)=-b_0-e^{-u}A'(-u)$. Integrating its derivative we obtain $\int \theta=1$, and reflection gives $\int e^u\theta(u)\,du=1$.
\end{para}

\begin{para}\label{par:thetatransform}
\emph{The transform.} For $\Re(s)>1$, integrate \eqref{eq:zvvunfold} against $e^{su}\,du$, extending the $v$-integral to all of $\R$ with coefficient two. Put
\[
       x=(\pi n/\sqrt8)e^{u+v},\qquad
       t=(\pi n/\sqrt8)e^{u-v}.
\]
Then $z=x+t$, $dx\,dt/(xt)=2\,du\,dv$ in absolute value and $e^{su}=(\sqrt8/(\pi n))^s(xt)^{s/2}$. The two gamma integrals give
\[
 \int_\R A(u)e^{su}\,du
     =8^{s/2}\pi^{-s}\Gamma(s/2)^2\zeta_K(s).
\]
Absolute convergence follows from the same calculation at $\Re(s)$. At $-\infty$ the reflection formula gives $A,A'=O(e^{-u})$, and at $+\infty$ both decay doubly exponentially. The boundary terms thus vanish for $\Re(s)>1$. Integration by parts replaces $A''+A'$ under this integral by $(s^2-s)A$, giving
\begin{equation}\label{eq:zvvtransform}
     \int_\R \theta(u)e^{su}\,du=\Xi_K(s)/b_0 .
\end{equation}
The left side is entire by the decay just proved, so that \eqref{eq:zvvtransform} holds for all complex $s$. In particular $\Xi_K(0)=\Xi_K(1)=b_0$ by the two integrals of \S~\ref{par:thetadecay}; this value agrees with the analytic class number formula \cite[Ch.~VII, \S5]{Neu}, since $K$ has class number one, regulator $\log\varepsilon$ and discriminant eight. Strict Cauchy--Schwarz for $1,e^{u/2}$ in $L^2(\theta(u)\,du)$ gives $0<\Xi_K(1/2)/b_0<1$.
\end{para}

\begin{para}\label{par:thetaend}
\emph{End of the proof of Theorem~\ref{thm:zwddegrees}.} Put $r(u)=e^{u/2}\theta(u)$. Then $r$ is smooth and strictly positive, and it satisfies the stated bound by \S~\ref{par:thetadecay}. Reflection gives evenness, since $r(-u)=e^{-u/2}\theta(-u)=e^{u/2}\theta(u)$. We have $\Phi_r(s)=\int_\R\theta(u)e^{su}\,du=\Xi_K(s)/b_0$ by \eqref{eq:zvvtransform}, and the two integrals of $\theta$ give $\Phi_r(0)=\Phi_r(1)=1$. By \eqref{eq:zvvtransform} the transform of $r$ vanishes at each $\rho$ and is strictly positive on the real axis, being the integral of a positive function there. The function $g=f-r*f$ belongs to the class of \S~\ref{par:tests}, and the identity $\Phi_g(s)=(1-\Phi_r(s))\Phi_f(s)$ gives both vanishing degrees, and $\Phi_g$ agrees with $\Phi_f$ at $\rho$ and $1-\rho$. The two translations multiply their product by $e^{(\rho-1/2)(t-v)}$, proving \eqref{eq:zwdsub}. Finally,
\[
 \int_\R C(t+u)r(u)\,du
   =\sum_\rho K_0(\rho)e^{(\rho-1/2)t}\Phi_r(\rho)=0 .
\]
For fixed $t$ the interchange of sum and integral is justified, since the sum of the integrals of the absolute values is at most
\[
 e^{|t|/2}\sum_\rho|K_0(\rho)|\int_\R e^{|u|/2}r(u)\,du<\infty .
\]
This proves \eqref{eq:zwdnull} and completes the proof of Theorem~\ref{thm:zwddegrees}.\qed
\end{para}

\begin{rem}\label{rem:separate}
The two degrees can also be separated. By integration by parts $r/2+r'$ and $r/2-r'$ have transforms $(1-s)\Phi_r(s)$ and $s\Phi_r(s)$. Their pairs of values at $0,1$ are $(1,0)$ and $(0,1)$. Convolution by their sum $r$ deals with the two degrees at once and commutes with translation. The operation $h\mapsto h-r*h$ is not idempotent. At $s=1/2$ its multiplier $1-\Phi_r(1/2)$ lies strictly between zero and one.
\end{rem}

We shall use the analytic continuation and the functional equation of $\Xi_K$ below. For the present field they follow already from the argument just given. Indeed, the integral in \eqref{eq:zvvtransform} is entire by the decay at the two ends of the real line, and the change of variable $u\mapsto-u$ together with \eqref{eq:zvvweight} gives $\Xi_K(1-s)=\Xi_K(s)$. In this way we recover Hecke's proof for $K$.

\subsection{The subtraction as a sum over the field}\label{subsec:adelic}

This subsection is not used in the sequel. It expresses the passage from $f$ to $g$ by a function on the ad\`eles of $K$, in the manner of Connes, Consani and Marcolli.

\begin{para}\label{par:adelic}
For completeness we realize the radial function just constructed as a sum over $K^\times$. An ad\`ele is a family of local elements integral at almost all finite places. On the finite components we take the characteristic function of the product of the local rings of integers, and we multiply it at the real places by the average over $0\le t\le b_0$ of
\[
      Z_t(Z_t-2)e^{-Z_t},\qquad
      Z_t=\frac{\pi}{\sqrt8}(e^t x_1^2+e^{-t}x_2^2).
\]
We call the product $\Psi$. Both its value at zero and its integral are zero. Here the period average means $b_0^{-1}\int_0^{b_0}$, and the integral of $\Psi$ is with respect to additive Haar measure, with the local rings of integers of volume one at the finite places. For the integral the change of real coordinates has determinant one and polar coordinates give a multiple of $\int_0^\infty z(z-2)e^{-z}\,dz=0$. For an id\`ele $x$ with $u=\log|x|$,
\[
              \sum_{\alpha\in K^\times}\Psi(\alpha x)
                              =e^{-u/2}r(u).
\]
Indeed, since the ideals are principal we may multiply $x$ by a field element to make the finite components units. Then $\alpha$ ranges over the non-zero elements of $\mathcal O$. The absolute values at the two real places have the form $e^{(u+v)/2},e^{(u-v)/2}$. The change $t\mapsto t+v$ has no effect on the period integral. Differentiating the original Gaussian by $\partial_u^2+\partial_u$ gives the stated formula, by \eqref{eq:zvvweight} and the definition of $r$. Scaling both real coordinates by $e^{-a/2}$ replaces $u$ by $u-a$. Thus summing
\[
        \int_\R e^{-a/2}f(a)
                   \Psi(e^{-a/2}x_\infty,x_{\rm fin})\,da
\]
over $K^\times$ gives precisely $e^{-u/2}(r*f)(u)$. The range of $a$ is compact and the Gaussian sums converge uniformly on compact sets. This identifies the change of representative with a sum of the type considered in \cite[\S7]{CCM}.
\end{para}

\subsection{A criterion with one sign}\label{subsec:onesided}

For the interval in \eqref{eq:test}, the positivity of $r$ and the vanishing in \eqref{eq:zwdnull} allow us to test the Riemann Hypothesis for $\zeta_K$ by a lower bound for $C(t)$ alone.

\begin{cor}\label{cor:zwdRH}
The Riemann Hypothesis for both factors of $\zeta_K$ is equivalent
to the following assertion. For every $\epsilon>0$ there is
$B_\epsilon$ such that
\begin{equation}\label{eq:zwdgoal}
                   C(t)\ge-B_\epsilon e^{\epsilon t}\quad(t\ge0).
\end{equation}
Either assertion implies $|C(t)|\le g_0$ on $\R$.
\end{cor}

\begin{proof}
Suppose that \eqref{eq:zwdgoal} holds for every $\epsilon>0$. By \eqref{eq:zwdnull} the positive and negative parts of $C(t+u)$ have the same integral against $r(u)\,du$. For $t\ge0$ the integral of the negative part is at most $B_\epsilon e^{\epsilon t}\int e^{\epsilon|u|}r(u)\,du$ by evenness of $C$, since $C_-(t+u)\le B_\epsilon e^{\epsilon|t+u|}\le B_\epsilon e^{\epsilon t}e^{\epsilon|u|}$. Since $r$ has positive minimum on $[0,1]$, it follows that $\int_t^{t+1}|C(v)|\,dv\ll_\epsilon e^{\epsilon t}$. Summing over successive unit intervals, for $\Re(z)\ge\eta>0$ we obtain
\[
  \int_0^\infty |C(t)e^{-zt}|\,dt
       \ll_\eta\sum_{n\ge0}e^{-\eta n/2}<\infty
\]
by taking $\epsilon=\eta/2$. This gives a holomorphic Laplace transform $\int_0^\infty C(t)e^{-zt}\,dt$ in $\Re(z)>0$. For $\Re(z)>1/2$ we may also integrate \eqref{eq:zwdC} term by term, since the sum of the absolute values is at most $e^{t/2}\sum_\rho|K_0(\rho)|$. The result is
\[
                  \sum_\rho\frac{K_0(\rho)}{z-(\rho-1/2)} .
\]
This series is meromorphic in the whole plane by normal convergence of the tail on compact sets. At a zero of multiplicity $m$ the residue at $z=\rho-1/2$ is $mK_0(\rho)\ne0$, since different zeros give different poles and $K_0$ has no zero in the open critical strip. Here we use the classical exclusion of zeros on the edges, recalled in the proof of Theorem~\ref{thm:zwicount} using only the Euler product and the completion. Uniqueness of meromorphic continuation excludes a pole in $\Re(z)>0$, that is, a zero with $\Re(\rho)>1/2$. Reflection gives the conclusion for the product and hence for both factors. Conversely on the critical line $1-\rho=\bar\rho$, so for every real $t$,
\[
 |C(t)|\le\sum_\rho|K_0(\rho)|
         =\sum_\rho|\Phi_f(\rho)|^2=C(0)=g_0 .
\]
In particular \eqref{eq:zwdgoal} holds with $B_\epsilon=g_0$ for every $\epsilon$. This proves the equivalence and the last assertion.
\end{proof}

\section{Intersections and determinant lines}\label{sec:geometry}

\noindent
For a prime power $m$, two calculations with the same map $Z\mapsto Z^m$ give the term of index $m$ in the explicit formula. The first takes place on a chain of exceptional curves and gives the value $R_h(\log m)$. The second is a restriction to two conjugate points and gives the coefficient of this value. The prime over which one draws the chain can be fixed throughout. The prime in the coefficient is the one underlying $m$. After these two calculations we state the explicit formula in the form in which it is used in this paper, and we extend the intersection formula of \cite{D} to the test functions of \S~\ref{par:tests}.

We recall the description by slopes from \cite[\S3.19 and Prop.~3.20]{D}. We shall use the completed space of slopes because the test functions in the next section need not have compact support.

\subsection{The chain over a prime}\label{subsec:chain}

We describe the exceptional curves over a prime $p$ on blowups of the projective line over $\Z$, the classes supported on them, and the effect of the maps $Z\mapsto Z^n$ on these classes.

\begin{para}\label{par:chain}
Fix a prime $p$. On $\mathbb P^1_\Z$ with coordinate $Z$ we mark the fiber over $p$ by $(1,0)$ and the section $Z=0$ by $(0,1)$; in general a mark $(d,a)$ gives the orders of $p,Z$ on the component. We blow up the intersection point of two neighbors, that is, of two marked components which meet, and insert their sum between them; indeed, in parameters for the two components each monomial has order along the new exceptional curve equal to the sum of its two exponents. Consecutive marks have determinant one. We call $a/d$ the \emph{slope} of the mark $(d,a)$. The slopes $a/d$ are ordered, with the mark of $Z=0$ assigned slope $\infty$. Every positive rational slope can be inserted after finitely many blowups. In the basis of its two enclosing rays a primitive mark has relatively prime positive coordinates. Insertion of the sum replaces the larger coordinate by the difference, until they agree and are both one. Finite lists therefore admit a common subdivision. By a \emph{model} we mean a surface obtained from $\mathbb P^1_\Z$ by finitely many blowups of this kind. Its marked components are the strict transform of the fiber over $p$, the exceptional curves, which together are the \emph{vertical} components, and the section $Z=0$. In the order of their slopes the marked components form a \emph{chain}: two of them meet if and only if they are consecutive. We call it the chain over $p$ at $Z=0$. The chain at $Z=\infty$ is defined in the same way, with $1/Z$ in place of $Z$.

Let $A$ be continuous piecewise affine on $[0,\infty)$, zero at zero, with finitely many rational breaks and constant near infinity. On a model containing these breaks among the slopes of its marks put
\[
           E_p(A)=\frac1{\sqrt{\log p}}
                  \sum_{(d,a),\ d>0}d A(a/d)\,C_{d,a},
\]
where $C_{d,a}$ is the component with the indicated mark. The section is given the coefficient zero. We refer to such combinations of components, with real or complex coefficients, and to their limits in the completion of Proposition~\ref{prop:rvmodel}, as \emph{classes}. For distinct components we count each intersection point with its multiplicity times the logarithm of the cardinality of its residue field. Thus a transverse intersection at a rational point over $p$ has weight $\log p$. The self-intersections are determined by the vanishing of the intersection of each vertical component with the whole fiber.
\end{para}

We now compute the intersection numbers of the classes $E_p(A)$ and describe their pullbacks by the maps $\pi_n\colon Z\mapsto Z^n$. By the \emph{normalized pullback} we mean the pullback divided by $\sqrt n$.

\begin{prop}\label{prop:rvmodel}
For functions $A,B$ as above the classes are compatible under pullback to finer models. One has
\begin{equation}\label{eq:rvdir}
 -E_p(A)\cdot\overline{E_p(B)}
       =\int_0^\infty A'(u)\overline{B'(u)}\,du .
\end{equation}
Write $\mathscr E_p y$ for the class of the primitive of $y$ vanishing at zero, by completion in this norm. For $n\ge1$ normalized pullback by $\pi_n:Z\mapsto Z^n$ acts on $y$ by
\[
          V_{\log n} y(u)=\sqrt n\,y(nu).
\]
Its unitary extension to real parameters is $V_t y(u)=e^{t/2}y(e^t u)$.
\end{prop}

We call the function $y=A'$ the \emph{slope function} of the class $E_p(A)=\mathscr E_py$. By \eqref{eq:rvdir} the negative of the intersection form is the inner product of $L^2(0,\infty)$ on slope functions, and we refer to $L^2(0,\infty)$ as the completed space of slopes. The operator $V_{\log n}$ is denoted by $U_{\log n}$ in \cite[Prop.~3.20]{D}; here the letter $U$ denotes the lattice of \S~\ref{par:restriction}.

\begin{proof}
On a linear interval the coefficient at the inserted mark, before dividing by $\sqrt{\log p}$, is the sum of the old coefficients. Indeed, if $A(u)=\alpha u+\beta$ between two consecutive slopes, the coefficient $dA(a/d)=\alpha a+\beta d$ is a linear function of the mark $(d,a)$ in the corresponding sector. This holds also on the last interval, because the function is constant there and the horizontal coefficient is zero. This is exactly the total transform rule at a transverse intersection. Hence the pullback of $E_p(A)$ to a finer model is the class $E_p(A)$ of that model.

Order the vertical components by slope $u_i=a_i/d_i$ starting at $u_0=0$, and write $C_i$ for the component with slope $u_i$. Successive vertical neighbors meet with intersection $\log p$, and no other distinct vertical components meet. The whole fiber $\sum_i d_i C_i$ is the divisor of $p$, hence its intersection with each vertical component is zero. These equations determine the diagonal entries, including at the two ends: they give
\[
 d_i\,C_i\cdot C_i=-(d_{i-1}+d_{i+1})\log p ,
\]
where $d_{-1}=0$ and where $d_{i+1}$ is replaced by zero for the last vertical component, whose other neighbor is the section. Expanding the intersection and using the equations yields
\[
 -E_p(A)\cdot\overline{E_p(B)}
  =\sum_i d_i d_{i+1}
       (A(u_{i+1})-A(u_i))\overline{(B(u_{i+1})-B(u_i))}.
\]
In detail, with $c_i=d_iA(u_i)$ and $c_i'=d_i\overline{B(u_i)}$ the left side is
\begin{align*}
 &\sum_i c_ic_i'\,\frac{d_{i-1}+d_{i+1}}{d_i}-\sum_i\big(c_ic_{i+1}'+c_{i+1}c_i'\big)\\
 &\qquad=\sum_i d_id_{i+1}\Big(A(u_i)\overline{B(u_i)}+A(u_{i+1})\overline{B(u_{i+1})}
     -A(u_i)\overline{B(u_{i+1})}-A(u_{i+1})\overline{B(u_i)}\Big),
\end{align*}
where the second sum on the left and the sum on the right are over the pairs of consecutive vertical components. Now $u_{i+1}-u_i=1/(d_i d_{i+1})$, because consecutive marks have determinant one, and $A,B$ are affine between $u_i$ and $u_{i+1}$. The last half-line has zero derivative, proving \eqref{eq:rvdir}. The only constant function with $A(0)=0$ is zero, so that the right side of \eqref{eq:rvdir}, for $B=A$, is the square of a norm on these classes. Since step functions with rational breaks and compact support are dense in $L^2(0,\infty)$, the completion is isometric to this space of slopes. The coefficient at any fixed mark is continuous in this norm, by $|A(u)|\le\sqrt u\,\|A'\|_2$.

For the power map we use the common refinement described in \cite[Prop.~3.20]{D}. The reason for the change of slope is that the orders of $p,Z^n$ on a component marked $(d,a)$ are $(d,na)$. Insert on the source the inverse images of all target slopes, and subdivide as above. Each pair of consecutive source marks then maps into a single target cone, that is, the sector spanned by two adjacent target marks. For example, let the adjacent target marks be $(d,a),(e,c)$, with $dc-ea=1$. The local equations of their components in this chart can be taken to be $p^cZ^{-e}$ and $p^{-a}Z^d$. Indeed their orders on the two components are $(1,0)$ and $(0,1)$, respectively. On replacing $Z$ by $Z^n$, their orders along a source component with mark $(d',a')$ are
\[
 cd'-ena',\qquad dna'-ad'.
\]
These are precisely the two coefficients in
\[
 (d',na')=(cd'-ena')(d,a)+(dna'-ad')(e,c).
\]
Both are non-negative at either end of the source sector. Thus the two substituted monomials are regular in its chart. This gives the morphism. Along the vertical component marked $(d',a')$ on the source the coefficient of the pullback is $d'A(na'/d')/\sqrt{\log p}$. Thus
\[
           n^{-1/2}\pi_n^* E_p(A)=E_p(n^{-1/2}A(n\,\cdot\,)).
\]
Differentiating gives the stated formula, since the derivative of $n^{-1/2}A(nu)$ is $\sqrt n\,A'(nu)$. Substitution in \eqref{eq:rvdir} proves unitarity, including surjectivity by inverse dilation in the completion. Integer pullbacks and their inverses give positive rational dilations. Their logarithms are dense in $\R$, and continuity on compactly supported continuous vectors, followed by density, proves the extension.
\end{proof}

The change of variable $x=e^{-u}$ now turns translation into normalized pullback. This gives the following interpretation of $R_h$ on a single chain.

\begin{cor}\label{cor:slope}
For $h$ in our class of test functions let $y_h(x)=x^{-1/2}h(-\log x)$, $x>0$. Then
\[
    R_h(t)=-\mathscr E_p y_h\cdot\mathscr E_p y_{\tau_t h},
 \qquad y_{\tau_t h}(x)=e^{t/2}y_h(e^t x)=V_ty_h(x).
\]
In particular at $t=\log m$ the second class is obtained by normalized pullback under $Z\mapsto Z^m$.
\end{cor}
\begin{proof}
Substitution $x=e^{-u}$ gives $\int_0^\infty y_h^2=\int_\R h^2$, so that $y_h$ belongs to $L^2(0,\infty)$. The same substitution in the product gives the assertion by \eqref{eq:rvdir} and evenness of $R_h$: the integral of $y_hy_{\tau_th}$ is $\int_\R h(u)h(u-t)\,du=R_h(-t)$.
\end{proof}

\begin{para}\label{par:slopef}
For the test function in \eqref{eq:test} the slope function is particularly simple. Up to endpoints,
\[
 y_f=\one_{[1/2,1)},\qquad
 y_f=2^{-1/2} V_{\log2}\one_{[1,2)} .
\]
In fact $V_{\log2}\one_{[1,2)}(x)=\sqrt2\,\one_{[1,2)}(2x)$. Thus the ordinary slope function is obtained from the first unit interval of the finite model in \cite[Thm.~3.22]{D} by normalized pullback under $Z\mapsto Z^2$ and multiplication by $2^{-1/2}$. The two slope functions which together represent its Weil pairing will be given in Proposition~\ref{prop:zwlbridge}.

One can see the interval on a model with just two blowups. Blow up the point where the section meets the original fiber, and then the point where the first exceptional curve meets the strict transform of that fiber. The marks, ending with the section, are
\[
             (1,0),\quad (2,1),\quad (1,1),\quad (0,1).
\]
The primitive $\int_0^x y_f(v)\,dv$ has values $0,0,1/2$ at the three vertical marks. Thus $\mathscr E_p y_f$ is the strict transform of the first exceptional curve divided by $2\sqrt{\log p}$. Its squared length is $1/2$, since the curve has self-intersection $-2\log p$. This gives $R_f(0)$. For $m\ge2$ the slope function after normalized pullback is supported on $[1/(2m),1/m]$. The two slope functions have disjoint supports up to endpoints, giving $R_f(\log m)=0$. This last vanishing concerns the ordinary intersection on one chain. The mixed intersection on the two chains will involve a second function as well.
\end{para}

\subsection{Restrictions of the determinant line}\label{subsec:restriction}

In this subsection we define a multiplication $M_m$ on a lattice $U$ of rank four for every integer $m\ge2$, and we compute the index of its image. Half the logarithms of these indices are the Dirichlet coefficients of $-\zeta_K'/\zeta_K$, which occur in the explicit formula.

\begin{para}\label{par:restriction}
\emph{Restriction to a pair of conjugate points.} For $\delta=\pm1$ write
\[
 d_\delta(Z)=Z^2-\delta\sqrt2 Z+1,\qquad
 U=\mathcal O[Z]/(d_+(Z)).
\]
The two roots of $d_+$ are $\zeta_8^{\pm1}$, where $\zeta_8=\exp(2\pi i/8)$. Those of $d_-$ are $\zeta_8^{\pm3}$. Raising a primitive eighth root of unity to an odd prime power $p^j$ multiplies the sign of its pair by $\chi_8(p^j)$. Since $d_+$ is monic of degree two, $U$ is a free $\mathcal O$-module with basis $1,Z$, hence a free $\Z$-module of rank four; its determinant line is $\bigwedge^4_\Z U$.

For an odd prime $p$, $j\ge1$, let $M_{p^j}$ be multiplication on $U$ by
\[
              \frac{d_+(Z^{p^j})}
                    {d_{\chi_8(p)}(Z^{p^{j-1}})} .
\]
This is a polynomial over $\mathcal O$. Indeed every root of the denominator is a root of the numerator, the denominator has simple roots and is monic. For $p=2$ use $d_+(Z^{2^j})$, and for integers $m>1$ other than prime powers set $M_m=1$. We call $M_m$ the \emph{restriction} at $m$. For a prime power we pull back the equation $d_+=0$ by $Z\mapsto Z^{p^j}$. At an odd prime we divide the resulting polynomial by $d_{\chi_8(p)}(Z^{p^{j-1}})$ before passing to $U$. At the ramified prime $2$ we pass to $U$ without this division.
\end{para}

The index of the image of $M_m$ distinguishes the splitting types of $p$ when $m=p^j$ with $j$ odd. For even $j$ the distinction between split and inert primes disappears.

\begin{prop}\label{prop:indices}
Write $\Lambda(p^j)=\log p$ and $\Lambda(m)=0$ otherwise. The maps $M_m$ are injective, and
\begin{equation}\label{eq:index}
  \ell(M_m):=\tfrac12\log\#(U/M_mU)=(1+\chi_8(m))\Lambda(m).
\end{equation}
For $m=p^j$ odd the image is $pU$ if $\chi_8(p^j)=1$ and $U$ otherwise. For $m=2^j$ the image is $\sqrt2 U$.
\end{prop}
\begin{proof}
Evaluate in the embedding $U\subset\Q(\zeta_8)$ given by $Z=\zeta_8$. This is an embedding since $d_+$ is irreducible over the real field $K$. Suppose first that $p$ is odd. Write $\delta=\chi_8(p)$, $x=\zeta_8^{p^{j-1}}$, $y=x^p$. Then $x$ is a root of $d_\delta$ or of $d_{-\delta}$ according as $\chi_8(p^j)=1$ or $-1$, and $y$ is a root of $d_+$ or of $d_-$ in the two cases. If $\chi_8(p^j)=1$ both polynomials vanish. Taking the ratio of their derivatives with respect to $Z$ gives
\[
          p\,\frac yx\,\frac{2y-\sqrt2}{2x-\delta\sqrt2}.
\]
Since $y^2+1=\sqrt2y$ and $x^2+1=\delta\sqrt2x$, the last quotient is
\[
  \frac{y-y^{-1}}{x-x^{-1}}=
  \begin{cases}
     1&\text{if }p\equiv1,3\pmod8,\\
    -1&\text{if }p\equiv5,7\pmod8 .
  \end{cases}
\]
Indeed $x^4=-1$, so for $p\equiv1,3,5,7\pmod8$ we have $y=x,-x^{-1},-x,x^{-1}$, respectively. In particular the multiplier is $p$ times a unit of $U$.

If $\chi_8(p^j)=-1$ neither polynomial vanishes and their values are $-2\sqrt2 y$ and $-2\delta\sqrt2 x$, by the equations $y^2+1=-\sqrt2y$ and $x^2+1=-\delta\sqrt2x$. The multiplier is then $\delta y/x$. In both cases $y/x$ is a power of $\zeta_8$ and is a unit of $U$.

At $p=2$ the values for $j=1$, $j=2$, $j\ge3$ are $-\sqrt2\,\zeta_8^2$, $2+\sqrt2$, $2-\sqrt2$, respectively, all associates of $\sqrt2$. Indeed $2\pm\sqrt2=\sqrt2(\sqrt2\pm1)$ and the two factors $\sqrt2\pm1$ are units. Using the basis $1,Z$ over $\mathcal O$, we obtain $[U:pU]=p^4$ and $[U:\sqrt2 U]=|\mathcal O/\sqrt2\mathcal O|^2=4$. Every multiplier is non-zero, so the maps are injective, and taking half the logarithm of each index proves \eqref{eq:index}.
\end{proof}

Thus $\ell(M_m)$ is the coefficient of $m^{-s}$ in the Dirichlet series $-\zeta_K'(s)/\zeta_K(s)$. We call $\ell(M_m)$ the \emph{degree} of the restriction $M_m$.

\begin{examplex}\label{ex:threeandseven}
Consider the primes $3$ and $7$ of \cite[\S3.23]{D}. For the factor $L(s,\chi_8)$ alone their first coefficients in $-L'/L$ are $-\log3$ and $\log7$. Adding the coefficients of $-\zeta'/\zeta$ cancels the former and doubles the latter. Accordingly $M_7$ has index $7^4$ and $M_3$ is an isomorphism. The map $Z\mapsto Z^3$ exchanges the two pairs of roots. Its square returns the original pair to itself, so $M_{3^2}$ has index $3^4$. Thus the first non-zero coefficient at $3$ is $2\log3$ at the argument $9$.
\end{examplex}

\begin{para}\label{par:kernels}
\emph{Successive kernels.} For a real test function $h$ put
\[
                D(h)=\sum_{m\ge2}\ell(M_m)
                                 \frac{R_h(\log m)}{\sqrt m}.
\]
This converges absolutely because $|R_h(t)|\ll_h e^{-a|t|}$ with $a>1/2$, by the weighted integral and supremum bounds for $h$. By Corollary~\ref{cor:slope} the coefficient of $\ell(M_m)$ is $-m^{-1/2}$ times the intersection with the normalized pullback. To realize the sum by determinant lines, truncate it and approximate the positive and negative parts of each coefficient $R_h(\log m)/\sqrt m$ from below by multiples of $1/l$, for a positive integer $l$. We make two lists, including $m$ as many times as the respective numerators. If $B_0$ is the product of the preceding multiplications, the map
\[
           B_0U\longrightarrow U/M_mU,\qquad
                       B_0x\longmapsto x\bmod M_mU
\]
is well defined and onto with kernel $B_0M_mU$. Thus the index is multiplied by $\#(U/M_mU)$ at this step. On taking the fourth exterior power over $\Z$, the sublattice in the determinant line has the same index, by the determinant formula for an integral matrix. The difference of the logarithms of the two final indices divided by $2l$ tends to the truncated sum. One lets $l\to\infty$ first and then removes the truncation. The sign belongs to a difference of two degrees: no ordering of the two lattices is implicit in this construction. An explicit choice of $l$ and of the truncation is made after the proof of Theorem~\ref{thm:zwjsparse}.
\end{para}

\subsection{The explicit formula}\label{subsec:explicit}

The explicit formula of Weil for a number field is recalled here and applied to the function $R_h$ of a test function $h$.

\begin{para}\label{par:BF}
\emph{The formula of Weil.} We use the explicit formula in the following form; see \cite[\S2, (1)--(2)]{BF}. Let $F$ be a number field of degree $n$ with $r_1$ real places and discriminant $d_F$. Let $G$ be an even real function on $\R$ which satisfies the regularity conditions of \cite[\S2]{BF}; these are verified for our functions in the proof of Proposition~\ref{prop:explicit}. Put $\Phi(s)=\int_\R G(v)e^{(s-1/2)v}\,dv$. Then, with $\rho$ running over the non-trivial zeros of $\zeta_F$ and $\mathfrak p$ over the prime ideals of $F$,
\begin{align*}
 \sum_\rho\Phi(\rho)
  & =\Phi(0)+\Phi(1)
    -2\sum_{\mathfrak p}\sum_{j\ge1}\frac{\log N\mathfrak p}{(N\mathfrak p)^{j/2}}\,G(j\log N\mathfrak p)\\
  &\quad+G(0)\Big(\log|d_F|-n\gamma_E-n\log(8\pi)-\frac{r_1\pi}2\Big)\\
  &\quad+r_1\int_0^\infty\frac{G(0)-G(v)}{2\cosh(v/2)}\,dv
   +n\int_0^\infty\frac{G(0)-G(v)}{2\sinh(v/2)}\,dv .
\end{align*}
The same formula holds for $\Q$, with $n=r_1=1$ and $d_F=1$. In the general formula the sum over zeros is taken in order of increasing $|\Im(\rho)|$. For $G=R_h$ it converges absolutely by \S~\ref{par:tests}, since its terms are products of two transforms.
\end{para}

\needspace{7\baselineskip}
For the field $K$ and the function $G=R_h$ this formula takes the following form, in which $D(h)$ is the sum over the restrictions defined in \S~\ref{par:kernels}.

\begin{prop}\label{prop:explicit}
Put
\begin{align*}
 k_\infty(v)&=\frac1{2\sinh(v/2)}+\frac1{2\cosh(v/2)},\\
 c_\infty&=\log8-2\gamma_E-2\log(8\pi)-\pi,\\
 A_\infty(h)&=c_\infty R_h(0)
           +2\int_0^\infty k_\infty(v)(R_h(0)-R_h(v))\,dv .
\end{align*}
For every test function in our class,
\begin{equation}\label{eq:explicit}
 \mathcal W_K(h,h)=2\Phi_h(1)\Phi_h(0)+A_\infty(h)-2D(h).
\end{equation}
In particular
$g_0=3\log3-\tfrac32\log2-\log\pi-\gamma_E$.
\end{prop}
\begin{proof}
Apply Weil's explicit formula in the normalization of \cite[\S2, (1)]{BF}, recalled in \S~\ref{par:BF}, with the function $R_h$. We check the hypotheses, since the subsequent averages have non-compact support. With $\widetilde h(u)=h(-u)$, the function $R_h=h*\widetilde h$ is continuous and even. Its derivative is the convolution of $dh$ with $\widetilde h$, and is integrable with weight $e^{a|u|}$. The second derivative is a convolution of two finite measures, so the first derivative has a representative of bounded variation. For $v>0$ the difference quotient $(R_h(v)-R_h(0))/v$ is $\int_0^1R'_h(tv)\,dt$. Its variation on the positive half-line is bounded by the variation of $R'_h$. For $1/2<a'<a$, $e^{a'v}R_h(v)$ is integrable there and has integrable derivative. These are the required conditions.

The transform of $R_h$ is $\Phi_h(s)\Phi_h(1-s)$ by Fubini, so that the sum over the zeros is $\mathcal W_K(h,h)$. The pole terms give $4\int_0^\infty R_h(v)\cosh(v/2)\,dv=2\Phi_h(1)\Phi_h(0)$. The degree and the number of real places are both two, giving $A_\infty(h)$ with discriminant eight. Grouping powers of prime ideals of equal norm in the prime sum gives \eqref{eq:index} by the split, inert and ramified cases: the sum of $\log N\mathfrak p$ over the pairs $(\mathfrak p,j)$ with $(N\mathfrak p)^j=m$ is the coefficient of $m^{-s}$ in $-\zeta_K'/\zeta_K$, which is $\ell(M_m)$. We have thus proved \eqref{eq:explicit}.

For $h=f$ the function $R_f$ at $v\ge0$ is $e^{-v/2}(1-e^v/2)$ for $0\le v\le L$ and zero thereafter. In particular $D(f)=0$ and $R_f(0)=1/2$. Integrating the two terms of $k_\infty$ gives, as $\delta\to0$,
\[
  \int_\delta^\infty k_\infty(v)\,dv
    =-\log\tanh(\delta/4)+2\arctan(e^{-\delta/2})
    =\log(4/\delta)+\pi/2+o(1).
\]
Also, by $x=e^{-v}$,
\[
 \int_\delta^L k_\infty(v)R_f(v)\,dv
   =\int_{1/2}^{e^{-\delta}}\!
      \left(-\frac1x+\frac1{2(1-x)}+\frac3{2(1+x)}\right)dx
   =-\tfrac12\log\delta-\tfrac32\log(3/2)+o(1).
\]
Substitution and $2\Phi_f(1)\Phi_f(0)=L$ give the claimed value: by \eqref{eq:explicit},
\[
 g_0=L+\tfrac12c_\infty+\lim_{\delta\to0}\left(\int_\delta^\infty k_\infty(v)\,dv-2\int_\delta^Lk_\infty(v)R_f(v)\,dv\right)
    =L+\tfrac12c_\infty+\log4+\tfrac\pi2+3\log\tfrac32 ,
\]
and the terms with $\log2$ add up to $-\frac32\log2$.
\end{proof}

For the interval $f$ the prime sum $D(f)$ vanishes, although the discriminant enters the constant $c_\infty$. In fact $g_0=\log(27/(2^{3/2}\pi))-\gamma_E=0.53417\ldots$. Its positivity follows already from $\gamma_E<1$ and $2^{3/2}\pi e<3\cdot(22/7)\cdot(11/4)<27$. The prime sums will enter when we pair $f$ with a translate.

\subsection{The intersection formula on both branches}\label{subsec:branches}

We extend the intersection formula of \cite{D} for Weil's pairing to the test functions of \S~\ref{par:tests}.

\begin{para}\label{par:returning}
\emph{Returning to the first paper.} For compactly supported test functions of bounded variation the line $\Re(s)=3/2$ in \cite[Thm.~3.21]{D} gives the weights $e^u,e^{-u}$ on the two branches. As in \cite{D}, the two \emph{branches} are the two chains at $Z=0$ and at $Z=\infty$; we call them the first and the second branch. Here a successive average can have a tail of order a polynomial times $e^{-3u/5}$ at $+\infty$, so multiplication by $e^u$ may take it out of $L^2$. We move the line to $\Re(s)=1/2+\sigma$, with $\sigma$ small enough for both weighted functions to belong to $L^2$ and large enough for absolute convergence of the Euler product. The logarithmic derivatives of the two completions add. Consequently we use one common first branch and the sum of the two second branches for the product.
\end{para}

Weil's pairing is the negative of a sum of two intersections. We intersect the first branch of the class of $h$ with the pullback by inversion of the second branch of the class of $l$, and then interchange $h$ and $l$. Recall that $\Xi_K$ is the entire function of Theorem~\ref{thm:zwddegrees} and that the classes on a single chain were constructed in Proposition~\ref{prop:rvmodel}. We call $-Z_\sigma(h)\cdot\iota^*Z_\sigma(l)$ the \emph{mixed intersection} of the classes of $h$ and $l$.

\begin{prop}\label{prop:zwlbridge}
Let $h,l$ be real functions whose absolute values and total
variation measures are integrable with weight $e^{a|u|}$ for
some $a>1/2$. Fix $1/2<\sigma<a$. At any fixed prime use two
chains as in Proposition~\ref{prop:rvmodel}, over $Z=0$ and $Z=\infty$,
using the same subdivisions on both sides.
For $d=0,\infty$ write $\mathcal L^d h$ for the class with slope function
$x^{-1/2}h(-\log x)$ on the corresponding chain, using $1/Z$
as coordinate on the second. Inversion $\iota$ exchanges them.
With $\widehat h(y)=\int e^{iyu}h(u)\,du$ put
\[
 A_h(u)=e^{\sigma u}h(u),\qquad h_-(u)=e^{-\sigma u}h(u),
 \qquad
 \widehat B_h(y)=
 \frac{\Xi_K'}{\Xi_K}(1/2+\sigma-iy)\widehat{h_-}(y).
\]
Then $Z_\sigma(h)=\mathcal L^0 A_h+\mathcal L^\infty B_h$
is defined in the completion for negative intersection and
\begin{equation}\label{eq:zwlbridge}
 \mathcal W_K(h,l)=-Z_\sigma(h)\cdot\iota^* Z_\sigma(l).
\end{equation}
For $l=h$ the Euler product terms of the right side sum to
$-2D(h)$. In particular the mixed intersection is independent
of $\sigma$ in the indicated interval.
\end{prop}
\begin{proof}
Both weighted functions $A_h$ and $h_-$ are integrable and square integrable. Their distributional derivatives have finite total variation by the product rule, so their transforms are $O((1+|y|)^{-1})$. The logarithmic derivative on the indicated line is $O_\sigma(\log(2+|y|))$ by Stirling's formula and the absolutely convergent Euler product. Thus $B_h$ is square integrable by Plancherel, and real by conjugation symmetry.

Integrate $\Phi_h(s)\Phi_l(1-s)\Xi_K'(s)/\Xi_K(s)$ up the line $\Re(s)=1/2+\sigma$ and down its reflection in the critical line, with the factor $1/(2\pi i)$. The transform bounds are uniform throughout the intervening strip. The entire completion has order at most one by the integral of Theorem~\ref{thm:zwddegrees}, since on $|s|=R$ the logarithm of its maximum is $O(R\log(2+R))$ by the substitution $x=e^{|u|}$. The horizontal integrals tend to zero along heights separated from all zero ordinates by $\gg1/\log(2+|y|)$. Indeed the local count is $O(\log(2+|y|))$ by Jensen's formula as in Lemma~\ref{lem:zwhdisk}, and subtraction of the logarithmic derivative at the same height and real part two in the Hadamard expansion gives $O_\sigma(\log^2(2+|y|))$ at those heights. For this subtraction the ordinates within one contribute $O(\log^2(2+|y|))$ and the remaining differences are bounded by a constant times the sum of inverse squares of distances to the ordinates, hence by $O_\sigma(\log(2+|y|))$. The residues give the left side of \eqref{eq:zwlbridge}, because the residue of $\Xi_K'/\Xi_K$ at a zero is its multiplicity.

By $\Xi_K(s)=\Xi_K(1-s)$ the integral on the reflected line gives the same right-line integral with $h,l$ exchanged. At $s=1/2+\sigma+iy$ the product of the transforms is $\widehat A_h(y)\overline{\widehat{l_-}(y)}$, since $\Phi_h(1/2+\sigma+iy)=\widehat A_h(y)$ and $\Phi_l(1/2-\sigma-iy)=\overline{\widehat{l_-}(y)}$ for real $l$. Note the sign of $iy$ in the definition of $B_l$. Conjugation gives
\[
 \widehat A_h(y)\overline{\widehat B_l(y)}
    =\Phi_h(s)\Phi_l(1-s)\frac{\Xi_K'}{\Xi_K}(s),
             \qquad s=1/2+\sigma+iy,
\]
since $\Xi_K(\overline s)=\overline{\Xi_K(s)}$. Also $ds/(2\pi i)=dy/(2\pi)$ on this line. Thus Plancherel gives $\langle A_h,B_l\rangle+\langle B_h,A_l\rangle$, with the ordinary real $L^2$ inner product. On a common model the two chains share the strict transform of the original fiber. Its coefficient in either class is zero because the primitive of each slope function vanishes at zero. The exceptional curves above $0$ are disjoint from those above $\infty$. The two spaces of classes are therefore orthogonal, also after completion. Inversion carries a slope function on one chain to the same slope function on the other. Thus the two inner products are precisely the two terms of $-Z_\sigma(h)\cdot\iota^* Z_\sigma(l)$ by \eqref{eq:rvdir}.

Finally the prime part of $B_h$ is the $L^2$ convergent series
\[
      -\sum_{m\ge2}\ell(M_m)m^{-1/2-\sigma}\tau_{\log m}h_- .
\]
This follows from the Euler product and \eqref{eq:index}, since $m^{iy}\,\widehat{h_-}(y)$ is the transform of $\tau_{\log m}h_-$. The mixed inner product with $A_h$ cancels $m^{-\sigma}$, since
\[
     \langle A_h,\tau_{\log m}h_-\rangle
             =m^\sigma\int h(u)h(u-\log m)\,du
             =m^\sigma R_h(\log m).
\]
There are two equal mixed terms, which proves the assertion about $D(h)$.
\end{proof}

For $l=h$ the formula \eqref{eq:zwlbridge} is the counterpart, for the product $\zeta_K$, of the formula for the self-pairing recalled in the introduction; the decomposition into the components $E^\pm$ is carried out in Corollary~\ref{cor:zwlsign}. The following three paragraphs record how the classes $Z_\sigma(h)$ behave under translation, under the subtraction of the two degrees, and under projection to a model with finitely many blowups.

\begin{para}\label{par:translation}
\emph{The two factors in a common translation.} Translation by $t$ acts on $A_h,B_h$ by $e^{\sigma t}\tau_t$ and $e^{-\sigma t}\tau_t$, respectively, since the multiplier defining $B_h$ commutes with translations. If we translate both $h$ and $l$ by $t$, each of $\langle A_h,B_l\rangle$ and $\langle B_h,A_l\rangle$ is unchanged. The reciprocal factors cancel and ordinary translation preserves the $L^2$ inner product. The factors need not cancel in an ordinary squared length on the two chains. As we verify in Lemma~\ref{lem:zweconserve}, we may take $\sigma=11/20$ for all $h_{n,j}$ by choosing $11/20<a<3/5$. On a curve the normalized Frobenius shift already preserves the positive form on the space orthogonal to the two fibers. Here the formula shows exactly which pairing is preserved before one knows its sign.
\end{para}

\begin{para}\label{par:subtractionbranches}
\emph{The subtraction of the two degrees on the branches.} The subtraction of the two degrees acts on the two branches separately. Indeed for any test function $h$ in Proposition~\ref{prop:zwlbridge}, $r*h$ satisfies the same integrability conditions, by the decay of $r$ and the identity $d(r*h)=r*dh$. We have
\[
 A_{r*h}=(e^{\sigma\,\cdot}r)*A_h,\qquad
 B_{r*h}=(e^{-\sigma\,\cdot}r)*B_h .
\]
The first formula follows by moving the weight inside the integral. For the second, do the same with $h_-$ and use the fact that the Fourier multiplier defining $B_h$ commutes with convolution. Both weighted kernels are integrable, so these are bounded operations on the respective $L^2$ spaces. They commute with the normalized pullbacks. By Theorem~\ref{thm:zwddegrees}, $\Phi_{r*h}(\rho)=0$ for every $\rho$, so the change from $h$ to $h-r*h$ preserves all mixed pairings with test functions.
\end{para}

\begin{para}\label{par:projection}
\emph{Projection to a finite model.} Fix a finite subdivision of $[0,R]$ with rational endpoints. On both chains let $\Pi$ be the orthogonal projection onto slope functions constant on the intervals of this subdivision and zero on $(R,\infty)$. Then $\Pi$ commutes with inversion. For $E=Z_\sigma(h)$ and $E'=Z_\sigma(l)$, orthogonality gives
\[
 \big|E\cdot\iota^*E'-(\Pi E)\cdot\iota^*(\Pi E')\big|
 \le\|(1-\Pi)E\|\,\|(1-\Pi)E'\|.
\]
Indeed the two cross terms vanish and inversion preserves the norm of the second remainder. Each projected class is on a finite model by Proposition~\ref{prop:rvmodel}. Taking intervals increasing to the half-line and subdivisions of mesh tending to zero gives convergence by density.

For the exact identity of \cite[Thm.~3.22]{D} take $\sigma=1$ and project on each branch onto the span of the indicators of $[j,j+1)$ for $1\le j<N$. This projection also sets the slope function on $[0,1)$ equal to zero. The test functions there are linear combinations of
\[
 \phi_j(u)=e^{-3u/2}\one_{[j,j+1)}(e^{-u}).
\]
Indeed the first slope function of $Z_\sigma(\phi_j)$ is $x^{-1/2}A_{\phi_j}(-\log x)=x^{1-\sigma}\one_{[j,j+1)}(x)$. For $\sigma=1$ it already belongs to the indicated span. Both remainders then lie on the second branch, so inverting one makes it orthogonal to the other. The mixed intersection is therefore unchanged on this finite model.
\end{para}

\section{Successive restrictions and the sign of the pairing}\label{sec:split}

\noindent
We describe two operations which preserve the sum of the self-pairings. We then show that the exponential growth of the negative parts can be read from just the first restrictions at split primes, that is, from the restrictions $M_p$ at the first powers of split primes $p$. This is the step that allows us to select only a few degrees in each row. The main result is Theorem~\ref{thm:zwjsparse}, from which Theorem~\ref{thm:introline} follows.

In this section a restriction at a prime always means the map on $U$ of Proposition~\ref{prop:indices}. The row index $n$ counts the applications of the two operations on the test function. For every $n$ the sum \eqref{eq:zweprime} uses only the maps $M_p$ at the first powers of the primes.

\subsection{The two operations}\label{subsec:operations}

The two operations are introduced first on the square of a curve and then for the field $K$.

\begin{para}\label{par:splitcurve}
\emph{Splitting the class on a curve.} We want to replace the comparison of distant translates by self-intersections. There is a simple way to do this which keeps the sum of the self-intersections unchanged at every step.

On the real span of the classes $v_j$ in \S~\ref{par:curve}, modulo numerical equivalence, write $(v,w)=-v\cdot w$. The common shift $Sv_j=v_{j+1}$ preserves all the entries of the matrix computed there. It is well defined since a relation has norm zero and the shifted relation has the same norm. Here we use the index theorem: on this span the form $(v,w)$ is positive semidefinite, and a class of norm zero is numerically trivial. Put $P=(1+S)/2$, $Q=(1-S)/2$. The parallelogram identity gives
\[
           (Pv,Pv)+(Qv,Qv)=(v,v),
\]
since the left side is $\frac12\big((v,v)+(Sv,Sv)\big)$ and $S$ is an isometry. Since $P$ and $Q$ commute, after $n$ repetitions the $n+1$ formal products $P^jQ^{n-j}$ occur with multiplicities $\binom{n}{j}$. With $v=v_0$ all their squared lengths are non-negative and their sum, with multiplicities, is $2g$. This argument uses only the fact that $S$ is an isometry, and not a decomposition into eigenvectors.
\end{para}

\begin{para}\label{par:operations}
\emph{The two operations on the arithmetic surface.} We keep $f,g,r$ of Theorem~\ref{thm:zwddegrees} and fix $b=3/5$. For a test function $h$ put
\[
 Ph(u)=\int_0^\infty b e^{-bv}h(u-v)\,dv,\qquad Qh=h-Ph .
\]
The exponential average uses the normalized pullbacks of Corollary~\ref{cor:slope}. In the coordinate $x=e^{-u}$, the slope function $y_h(x)=x^{-1/2}h(-\log x)$ is replaced by
\[
      y_{Ph}(x)=b\int_1^\infty y_h(Yx)Y^{-b-1/2}\,dY=b\int_0^\infty e^{-bv}\,V_vy_h(x)\,dv .
\]
This is obtained by $Y=e^v$. For positive integers $m,n$, the dilation by $m/n$ is the product of the normalized pullback for $m$ and the inverse of that for $n$ in the completed space of slopes, by Proposition~\ref{prop:rvmodel}. To approximate the integral on a fixed vector, first truncate the range of $Y$. The omitted norm is bounded by the norm of the vector times the integral of $be^{-bv}\,dv$ over the omitted range. Strong continuity then allows us to use Riemann sums with rational values of $Y$. Thus both $P$ and $Q$ on that vector are limits of linear combinations of these products.

We chose $b>1/2$ so that every fixed iterate still has the two moments. The value $3/5$ leaves room for inversion on $\Re(z)=11/20$ and gives a simple bound for the tails of the prime sums. For $z=s-1/2$ with $|\Re(z)|\le1/2$, the operators $P$ and $Q$ multiply $\Phi_h(s)$ by the respective factors
\[
          \widehat P(z)=\frac{b}{b-z},\qquad \widehat Q(z)=\frac{-z}{b-z}.
\]
In particular $P$ and $Q$ preserve the simultaneous vanishing of both degrees. The identity
\begin{equation}\label{eq:zwesplit}
 \widehat P(z)\widehat P(-z)+\widehat Q(z)\widehat Q(-z)=1,\qquad
                  \widehat P(z)\widehat P(-z)=\frac{b^2}{b^2-z^2}
\end{equation}
holds throughout this strip. On the imaginary axis it is the identity of squared norms which says that $h\mapsto(Ph,Qh)$ is an isometry into the direct sum. In fact $2P-1$ is unitary on $L^2(\R)$ since its multiplier is $(b+z)/(b-z)$ there. Thus we have used the same two operations as on the curve, with this operator in place of $S$. In general $P$ and $Q$ themselves are not projections.
\end{para}

\subsection{Invariance of the sum of the intersections}\label{subsec:conserve}

Fix a translation $v$. After $n$ steps with $P$ and $Q$, the $n+1$ functions $h_{n,j}$ give the same total intersection as $g$, both on a single chain and on the two chains with inversion. The lemma gives the two sums separately. Here $g=f-r*f$ is the function of Theorem~\ref{thm:zwddegrees}, and $K_0$ is the weight of \eqref{eq:zwdC}.

\begin{lem}\label{lem:zweconserve}
For $0\le j\le n$ put
\[
 h_{n,j}=\binom nj^{1/2}P^jQ^{n-j}g,\qquad
 H_{n,j}=\mathcal W_K(h_{n,j},h_{n,j}),\qquad
 R_h(v)=\int_\R h(u)h(u+v)\,du.
\]
Then for all real $v$
\begin{align}
 \sum_{j=0}^n R_{h_{n,j}}(v)&=R_g(v),\qquad
 \sum_{j=0}^n\mathcal W_K(\tau_v h_{n,j},h_{n,j})=C(v).
                                                   \label{eq:zweconserve}
\end{align}
In particular the sum of the $H_{n,j}$ is always $g_0$.
If $w_\rho=b^2/(b^2-(\rho-1/2)^2)$, one has
\begin{equation}\label{eq:zwebern}
 H_{n,j}=\binom nj\sum_\rho K_0(\rho)
                        w_\rho^j(1-w_\rho)^{n-j}.
\end{equation}
\end{lem}
\begin{proof}
Fix $1/2<a<b$. The function $g$ and its distributional derivative, the latter a measure, are integrable with weight $e^{a|u|}$. This follows from the compact support of $f$, its bounded variation, and the decay of $r$. The same holds after convolution with either $b e^{-bu}\one_{u\ge0}\,du$ or its difference from the Dirac measure at zero, by the inequality $e^{a|u+v|}\le e^{a|u|}e^{a|v|}$. Hence every $h_{n,j}$ belongs to the class of \S~\ref{par:tests}, with the same $a$. Thus integration by parts gives the same transform bound as for $f$ for each fixed iterate. All the integrals defining the functions $R_{h_{n,j}}$ and all the zero sums in the assertion converge absolutely. The first equality follows from Plancherel by summing $\binom nj |\widehat P(i\xi)|^{2j}|\widehat Q(i\xi)|^{2(n-j)}$ before integration. The sum is one by \eqref{eq:zwesplit}, since $\widehat P(-i\xi)=\overline{\widehat P(i\xi)}$ and similarly for $\widehat Q$. On substituting $\rho$ and $1-\rho$ in the two transforms for $h_{n,j}$, their product is the term in \eqref{eq:zwebern} because $\Phi_g(\rho)=\Phi_f(\rho)$ and $\widehat Q(z)\widehat Q(-z)=1-w_\rho$ at $z=\rho-1/2$. Translation inserts the common factor $e^{(\rho-1/2)v}$, and the binomial theorem, applied at each zero, gives the second equality. On the imaginary axis the terms in the first binomial expansion are non-negative. At a zero off the critical line the individual terms in the second expansion can be complex.
\end{proof}

\needspace{9\baselineskip}
To distinguish the terms of the second sum in \eqref{eq:zweconserve}, multiply its term of index $j$ at $v=0$ by $e^{ij\alpha}$. The resulting polynomial in $e^{i\alpha}$ can also be evaluated at the real places by means of the measure $\mu_\alpha$ of \S~\ref{intro:approx}.

To see why $B(u)=\tfrac b2 e^{-b|u|}$ occurs, consider just the first row. The two arguments in $\mathcal W_K(Pg,Pg)$ are translated by independent variables of integration. By \eqref{eq:zwdsub} only their difference matters. For a difference $u\ge0$ the density is
\[
           \int_0^\infty b^2e^{-b(u+2v)}\,dv
                      =\tfrac b2e^{-bu},
\]
and interchanging the variables gives the same density at $-u$. Absolute convergence follows from \eqref{eq:Ctrivial} and $b>1/2$. Consequently
\[
 H_{1,1}=\int_\R C(u)B(u)\,du,\qquad
 H_{1,0}=C(0)-\int_\R C(u)B(u)\,du,
\]
the second equality following from \eqref{eq:zweconserve}. Thus $H_{1,0}+e^{i\alpha}H_{1,1}=\int_\R C\,d\mu_\alpha$. Repeating the two operations leads to convolution powers of this same measure.

\begin{prop}\label{prop:link}
For the measure $\mu_\alpha$ in the introduction one has
\begin{equation}\label{eq:link}
  \int_\R C(u)\,d\mu_\alpha^{*n}(u)
    =\sum_{j=0}^n e^{ij\alpha} H_{n,j}
    =\sum_{j=0}^n e^{ij\alpha}
                \big(A_\infty(h_{n,j})-2D(h_{n,j})\big).
\end{equation}
One can subtract any finite linear combination of translates
of $r$ from the measure on the left. Moreover
$\sum_j |A_\infty(h_{n,j})|\ll1$ uniformly in $n$.
\end{prop}
\begin{proof}
The transform of $B$ at $\rho-1/2$ is $w_\rho$. Use $\mu_\alpha=(\delta_0-B)+e^{i\alpha}B$ and expand by the binomial theorem. Integration of \eqref{eq:zwdC} term by term is justified by $\sum_\rho |K_0(\rho)|<\infty$ and the finite weighted norm of every fixed convolution power. This proves the first equality by \eqref{eq:zwebern}; the second follows from \eqref{eq:explicit}, since both degrees vanish. The change of measure is justified by \eqref{eq:zwdnull}, which gives $\int_\R C(u)\,\tau_ar(u)\,du=0$ for every real $a$. Finally,
\[
            R_h(0)-R_h(v)=\tfrac12\|\tau_v h-h\|_2^2\ge0.
\]
Thus in estimating $|A_\infty(h)|$ we need only replace $c_\infty$ by $|c_\infty|$. The resulting quantities sum by \eqref{eq:zweconserve} to the same expression for $g$, which is finite by Proposition~\ref{prop:explicit}.
\end{proof}

\begin{rem}\label{rem:contraction}
In particular the absolute value of either sum in \eqref{eq:link} is bounded by $\sum_\rho|K_0(\rho)|$ times the infimum in Theorem~\ref{thm:introapprox}, by \eqref{eq:Ctrivial}. In the other direction the ordinary intersection alone gives a contraction on $L^2(\R)$ since $w(iy)\in[0,1]$ for $y\in\R$. The weighted norm involves both degrees, and the inequality for that norm requires a separate argument.
\end{rem}

\subsection{The determinant degrees}\label{subsec:cut}

We now compare the self-pairings $H_{n,j}$ with the determinant degrees $D_{n,j}$ of \eqref{eq:zweprime}, in which only the first powers of the split primes in a certain range occur. The factor $2$ in $H_{n,j}+2D_{n,j}$ comes from the equal terms $R_{h_{n,j}}(\log p)$ and $R_{h_{n,j}}(-\log p)$ in the explicit formula.

\begin{lem}\label{lem:cut}
For the determinant degrees $D_{n,j}$ of \eqref{eq:zweprime},
\begin{equation}\label{eq:zweparts}
       \sum_{j=0}^n |H_{n,j}+2D_{n,j}|
             \ll 1+n^2+(1+\sqrt n)e^{\sqrt n/2}.
\end{equation}
\end{lem}
\begin{proof}
By Proposition~\ref{prop:link} and \eqref{eq:explicit} we have $H_{n,j}=A_\infty(h_{n,j})-2D(h_{n,j})$, and the sum of the $|A_\infty(h_{n,j})|$ is bounded; hence it remains to estimate the discarded terms of $D(h_{n,j})$.

For the upper cutoff take $a=11/20$. The integral of the kernel of $P$ with the weight $e^{av}$ is $b/(b-a)=12$ and that of $Q$ in total variation is at most $13$. Hence both the weighted $L^1$ and weighted supremum norms of $h_{n,j}$ are bounded by their counterparts for $g$ times $\binom nj^{1/2}12^j13^{n-j}$. In the integral defining $R_{h_{n,j}}(v)$ the two weights together dominate $e^{a |v|}$. Summing gives
\[
 \sum_j |R_{h_{n,j}}(v)|
        \ll\min\{1,313^n e^{-11|v|/20}\}.
\]
Here $313=12^2+13^2$. The bound by a constant follows separately from Cauchy--Schwarz and the first identity of \eqref{eq:zweconserve} at $v=0$, that is, from $|R_h(v)|\le R_h(0)$ and $\sum_jR_{h_{n,j}}(0)=R_g(0)$. Thus the tail of the determinant sums is bounded in absolute value, even after summing in $j$, by
\[
       O\left(313^n\sum_{m>e^{140n}}\frac{\log m}{m^{21/20}}\right)
                   =O\big((1+n)313^n e^{-7n}\big).
\]
This bound tends to zero, since $313<e^7$. For $m\le e^{\sqrt n}$ the bound by a constant and summation over all positive integers give $O((1+\sqrt n)e^{\sqrt n/2})$. For squares up to the upper cutoff use $\sum_{p\le e^{70n}}(\log p)/p=O(1+n^2)$ even on summing over integers. For exponents at least three the bound is a constant times $\sum_{l\ge2}(\log l)l^{-3/2}/(1-l^{-1/2})<\infty$. The contribution from the powers of two is bounded by the geometric series. The remaining terms are precisely \eqref{eq:zweprime}, since $\ell(M_p)$ is $2\log p$ for a split prime $p$ and zero for an inert prime. The sum of the discarded absolute values and the bound for $A_\infty$ give \eqref{eq:zweparts}.
\end{proof}

\subsection{A sparse set of entries in each row}\label{subsec:sparse}

How many of these self-pairings must one compute? The maximum of their negative parts has the same exponential growth rate on $\mathcal J_n$ as on the full row. By Lemma~\ref{lem:cut} the same holds for the maximum of the positive parts of the determinant degrees. Recall the numbers $w_\rho$ of Lemma~\ref{lem:zweconserve}.

\begin{thm}\label{thm:zwjsparse}
Let $m=m(n)\ge2$ be any integers tending to infinity with $m^2=o(n)$. For all sufficiently large $n$ put
\[
 \mathcal J_n=\{\lfloor nc/m\rfloor+s:\ 1\le c<m,\ 0\le s<m,\
                                              c,s\in\Z\}.
\]
All these indices are between zero and $n$. With $R_*=\sup_\rho(|w_\rho|+|1-w_\rho|)$ one has
\begin{align}
 \lim_{n\to\infty}\frac1n
       \log\left(1+\max_{j\in\mathcal J_n}(-H_{n,j})_+\right)
  &=\log R_* ,\notag\\
 \lim_{n\to\infty}\frac1n
       \log\left(1+\max_{j\in\mathcal J_n}(D_{n,j})_+\right)
  &=\log R_* .                                      \label{eq:zwjsparse}
\end{align}
\end{thm}
\begin{proof}
First observe that the $m-1$ sets of consecutive indices in $\mathcal J_n$ are disjoint for large $n$. Indeed the first indices of two consecutive sets differ by at least $\lfloor n/m\rfloor$, which eventually exceeds $m$ since $m^2=o(n)$. The last index is at most $n-\lceil n/m\rceil+m-1<n$. We therefore use just $m(m-1)$ entries of the row. The choice of $c$ will determine the approximate value of $j/n$, and the small changes $s$ in $j$ will allow us to choose the sign. Put $z=\rho-1/2$. We have
\[
       (|w_\rho|+|1-w_\rho|)^2
            =1+\frac{4b^2(\Re(z))^2}{|b^2-z^2|^2}.
\]
In particular $R_*\ge1$. By \eqref{eq:zwebern} the sum of the absolute values in row $n$ is at most $R_*^n\sum_\rho |K_0(\rho)|$. This proves the upper bound for the first limit and settles it when $R_*=1$.

Suppose $1<R<R_*$. For $0<x<1$ put
\[
       B_x(w)=\left(\frac{|w|}{x}\right)^x
                \left(\frac{|1-w|}{1-x}\right)^{1-x}.
\]
For each $w=w_\rho$ both factors in the numerators are non-zero, since $\Xi_K$ is positive on the real axis by Theorem~\ref{thm:zwddegrees}, so that $\rho\ne1/2$. The maximum over $x$ is $|w|+|1-w|$, attained at $x=|w|/(|w|+|1-w|)$ by differentiation. Choose a closed interval of positive length inside $(0,1)$ on which at least one fixed value gives $B_x(w)>R$. Only finitely many distinct $w$ can reach $R$ anywhere in this interval, since $w_\rho\to0$ as $|\Im(\rho)|\to\infty$, uniformly in the real part.

Group together equal values of $w$ in \eqref{eq:zwebern}. The coefficient $a_w=\sum_{w_\rho=w}K_0(\rho)$ is non-zero: equality of $w$ gives equality of the squares $(\rho-1/2)^2$, and the reflected zeros have the same weight and the same multiplicity. For two distinct values the difference $\log B_x(w)-\log B_x(w')$ is affine in $x$. It vanishes identically only if the distances from zero and one agree, so the two values are conjugate. Removing the finitely many other ties and shrinking the interval, we have a unique maximizing pair $w,\bar w$ throughout a closed interval of positive length, and every other value is bounded there by $\lambda B_x(w)$ for some fixed $\lambda<1$. The bound is uniform even though there are infinitely many zeros. On the smaller interval the minimum of $B_x(w)$ is strictly larger than $R$. For all $w'$ for which $B_x(w')$ never reaches $R$ we can therefore use the ratio of $R$ to this minimum. For the finitely many other values outside the pair, compactness gives the uniform bound. A real $w_\rho$ would come from a zero on the critical line, since there is no real zero. It would belong to $[0,1]$ and could not give this maximum, because then $B_x(w_\rho)\le1$.

For each large $n$ choose $c/m$ in the middle third of this last interval and put $j_0=\lfloor nc/m\rfloor$. For $j=j_0+s$ the two maximizing terms together are
\[
       2|a_w|\binom nj |w|^j|1-w|^{n-j}
                        \cos(\varphi_n+s\theta),
 \qquad
       \theta=\arg\big(w/(1-w)\big),
\]
where $\varphi_n$ is the argument of $a_ww^{j_0}(1-w)^{n-j_0}$; here we use $a_{\bar w}=\overline{a_w}$. Choose $-\pi<\theta<\pi$. Then $0<|\theta|<\pi$, since $w/(1-w)=-b^2/(\rho-1/2)^2$ is non-real for any $\rho$ giving this $w$. Moving in the direction of $\theta$ until reaching $\pi$ modulo $2\pi$, and rounding the number of steps to the nearest integer, gives $0\le s\le\lceil2\pi/|\theta|\rceil$ with cosine at most $-\cos(|\theta|/2)<0$. Eventually $s<m$ and $x=j/n$ remains in the chosen interval.

Stirling's formula, uniformly there, gives
\[
        \binom nj |w|^j|1-w|^{n-j}
          =\frac{B_x(w)^n}{\sqrt{2\pi n x(1-x)}}(1+O(1/n)).
\]
For each remaining value $w'$ the ratio of the two absolute monomials is
\[
   \frac{|w'|^j|1-w'|^{n-j}}{|w|^j|1-w|^{n-j}}
    =\left(\frac{B_x(w')}{B_x(w)}\right)^n\le\lambda^n .
\]
Thus all the remaining terms have absolute sum at most $\lambda^n\sum_\rho|K_0(\rho)|$ times the left side of the Stirling estimate. This is eventually less than half the absolute contribution of the chosen pair, since $|a_w|\cos(|\theta|/2)>0$. Thus $(-H_{n,j})_+\gg_R R^n/\sqrt n$ for every sufficiently large $n$, and it remains to let $R$ increase to $R_*$.

Finally \eqref{eq:zweparts} gives $\sum_j|H_{n,j}+2D_{n,j}|\le e^{o(n)}$. Taking positive parts and maxima changes the answer by at most this error when comparing $(-H_{n,j})_+$ with $2(D_{n,j})_+$. The second limit follows, including the case $R_*=1$. Indeed, if $R_*>1$ the error is $o(R^n/\sqrt n)$ for every fixed $1<R<R_*$. If $R_*=1$ both maxima are at most $e^{o(n)}$, and the addition of one in \eqref{eq:zwjsparse} gives the required lower bound for each logarithm.
\end{proof}

\begin{para}\label{par:finiteindices}
\emph{Finite indices.} For each $n,j$ we approximate $D_{n,j}$ using two sublattices of finite index in the determinant line. For a prime occurring in \eqref{eq:zweprime} put $c_p=R_{h_{n,j}}(\log p)/\sqrt p$ and take $l=\lceil e^{141n}\rceil$. In the two lists of successive kernels in \S~\ref{par:kernels} use $\lfloor l(c_p)_+\rfloor$ and $\lfloor l(-c_p)_+\rfloor$ copies of $M_p$, respectively. If the two resulting indices on the determinant line are $I^+,I^-$, then
\[
 \left|D_{n,j}-\frac{\log(I^+/I^-)}{2l}\right|
 \le\frac{2}{l}\sum_{p\le e^{140n}}\log p
 \le 280n e^{-n}.
\]
Indeed at most one sign requires rounding at each prime, and $\ell(M_p)=2\log p$. The error tends to zero uniformly over the row. Thus the second limit of \eqref{eq:zwjsparse} is unchanged if we use these finite indices.
\end{para}

\begin{para}\label{par:comparecurve}
\emph{The comparison with the curve.} On the curve every summand is non-negative for the negative of the intersection pairing. Here a violation of the sign of sufficiently large exponential size must already be seen in a short string of consecutive values of $j$ near some fixed proportion of the row. The strings are necessary in the proof because the argument of a non-real summand changes with $j$. Their positions and lengths in Theorem~\ref{thm:zwjsparse} can be specified before the calculation of any of the determinant degrees.
\end{para}

\begin{proof}[Proof of Theorem~\ref{thm:introline}]
The second equality in \eqref{eq:zwjsparse} gives the assertion since $|w_\rho|+|1-w_\rho|=(b^2+|\rho-1/2|^2)/|b^2-(\rho-1/2)^2|$. The identity at the start of the proof of Theorem~\ref{thm:zwjsparse} shows that the supremum is one, and its logarithm zero, exactly when every zero lies on the critical line.
\end{proof}

\subsection{Comparison with other constructions}\label{subsec:compare}

We compare Theorem~\ref{thm:zwjsparse} with the constructions of \cite{Andante} and of \cite{D}, and we summarize the correspondence with the square of a curve in a table.

\begin{para}\label{par:andante}
To compare Theorem~\ref{thm:zwjsparse} with \cite[\S\S15--16]{Andante}, take the parameter denoted there by $X$ equal to $b^2$. The number attached there to a zero $\rho$ is then precisely $w_\rho$, and its contribution to the supremum defining the radius is $|w_\rho|+|1-w_\rho|$. The two sums use different families and different weights. For instance, at modulus eight the product in \cite{Andante} includes $L(s,\chi_{-4})$ and $L(s,\chi_{-8})$ as well as $\zeta$ and $L(s,\chi_8)$, with the corresponding factors at infinity. For a reflected pair of distinct zeros the weight per unit of multiplicity in \cite{Andante} is $w_\rho(1-w_\rho)$. In \eqref{eq:zwebern} each of the two zeros has weight $K_0(\rho)$, coming from the interval $f$.

When the radius exceeds one, Spencer-Buff and K\"orner \cite[Thm.~I]{Andante} give the order of the largest negative part in the whole row, including the factor $n^{-1/2}$. In Theorem~J they evaluate the generating polynomial of each row at one prescribed complex number and take a maximum over a block of degrees. In Theorem~\ref{thm:zwjsparse} we recover the exponential rate from one sign of $m(m-1)=o(n)$ prescribed entries within each row. The need to find a particular sign explains the use of consecutive values of $j$. For a related use of two consecutive values after taking linear combinations of the original terms, see \cite[Thm.~B]{Andante}.
\end{para}

\begin{para}\label{par:radiusD}
There is a direct relation with the radius used in \cite[\S3.3, Thm.~3.7]{D}. At a zero put $z=\rho-1/2$. The coordinate there is $\lambda_\rho=(z+b)/(z-b)$, so that the multiplier of $2P-1$ is $-\lambda_\rho$. Now
\[
 \frac{b^2+|z|^2}{|b^2-z^2|}
 =\frac{|z+b|^2+|z-b|^2}{2|z+b||z-b|}
 =\frac{|\lambda_\rho|+|\lambda_\rho|^{-1}}2 .
\]
Reflection about $1/2$ takes $\lambda_\rho$ to its reciprocal. If $R_b$ is the larger of the two radii $\sup|\lambda_\rho|$ for $\zeta$ and $L(s,\chi_8)$, we conclude that $R_*=(R_b+R_b^{-1})/2$, since $x+x^{-1}$ is increasing for $x\ge1$. This relates the growth of the positive parts of the selected determinant degrees to the growth of the negative part of the least eigenvalue in that theorem. The calculation does not require the sign of either pairing.
\end{para}

The following table summarizes the correspondence between the objects on the square of a curve, described in \S\S~\ref{par:curve} and~\ref{par:splitcurve}, and those introduced so far for the field $\Q(\sqrt2)$.

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{.43\linewidth}@{\hspace{.05\linewidth}}p{.50\linewidth}@{}}
\toprule
On the square of a curve & For $\Q(\sqrt2)$\\
\midrule
The two fiber intersections & The moments $\Phi_h(1),\Phi_h(0)$\\
Subtract $H+q^iV$ from $\Gamma_i$ &
Subtract $\tau_t(r*f)$ from $\tau_t f$\\
$-v_i\cdot v_j$ depends on $j-i$ &
$\mathcal W_K(\tau_tg,\tau_vg)=C(t-v)$\\
The common shift of the $v_j$ &
The unitary operator $2P-1$ on slopes\\
The sum of the squared lengths is $2g$ &
The self-pairings sum to $C(0)$\\
The index theorem gives every sign &
The sign is tested by the growth of the positive determinant degrees\\
\bottomrule
\end{tabular}
\end{center}

\section{Approximation by translates at the two real places}\label{sec:zwhstart}

\noindent
In this section we prove Theorem~\ref{thm:introapprox}, in the more precise form of Theorem~\ref{thm:zwhnorm}: the convolution powers of the measures $\mu_\alpha$ are approximated, in the weighted norm, by finite sums of translates of the positive function $r$, and the error is determined up to a factor $\exp(O(\log^2N))$ by the zeros. The proof uses a kernel $J_v$, constructed in Lemma~\ref{lem:zwhkernel}, which will be used again in Section~\ref{sec:zwistart}.

\subsection{Statement}\label{subsec:approxstatement}

We begin by describing the translates of $r$ in terms of the two real embeddings of $K$.

\begin{para}\label{par:whichtranslates}
\emph{Which translates to use.} There are two changes of the real coordinates to consider. The fundamental unit multiplies their absolute values by reciprocal factors and gives the period $2\log(1+\sqrt2)$. Multiplication of both by $e^{-a/2}$ translates the logarithm of the norm by $-a$. We give a finite list of these latter changes of metric. Their coefficients can be calculated on a line of absolute convergence of the Euler product, so that the list is specified without locating any zero.

We keep the even density $r$, put $F(v)=\int e^{vu}r(u)\,du$ and write
\[
 b=3/5,\quad B(u)=\tfrac b2 e^{-b|u|},\quad
 w(v)=\frac{b^2}{b^2-v^2},\quad
 \mu_\alpha=\delta_0+(e^{i\alpha}-1)B(u)\,du .
\]
Thus $w$ is the transform of $B$ for $|\Re(v)|<b$, and $F(v)=\Phi_r(1/2+v)=\Xi_K(1/2+v)/b_0$ is an even entire function whose zeros are the numbers $\rho-1/2$. We identify a density with its measure. The norm in \eqref{eq:zwftangent} is $\|\nu\|_*=\int e^{|u|/2}\,d|\nu|(u)$. For $0<\alpha<1$ let
\[
 M_\alpha=\max\left(1,\sup_\rho
       |1+(e^{i\alpha}-1)w(\rho-1/2)|\right).
\]
In this section we use the bilateral Laplace transform $\widehat\nu(v)=\int_\R e^{vu}\,d\nu(u)$. It is defined for $|\Re(v)|\le1/2$ when the weighted norm is finite. At $v=iy$ it agrees with the Fourier transform at $y$ in Proposition~\ref{prop:zwlbridge}. The norm is submultiplicative since $|u+t|\le |u|+|t|$, and $\widehat{\nu_1*\nu_2}=\widehat\nu_1\widehat\nu_2$ by absolute convergence. In $M_\alpha$ the term one accounts for the Dirac measure at zero. The other terms come from evaluating the transform at $\rho-1/2$, where every translate of $r$ has transform zero. We now construct a finite sum of translates and compare the remaining norm with this lower bound.
\end{para}

\begin{thm}\label{thm:zwhnorm}
Let $k\ge1$ be an integer and $N=2+k\alpha$. There are
$O(N^2)$ real numbers $a_l$ with $|a_l|\ll N$ and complex
coefficients $c_l$ for which
\begin{equation}\label{eq:zwhnorm}
 M_\alpha^k\ \le\
 \left\|\mu_\alpha^{*k}-\sum_l c_l\tau_{a_l}r\right\|_*
 \ \le\ M_\alpha^k\exp\!\big(C_1\log^2 N\big).
\end{equation}
The lower bound holds for every finite sum. The constants are
independent of $\alpha,k$. No hypothesis on the zeros, including
their multiplicities, is made.
\end{thm}

There is an interpolation condition implicit in this assertion. The transform of the difference in \eqref{eq:zwhnorm} is
\[
       \big(1+(e^{i\alpha}-1)w(v)\big)^k
                    - F(v)\sum_l c_l e^{a_l v}.
\]
Thus at $v=\rho-1/2$, if $\rho$ has multiplicity $m$, the value and the derivatives of orders $1,\ldots,m-1$ agree with those of the first term, whatever the coefficients. The question is how small the norm can be made using translates of a single function $r$. For a related interpolation problem see Pouly \cite[(1.1) and Thm.~1.4]{Pouly}, who estimates the infimum of a weighted $L^1$ norm for families of functions supported on a half-line, with conditions at the Dirichlet zeros as the modulus varies. Here the field is fixed, the weight is $e^{|u|/2}$ on the whole line and the number and location of the translates are also bounded.

The lower bound is immediate, and its proof is the first paragraph of the proof in Section~\ref{subsec:proofapprox}. For the upper bound we need three preparations: a lower bound for $|F|$ away from its zeros (Lemma~\ref{lem:zwhdisk}), a probability density $\omega$ whose transform on a fixed vertical strip decreases faster than the factor $e^{-\pi|\Im(v)|/2}$ in the estimate for $F(v)$ (\S~\ref{par:seconduse}), and the kernel $J_v$ (Lemma~\ref{lem:zwhkernel}).

\subsection{Division away from the zeros}\label{subsec:disk}

The first preparation is a lower bound for $|F|$ at a given distance from its zeros; here $F$ is the transform of $r$ introduced in \S~\ref{par:whichtranslates}.

\begin{lem}\label{lem:zwhdisk}
For $v=x+iy$, $|x|\le 1$, $0<d\le1$, at distance at least $d$
from the zeros of $F$, we have
\begin{equation}\label{eq:zwhdisk}
 e^{\pi|y|/2}|F(v)|
       \ge\exp\!\left(-C_2\log(2+|y|)\log(2/d)\right).
\end{equation}
In every fixed vertical strip $e^{\pi|y|/2}|F(v)|$ is bounded
above by a power of $2+|y|$, up to a constant.
\end{lem}
\begin{proof}
Recall $F(v)=\Xi_K(1/2+v)/b_0$. The upper bound follows from Stirling's formula for the two gamma factors and the polynomial bound in vertical strips for $\zeta_K$. The latter follows from absolute convergence on the right, the functional equation on the left and the Phragm\'en--Lindel\"of theorem applied after removing the pole. For the growth condition in that theorem, the integral defining $F$ is bounded on every fixed vertical strip, and the reciprocal gamma factors grow at most exponentially by Stirling's formula. At $2+iy$ the Euler product and its reciprocal are bounded, giving a lower bound by a negative power after the same normalization.

On the disk of radius six about $2+iy$, multiply $F$ by the constant $e^{\pi|y|/2}$. The upper bound just proved is polynomial on the entire disk, since the imaginary parts change by at most six. Jensen's formula bounds the number of zeros within radius five by $O(\log(2+|y|))$: this number, multiplied by $\log(6/5)$, is at most the logarithm of the ratio of the maximum on the circle of radius six to the modulus at the center. In coordinates with origin at $2+iy$, divide out for each zero $a$ of modulus less than five the factor
\[
                     \frac{5(z-a)}{25-\bar a z}.
\]
It has absolute value one on the circle of radius five. The quotient is holomorphic and has no zeros in the open disk. Its maximum is at most the previous upper bound $M$, and its modulus at the center is at least the previous lower bound, since each factor has modulus $|a|/5<1$ there. Denote the quotient by $Q_0$. Apply Harnack's inequality to $\log M-\log|Q_0|$, which is a non-negative harmonic function in the disk of radius five. On the disk of radius three it is at most $(5+3)/(5-3)=4$ times its value at the center. This gives a polynomial lower bound for the quotient there. At $v$ each removed factor has modulus at least $d/8$, because $|z-a|\ge d$ and $|25-\bar az|\le40$ for $|z|\le3$; here $v$ lies in the disk of radius three, since $|x|\le1$. Multiplication gives \eqref{eq:zwhdisk}.
\end{proof}

\subsection{A second use of the average over the units}\label{subsec:seconduse}

The second preparation is a probability density $\omega$, obtained from $r$ by convolution and dilation, together with decay estimates for $\omega$ and for its transform.

\begin{para}\label{par:seconduse}
On a vertical line we must divide by $F(x+iy)$, which contains the exponentially small factor $e^{-\pi|y|/2}$. To compensate for this division we shall average translates of $r$ against a density whose transform decreases faster than this factor. We also want the density itself to decrease doubly exponentially. The first property is used on the contour below, and the second will enable us to stop the integral in Section~\ref{sec:zwistart} close to its prescribed endpoint.

We normalize $r$ by its integral $F(0)$, which is positive by Theorem~\ref{thm:zwddegrees}: for a positive even integer $m_0$ let
\[
 \omega(u)=\frac{m_0}{2F(0)^{m_0}}\,r^{*m_0}(m_0u/2),\qquad
 \widehat\omega(z)=\int_\R e^{zu}\omega(u)\,du
                 =\left(\frac{F(2z/m_0)}{F(0)}\right)^{m_0} .
\]
Thus $\omega$ is an even probability density. Its transform is entire by the decay of $r$. We fix $m_0$ once and for all, large enough that
\[
                 |1+\widehat\omega(2v)|\ge1/2
                          \qquad (|\Re(v)|\le1).
\]
We verify this. For real $t$ in a bounded interval the evenness of $F$ gives $\widehat\omega(t)=(1+O(m_0^{-2}))^{m_0}=1+O(m_0^{-1})$ uniformly. For $v=x+iy$, $|x|\le1$, Cauchy--Schwarz gives
\begin{align*}
 |\widehat\omega(2v)-\widehat\omega(2iy)|^2
  &\le \int_\R |e^{2xu}-1|^2\omega(u)\,du\\
  &=\widehat\omega(4x)-2\widehat\omega(2x)+1\ll m_0^{-1}.
\end{align*}
Since $F$ is real on the imaginary axis and $m_0$ is even, $\widehat\omega(2iy)\ge0$. This proves the assertion: the modulus of $1+\widehat\omega(2v)$ is at least $1-O(m_0^{-1/2})$.

We record the two decay estimates. For some $a_1>0$,
\[
 \omega(u)\ll\exp(-a_1 e^{|u|/2}),\qquad
 |\widehat\omega(x+iy)|\ll(2+|y|)^A e^{-\pi|y|}
\]
with $A$ fixed on each fixed vertical strip. Indeed the $m_0$ arguments in the convolution sum to $m_0u/2$, so at least one has absolute value at least $|u|/2$. Integrate the other $m_0-1$ factors, bounding this one by its supremum on that set. Summing over the $m_0$ choices gives
\[
        \omega(u)\le\frac{m_0^2}{2F(0)}
                         \sup_{|t|\ge|u|/2}r(t).
\]
The first bound follows from Theorem~\ref{thm:zwddegrees}. The second follows from Lemma~\ref{lem:zwhdisk}, since raising the factor $e^{-\pi|2y/m_0|/2}$ to the $m_0$-th power gives $e^{-\pi|y|}$. This explains the factor two in the dilation.
\end{para}

\subsection{The kernel}\label{subsec:kernel}

We now define the kernel $J_v$ and prove the identity and the estimates on which the proof of Theorem~\ref{thm:zwhnorm} rests; $\omega$ is the density of \S~\ref{par:seconduse}.

\begin{lem}\label{lem:zwhkernel}
Put $c=11/20$ and, for $|\Re(v)|\le c$, define
\[
 \psi_v(u)=2\cosh(vu)\omega(u),\qquad
 r_v=\psi_v*r,\qquad D_v=(1+\widehat\omega(2v))F(v).
\]
For $D_v\ne0$ put
\[
 J_v(u)=\frac{2}{D_v}\int_{|u|}^\infty
                    \sinh(v(t-|u|))\,r_v(t)\,dt .
\]
This is an odd meromorphic function of $v$ with values in
$L^1(\R,e^{|u|/2}du)$. Its only possible poles in the strip
are at zeros of $F$. On $\Re(v)=c$ one has
\begin{equation}\label{eq:zwhkernel}
           e^{-v|\cdot|}=J_v+r*\frac{\psi_v*e^{-v|\cdot|}}{D_v}.
\end{equation}
If $v=x+iy$ is at distance at least $d$ from those zeros,
$0<d\le1$, then
\[
 |J_v(u)|\ll e^{-2|u|}
   \exp\!\left(C_3\log(2+|y|)\log(2/d)\right).
\]
In particular the same bound without $e^{-2|u|}$ holds for
$\|J_v\|_*$. The numerator satisfies, throughout the strip,
\[
             |D_vJ_v(u)|\ll\exp(-a_2 e^{|u|/3})
\]
for a constant $a_2>0$.
\end{lem}

\begin{proof}
We first prove the estimate for the numerator. The factor $2\cosh(vu)$ is bounded in absolute value by $2e^{|u|}$ even for $|\Re(v)|\le1$. Thus $\psi_v$ satisfies the first decay estimate for $\omega$ with a smaller positive constant. In the convolution $\int_\R r(t)\psi_v(u-t)\,dt$ separate the two regions $|t|\ge|u|/3$ and $|t|<|u|/3$. In the first use the bound for $r(t)$ and integrate $|\psi_v|$. In the second we have $|u-t|\ge 2|u|/3$, so we may use the bound for $\psi_v$ and integrate $r$. In both cases the result is
\[
                    |r_v(u)|\ll \exp(-a_3 e^{|u|/3})
\]
for some $a_3>0$. In the integral for $D_vJ_v(u)$ half of this decay suffices to integrate $2e^t$ on $[0,\infty)$. The other half gives the claimed bound, since $t\ge|u|$. The same estimates on compact subsets of $|\Re(v)|<1$ justify holomorphy under the integrals in the weighted space. The functions $r_v$ and $D_v$ are even in $v$, and the hyperbolic sine is odd. This proves the assertions concerning the poles and parity: the factor $1+\widehat\omega(2v)$ of $D_v$ has no zero in the strip, by the choice of $m_0$.

By convolution,
\[
   \int_\R e^{zu}r_v(u)\,du=
     \big(\widehat\omega(z-v)+\widehat\omega(z+v)\big)F(z).
\]
The value at $z=v$ is $D_v$ since $\widehat\omega(0)=1$. At $z=\rho-1/2$ the transform vanishes for every $v$. For $u\ge0$ subtract $\int_\R e^{-v|u-t|}r_v(t)\,dt$ from $e^{-vu}D_v=\int_\R e^{-v(u-t)}r_v(t)\,dt$. The integrands agree for $t\le u$, and their difference for $t>u$ is $2\sinh(v(t-u))r_v(t)$. All the functions of $u$ in \eqref{eq:zwhkernel} are even. This proves the identity on the indicated line, where $c>1/2$ ensures convergence in the weighted norm.

It remains to compensate for the division by $F(v)$. Invert the transform of $r_v$ on $\Re(z)=2$ for $u\ge0$ and on $\Re(z)=-2$ for $u<0$. These inversions follow by ordinary Fourier inversion after exponential weighting. For $z=\pm2+is$, the exponential factor in the bound for $\widehat\omega(z-v)F(z)$ is at most, by the triangle inequality $|s|\ge|y|-|s-y|$,
\[
 e^{-\pi|s-y|-\pi|s|/2}
     \le e^{-\pi|y|/2-\pi|s-y|/2}.
\]
The term with $z+v$ gives the same estimate with $-y$ in place of $y$. The remaining factors are bounded by a fixed power of $2+|s|+|y|$. Integrating in $s$ gives
\[
            |r_v(u)|\ll e^{-2|u|}(2+|y|)^{A'}e^{-\pi|y|/2}.
\]
Since $|\sinh(vt)|\le e^{ct}$ for $t\ge0$ and $c<2$, the same bound holds for $D_vJ_v(u)$. We now divide by $D_v$. The factor $|1+\widehat\omega(2v)|$ is at least $1/2$, and \eqref{eq:zwhdisk} cancels $e^{-\pi|y|/2}$. Increasing $C_3$ absorbs the polynomial factor, and integration with weight $e^{|u|/2}$ proves the remaining assertion.
\end{proof}

For $\Re(v)=c$ the bilateral Laplace transform of $e^{-v|u|}$ is $2v/(v^2-z^2)$ in $|\Re(z)|<c$. Its continuation has poles at $z=\pm v$. Subtracting the convolution in \eqref{eq:zwhkernel} multiplies this transform by $1-\widehat r_v(z)/D_v$. Since $\widehat r_v(v)=\widehat r_v(-v)=D_v$, both poles are removed. Since $\widehat r_v(\rho-1/2)=0$, the values at $z=\rho-1/2$ are unchanged. In Section~\ref{subsec:counting} we compute the transform of $J_v$ directly for $v$ throughout the strip.

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:zwhnorm}}{Proof of the theorem on finite sums of translates}}\label{subsec:proofapprox}

\begin{proof}[Proof of Theorem~\ref{thm:zwhnorm}]
The convolution power $\mu_\alpha^{*k}$ is the sum of $\delta_0$ and of a measure with a density. The coefficient of $\delta_0$ is unchanged by subtraction of densities, and the norm of a measure is at least the modulus of this coefficient. Also integration against $e^{(\rho-1/2)u}$ has norm at most one, annihilates every translate of $r$ and is multiplicative for convolution. The lower bound follows.

\smallskip\noindent
\emph{The continuous combination.}
Let
\[
       P_k(v)=\big(1+(e^{i\alpha}-1)w(v)\big)^k-1,
                  \qquad H=10+N^{1/3}.
\]
By inversion and evenness,
\[
 \mu_\alpha^{*k}-\delta_0
    =\frac1{2\pi i}\int_{c-i\infty}^{c+i\infty}
                              P_k(v)e^{-v|\cdot|}\,dv .
\]
Indeed $P_k$ is the transform of $\mu_\alpha^{*k}-\delta_0$ and is holomorphic in $|\Re(v)|<b$; the inversion integral over the line $\Re(v)=c$ represents the density at $u\ge0$, the one over $\Re(v)=-c$ represents it at $u<0$, and the substitution of $-v$ for $v$ carries the second into the first because $P_k$ is even. Here the right side is a density. For fixed $k$ the integral converges in the weighted norm, since $c>1/2$ and $P_k(v)$ is $O_k((1+|\Im(v)|)^{-2})$ on the line. Set
\begin{equation}\label{eq:zwheta}
 \eta=\frac1{2\pi i}\int_{c-iH}^{c+iH}
           P_k(v)\frac{\psi_v*e^{-v|\cdot|}}{D_v}\,dv .
\end{equation}
Here $1/2+\Re(v)=21/20$. Thus $F(v)$ on this line is given by the absolutely convergent Euler product and the factors in Theorem~\ref{thm:zwddegrees}. The other factor of $D_v$ can be calculated from the integral defining $\widehat\omega$. In fact the same line suffices to recover $r$, since
\[
        r(u)=\frac{e^{-cu}}{2\pi}
                    \int_\R e^{-iyu}F(c+iy)\,dy
\]
by Lemma~\ref{lem:zwhdisk} and Fourier inversion. Hence all terms in \eqref{eq:zwheta} are specified without locating zeros. The convolution $r*\eta$ is an integral of translates of $r$. By \eqref{eq:zwhkernel} the remaining part of the central integral is the integral of $P_k(v)J_v$.

\smallskip\noindent
\emph{The ends of the contour.}
For $|x|\le c$, $v=x+iy$, $|y|\ge H$, we have
\[
 |\Im(w(v))|\ll |y|^{-3},\qquad |w(v)|\ll |y|^{-2},\qquad
 \Re(w(v))-|w(v)|^2=\frac{b^2(y^2-x^2)}{|b^2-v^2|^2}\ge0 .
\]
Expanding the square of the modulus gives
\begin{equation}\label{eq:zwhsquare}
 |1+(e^{i\alpha}-1)w|^2
  =1-4\sin^2(\alpha/2)(\Re(w)-|w|^2)-2\sin(\alpha)\Im(w).
\end{equation}
Thus all powers up to $k$ have modulus at most $\exp(O(k\alpha/H^3))\ll1$, since $H^3\ge N\ge k\alpha$. Factoring the difference of $k$-th powers gives $|P_k(v)|\ll k\alpha |y|^{-2}$. The two tails of the original integral have total norm $O(N/H)$ since $\|e^{-v|\cdot|}\|_*=2/(c-1/2)$ on the line.

\smallskip\noindent
\emph{Surrounding the zeros.}
All the zeros of $F$ are of the form $\rho-1/2$ and lie in $|\Re(v)|<1/2$. This follows from Theorem~\ref{thm:zwddegrees}, the Euler product and reflection, with the classical argument on the edges given below in the proof of \eqref{eq:zwiregion}, which does not depend on the present approximation. Choose $d=c_1/N$ with $c_1>0$ small enough that $2d<c-1/2$. In $[H,H+1]$ choose $H'$ at distance $>4d$ from all zero ordinates. This is possible since the excluded intervals have total length $O(d\log(2+H))$ by the local count. Extending the integral of $P_kJ_v$ to $\pm H'$ changes it by a quantity whose norm is bounded by a power of $N$, by Lemma~\ref{lem:zwhkernel} with distance $c-1/2$ on the right side. The choice of $H'$ is used only to estimate the error.

In the rectangle $|\Re(v)|\le c$, $|\Im(v)|\le H'$ remove the union of disks of a common radius between $d$ and $2d$ about the distinct zeros of $F$ inside it. The disks lie in the interior. Choose the radius avoiding tangencies and triple boundary intersections, which exclude only finitely many radii. Each exposed arc is at distance at least $d$ from all zeros and within $2d$ of its own center. The sum of the arc lengths is $O(d H'\log(2+H'))$; no separation between different zeros is required.

Since $c<b$, the poles $\pm b$ of $P_k$ are outside the rectangle. The function $P_k(v)J_v$ is holomorphic on the remaining region. It is odd since $P_k$ is even and $J_v$ is odd. Substitution of $-v$ for $v$ in the downward integral on the left side gives the upward integral on the right, with the two minus signs canceling. Their sum is bounded in norm by the contributions of the horizontal sides and the exposed arcs, by Cauchy's theorem: the integral of $P_k(v)J_v$ over the boundary of the rectangle is equal to the sum of its integrals over the exposed arcs, suitably oriented. This use of Cauchy's theorem follows also by applying continuous linear functionals before integration. On the horizontal sides $P_k$ is bounded as above. On the arcs $w'$ is uniformly bounded because $c<b$, so
\[
 |P_k(v)|\le 1+(M_\alpha+O(\alpha d))^k\ll M_\alpha^k ,
\]
using $k\alpha d\ll1$ and $M_\alpha\ge1$. By Lemma~\ref{lem:zwhkernel} the norm of $J_v$ on all these paths is at most $\exp(O(\log^2 N))$. In particular, twice the norm of the integral up the right side is at most
\[
 \big(4c+O(dH'\log(2+H'))\big)\,M_\alpha^k\exp(O(\log^2 N)).
\]
The two horizontal segments account for $4c$. The bound for the arcs uses their total length, also when several of the disks overlap. The first factor can be absorbed in the exponential since $H'$ is bounded by a fixed power of $N$. Including the measure $\delta_0$ and the tails, we have proved
\[
        \|\mu_\alpha^{*k}-r*\eta\|_*
                      \le M_\alpha^k\exp(O(\log^2 N)).
\]

\smallskip\noindent
\emph{The finite list.}
On the line in \eqref{eq:zwheta}, $|P_k(v)|\le 1+\exp(O(k\alpha))$ by the boundedness of $w$, and $|D_v|^{-1}\le\exp(O(1+H))$ by the Euler product and Stirling's formula. Also $\int e^{c|u|}|\psi_v(u)|\,du\le 2\int e^{2c|u|}\omega(u)\,du\ll1$ there. Consequently for a fixed $C_4$
\[
                         |\eta(a)|\le e^{C_4N-c|a|}.
\]
Truncate $\int\eta(a)\tau_a r\,da$ to $|a|\le M$, where $M$ is an integer greater than a sufficiently large constant times $N$ and $M\ll N$. The discarded norm is less than one by $\|\tau_a r\|_*\le e^{|a|/2}\|r\|_*$ and $c>1/2$.

For real $a$ the map $a\mapsto\tau_a r$ extends holomorphically to $|\Im(a)|<\pi/2$ in the weighted space. Indeed the inverse integral for $r(u-a)$ on $\Re(z)=\pm2$ has the factor $e^{-z(u-a)}F(z)$. The exponential estimate of Lemma~\ref{lem:zwhdisk} gives convergence on compact substrips. The two formulas agree by contour displacement. For $|\Im(a)|\le1$ they give a bound $O(e^{-2|u-\Re(a)|})$, choosing the sign according to $u-\Re(a)$. Cauchy's estimate on the circle of radius one about a real $a$ therefore gives
\[
             \|(\partial_a)^m\tau_a r\|_*
                         \ll m!\,e^{|a|/2}.
\]
Divide $[-M,M]$ into intervals of length $1/2$. On each interval interpolate the translates at the $m$ midpoints of equal subintervals by a polynomial of degree at most $m-1$. The error at $a$ has norm $O(2^{-m}e^{|a|/2})$. To see this, apply a real linear functional of norm one attaining the norm of the error, then use the scalar interpolation remainder. Each of the $m$ distances in the product is at most $1/2$, and the derivative bound holds throughout the interval.

Integrating the interpolant against $\eta$ gives the desired coefficients. In detail the coefficient of a node $a_l$ on an interval $I$ of the subdivision is
\[
             \int_I\eta(a)
                  \prod_{\substack{a_j\in I\\j\ne l}}
                          \frac{a-a_j}{a_l-a_j}\,da .
\]
The total error is $O(2^{-m}e^{C_4N})$. Choose $m\ll N$ sufficiently large to make this less than one; there are $4Mm$ nodes. Absorbing the two bounded errors into the previous estimate proves \eqref{eq:zwhnorm}. We do not claim that the sum of the absolute values of the coefficients is small.
\end{proof}

\subsection{Consequences}\label{subsec:approxcons}

We first deduce Theorem~\ref{thm:introapprox} and show how to use only the zeros up to a finite height in \eqref{eq:zwftangent}. An example then shows why positivity, the two prescribed degrees and the vanishing against translates of $C$ alone do not suffice for the approximation estimate.

\begin{proof}[Proof of Theorem~\ref{thm:introapprox}]
The lower bound of Theorem~\ref{thm:zwhnorm} applies to every sum, and the upper bound applies to the sum just constructed. Taking the infimum gives the assertion.
\end{proof}

The quantity $M_\alpha$ involves all the zeros. The next statement shows that, for a given angle $\alpha$, a bound for the zeros up to a height of order $\alpha^{-1/3}$ suffices to make $M_\alpha$ so close to one that the estimate \eqref{eq:zwftangent} of Theorem~\ref{thm:introwindow} holds.

\begin{cor}\label{cor:zwhheight}
There are positive constants $a_0,A_0,A_1$ with the following
property. For sufficiently small $\alpha>0$ suppose that
\begin{equation}\label{eq:zwhheight}
 |\Re(\rho)-1/2|<a_0\alpha
       \qquad\text{whenever}\qquad |\Im(\rho)|\le A_0\alpha^{-1/3}.
\end{equation}
Then \eqref{eq:zwftangent} holds for every integer
\[
                   k\ge A_1\alpha^{-2}\log^2(2/\alpha).
\]
\end{cor}
\begin{proof}
On the imaginary axis $w$ takes values in $[0,1]$, so that $1+(e^{i\alpha}-1)w$ is a convex combination of two numbers of modulus one. In $|\Re(v)|\le1/2$ the derivative of $w$ is bounded. The lower ordinates in \eqref{eq:zwhheight} therefore give modulus at most $1+O(a_0\alpha^2)$. Here one factor $\alpha$ comes from the distance to the imaginary axis and the other from $|e^{i\alpha}-1|\le\alpha$. For $v=x+iy$ with $|y|>A_0\alpha^{-1/3}$ and $|x|\le1/2$ we have, for small $\alpha$,
\[
 \Re(w(v))-|w(v)|^2\ge0,\qquad
 2|\sin(\alpha)\Im(w(v))|\ll\alpha |y|^{-3}\le A_0^{-3}\alpha^2 .
\]
Thus \eqref{eq:zwhsquare} gives a modulus at most $1+O(A_0^{-3}\alpha^2)$. This is the reason for the exponent $1/3$ in the height bound. Choosing $a_0$ small and $A_0$ large gives $\log M_\alpha\le\alpha^2/4$. At $k=A_1\alpha^{-2}\log^2(2/\alpha)$,
\[
 \frac{C_1\log^2(2+k\alpha)}{k\alpha^2}
  =\frac{C_1}{A_1}
       \left(\frac{\log(2+A_1\alpha^{-1}\log^2(2/\alpha))}
                   {\log(2/\alpha)}\right)^2
    \longrightarrow \frac{C_1}{A_1}.
\]
Choose $A_1>2C_1$. For small enough $\alpha$ the ratio is then less than $1/2$ and remains so for larger $k$, since $2k\alpha/(2+k\alpha)<\log(2+k\alpha)$ in this range. By Theorem~\ref{thm:zwhnorm} the norm is at most $\exp(3k\alpha^2/4)<\exp(k\alpha^2)$.
\end{proof}

The following example illustrates why the choice of the function $r$ matters even when both degrees and the values of $\Phi_r$ at the zeros of $\Xi_K$ are prescribed.

\begin{rem}\label{ex:zwhlimit}
Fix $0<\sigma<1/2$. For $\lambda>0$ put
\[
 r_\lambda=\frac{\tau_\lambda r+2\cosh(\lambda\sigma)r+\tau_{-\lambda}r}
                    {2(\cosh(\lambda\sigma)+\cosh(\lambda/2))}.
\]
These are positive even densities obtained by three changes of the same two real metrics. As $\lambda\downarrow0$ they converge to $r$ in every fixed exponential $L^1$ norm by continuity of translation. Their transforms are
\[
 F(v)\frac{\cosh(\lambda\sigma)+\cosh(\lambda v)}
                  {\cosh(\lambda\sigma)+\cosh(\lambda/2)}.
\]
Thus both degrees are unchanged, and all translates still pair to zero against $C$. But the transform also vanishes at $v=\sigma-i\pi/\lambda$, where the imaginary part of $w(v)$ is strictly negative. Evaluation there gives for the logarithm of the norm of any corrected $k$-th power $\mu_\alpha^{*k}-\sum_lc_l\tau_{a_l}r_\lambda$, divided by $k$, a lower bound
\[
              |\Im(w(v))|\alpha+O_\lambda(\alpha^2).
\]
This violates \eqref{eq:zwftangent} with $r_\lambda$ in place of $r$ for every sufficiently small $\alpha$, for each fixed $\lambda$. The coefficient of $\alpha$ is asymptotic to $2b^2\sigma(\lambda/\pi)^3$ as $\lambda\downarrow0$. This explains the third power in the height calculation. Moreover, except for at most countably many $\lambda$, $F(\sigma-i\pi/\lambda)\ne0$ since the zeros of $F$ are isolated. For each such $\lambda$, evaluation at that point is continuous for $\|\cdot\|_*$, annihilates all translates of $r_\lambda$, and does not annihilate $r$. Every translate of $r_\lambda$ is a linear combination of translates of $r$. The closed span has therefore strictly decreased for these $\lambda$. Thus positivity, the two degrees and the vanishing pairings alone do not imply the strict bound \eqref{eq:zwftangent}.
\end{rem}

\addtocontents{toc}{\protect\columnbreak}
\section{How much of the two-interval comparison is needed?}\label{sec:zwistart}

\noindent
The criterion of Corollary~\ref{cor:zwdRH} involves the sign of the mixed pairing $C(t)$ for all $t\ge0$. In this section we make it quantitative: the integral of the negative part of $C$ over a finite interval bounds the distance from the critical line of every zero up to the corresponding height (Theorem~\ref{thm:zwicount}). As a consequence, a bound for this integral on a finite interval, depending on the angle $\alpha$, suffices for the approximation \eqref{eq:zwftangent}; this is Theorem~\ref{thm:zwifinite}, the first half of Theorem~\ref{thm:introwindow}.

\subsection{Statement}\label{subsec:countstatement}

\begin{para}\label{par:readingsign}
\emph{A bound from one sign on a finite interval.} Write $C_-(t)=\max(0,-C(t))$. The kernel $J_v$ used to construct the translates has a second use. Integrated against the mixed pairing it counts zeros inside a circle, with their full multiplicities. The resulting bound involves only the integral of $C_-$ over the given interval.
\end{para}

\begin{thm}\label{thm:zwicount}
There is a positive constant $A_3$ such that for every
sufficiently large $T$ and every zero with $|\Im(\rho)|\le T$
we have
\begin{equation}\label{eq:zwicount}
 T|\Re(\rho)-1/2|\le
   \log\left(1+\int_0^T C_-(u)\,du\right)+A_3\log^2(2+T).
\end{equation}
In particular
\begin{equation}\label{eq:zwirate}
   \lim_{T\to\infty}\frac1T
   \log\left(1+\int_0^T C_-(u)\,du\right)
                      =\sup_\rho|\Re(\rho)-1/2|.
\end{equation}
The limit is over all real $T$.
\end{thm}

The upper bound in \eqref{eq:zwirate} follows directly from \eqref{eq:zwdC}. For the lower bound we prove \eqref{eq:zwicount}.

\subsection{Counting zeros by the mixed pairing}\label{subsec:counting}

The number of zeros of $F$ in a disk is expressed in the next lemma by an integral of the mixed pairing $C$ against the kernel $J_v$ of Lemma~\ref{lem:zwhkernel}; the weight $K_0$ is defined in \eqref{eq:zwdC}.

\begin{lem}\label{lem:zwiinteger}
Let $\Gamma$ be a positively oriented circle with its closed
disk in $0<\Re(v)<1/2$, avoiding the zeros of $F$ on its
boundary. For $t>0$ the number of zeros of $F$ inside, with
multiplicity, is
\begin{equation}\label{eq:zwiinteger}
 \frac1{2\pi i}\int_\Gamma
 \frac{\displaystyle\int_\R J_v(u) C(t+u)\,du}
      {K_0(1/2+v)(e^{vt}+e^{-vt})}\,dv .
\end{equation}
\end{lem}
\begin{proof}
Put $z_\rho=\rho-1/2$. We first compute the transform of $J_v$ at $z_\rho$ directly, since the order of its poles in $v$ is important. For $D_v\ne0$ and $z\ne\pm v$, evenness in $u$ gives
\begin{align*}
 \int_\R J_v(u)e^{zu}\,du
 &=\frac4{D_v}\int_0^\infty r_v(x)
        \int_0^x\cosh(zu)\sinh(v(x-u))\,du\,dx\\
 &=\frac{2v}{v^2-z^2}
       \left(1-\frac{\widehat r_v(z)}{D_v}\right).
\end{align*}
For the interchange, on $0\le u\le x$ the product in the inner integral is bounded by $e^{(|\Re(z)|+|\Re(v)|)x}$, and $r_v(x)$ decreases doubly exponentially. For the second equality the inner integral is
\[
 \frac{v}{v^2-z^2}\big(\cosh(vx)-\cosh(zx)\big),
\]
as one sees by integrating the exponentials, and $\int_0^\infty r_v(x)\cosh(zx)\,dx=\widehat r_v(z)/2$ because $r_v$ is even. Now use $\widehat r_v(v)=D_v$ and $\widehat r_v(z_\rho)=0$, both proved in Lemma~\ref{lem:zwhkernel}. Thus
\[
       \int_\R J_v(u)e^{z_\rho u}\,du
           =\frac1{v-z_\rho}+\frac1{v+z_\rho}.
\]
In particular, even if $F$ has a multiple zero, the transform at the corresponding $z_\rho$ has only simple poles in $v$.

By \eqref{eq:zwdC}, the numerator in \eqref{eq:zwiinteger} is
\[
  \sum_\rho K_0(\rho)e^{z_\rho t}
        \left(\frac1{v-z_\rho}+\frac1{v+z_\rho}\right)
   =\sum_\rho \frac{K_0(\rho)(e^{z_\rho t}+e^{-z_\rho t})}{v-z_\rho}.
\]
Indeed replace $\rho$ by $1-\rho$ in the second sum and use $K_0(1-\rho)=K_0(\rho)$. For the interchange of sum and integral on $\Gamma$ we have the summable majorant $e^{t/2}|K_0(\rho)|\sup_{v\in\Gamma}\|J_v\|_*$. The series on the right converges normally on compact sets avoiding the zeros of $F$, since on each such set the denominators are uniformly bounded away from zero.

Throughout the closed disk, $K_0(1/2+v)$ is non-zero by \eqref{eq:zwdC}, and $e^{vt}+e^{-vt}$ cannot vanish since $\Re(v)>0$ and $t>0$. At $v=z_{\rho_0}$, where $\rho_0$ has multiplicity $m$, the principal part of the numerator is
\[
       \frac{m K_0(\rho_0)
            (e^{z_{\rho_0}t}+e^{-z_{\rho_0}t})}{v-z_{\rho_0}} .
\]
Division by the denominator in \eqref{eq:zwiinteger} leaves residue $m$. The residue theorem now counts every zero in the disk with its multiplicity, even when several distinct zeros are enclosed. In particular, the second fraction in the first sum accounts for the reflected zero. It gives the second exponential in the numerator of the residue, which is why the division counts the zero in the disk exactly once for each occurrence.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:zwicount}}{Proof of the theorem on the integrated negative part}}\label{subsec:proofcount}

We apply Lemma~\ref{lem:zwiinteger} to a small circle about a given zero. To estimate the integral over the circle we need three things: a bound for the integral of $|C|$ in terms of that of $C_-$, which comes from the positivity of $r$; a lower bound for the denominator, which requires the classical zero-free region; and the two bounds for the kernel $J_v$ in Lemma~\ref{lem:zwhkernel}.

\begin{proof}[Proof of Theorem~\ref{thm:zwicount}]
\emph{The other sign.}
Put $S=4\log(2+T)$ and $t=T-2S$. We shall apply Lemma~\ref{lem:zwiinteger} at this $t$. The choice leaves room for $|u|\le S$ inside the interval on which we can control both signs of $C(t+u)$. We may suppose $t\ge T/2$. We integrate \eqref{eq:zwdnull} over $[-T+S,T-S]$; the weight on $C(v)$ is
\[
               W_T(v)=\int_{-T+S}^{T-S}r(v-u)\,du .
\]
Equivalently, $W_T(v)$ is the integral of $r$ from $v-(T-S)$ to $v+(T-S)$. It is at most $F(0)=\int_\R r$. For $|v|\le T-S$ the interval contains $[0,1]$ or $[-1,0]$, since $T-S\ge1$. Thus $W_T(v)\ge\int_0^1r(u)\,du>0$ by evenness. On $|v|>T$ we have $W_T(v)\ll\exp(-c_5 e^{|v|-T+S})$ for some $c_5>0$, by integrating the doubly exponential bound for $r$. Since $|C(v)|\le e^{|v|/2}\sum_\rho|K_0(\rho)|$ by \eqref{eq:Ctrivial}, the integral of $W_T |C|$ outside $[-T,T]$ is bounded independently of $T$. For example, substituting $x=e^{|v|-T+S}$ bounds it by a constant times $e^{T/2}\int_{e^S}^\infty x^{-1/2}e^{-c_5 x}\,dx$, and $e^S=(2+T)^4$. These estimates justify Fubini and give $\int_\R W_T C=0$ by \eqref{eq:zwdnull}. Since $|C|=C+2C_-$, we obtain
\begin{align*}
 \left(\int_0^1r(u)\,du\right)\int_{-T+S}^{T-S}|C(v)|\,dv
 &\le \int_\R W_T(v)|C(v)|\,dv\\
 &=2\int_\R W_T(v)C_-(v)\,dv\\
 &\le 4F(0)\int_0^T C_-(v)\,dv+O(1).
\end{align*}
The last step uses evenness of $C$ and the estimate on the two tails. In particular,
\begin{equation}\label{eq:zwiabs}
       \int_{-T+S}^{T-S}|C(v)|\,dv
            \ll 1+\int_0^T C_-(v)\,dv .
\end{equation}

\smallskip\noindent
\emph{A boundary issue for the interval transform.}
For division by $K_0$ we recall the classical zero-free estimate; see \cite[Chs.~13--14]{Dav}. Its proof here uses only the completion in Theorem~\ref{thm:zwddegrees} and the Euler product. For a zero $\rho=\beta+i\gamma$ in the critical strip,
\begin{equation}\label{eq:zwiregion}
             1-\beta\gg 1/\log(2+|\gamma|).
\end{equation}
We give the details for the field $K$. The even entire function $F$ has order at most one by its integral with the doubly exponentially decreasing $r$, and $F(0)>0$. Indeed the bound on a circle of radius $R$ follows by integrating $\exp(R|u|-c'e^{|u|})$, giving $\log\max|F|\ll R\log(2+R)$ for $R\ge1$. By Hadamard factorization, grouping opposite zeros cancels the exponential factors and evenness removes the linear exponential. Explicitly, with one term for each pair $\{z,-z\}$ of zeros of $F$, repeated with multiplicity,
\[
 F(v)=F(0)\prod_{\{z,-z\}}\left(1-\frac{v^2}{z^2}\right),
 \qquad
 \frac{F'}{F}(v)=\sum_{\{z,-z\}}
          \left(\frac1{v-z}+\frac1{v+z}\right).
\]
The paired series converges locally uniformly off the zeros since $\sum_z|z|^{-2}<\infty$. Return to the variable $s$ by writing $\Xi_K(s)=b_0 F(s-1/2)$. In the partial fractions we initially include any zeros on the edges of $0\le\Re(s)\le1$. There are none outside this strip by the Euler product and reflection, and $\Xi_K(0)=\Xi_K(1)=b_0$. Taking real parts of the logarithmic derivative gives for $s=\sigma+it$, $1<\sigma\le2$, $|t|\ge1$,
\[
 -\Re\left(\frac{\zeta_K'}{\zeta_K}(s)\right)
       =-\sum_\rho\frac{\sigma-\Re(\rho)}{|s-\rho|^2}
                                  +O(\log(2+|t|)).
\]
The error comes from $s(s-1)$ and the gamma and conductor factors. The real parts in the series are absolutely summable. At $t=0$ the left hand side is $1/(\sigma-1)+O(1)$. For $|\gamma|\ge1$ take the combination at $0,\gamma,2\gamma$ with coefficients $3,4,1$. It is non-negative by the Euler product. Indeed the term of index $m$ is
\[
 (1+\chi_8(m))\Lambda(m)m^{-\sigma}
       \big(3+4\cos(\gamma\log m)+\cos(2\gamma\log m)\big)\ge0,
\]
since $3+4\cos u+\cos(2u)=2(1+\cos u)^2$. All contributions from zeros at the two non-zero heights have non-positive sign. Keeping only the indicated zero at $t=\gamma$ gives
\[
        \frac4{\sigma-\beta}
               \le\frac3{\sigma-1}+C_5\log(2+|\gamma|).
\]
For $|\gamma|\ge1$ choose $\sigma-1=c_2/\log(2+|\gamma|)$ with $0<c_2<1$ and $C_5c_2\le1/2$. It follows that $\sigma-\beta\ge8(\sigma-1)/7$, hence $1-\beta\ge c_2/(7\log(2+|\gamma|))$. For each fixed $0<|\gamma|<1$ the same argument gives the displayed inequality with an error $O_\gamma(1)$ in place of $C_5\log(2+|\gamma|)$. If $\beta=1$ this would give $1/(\sigma-1)\le O_\gamma(1)$ as $\sigma\downarrow1$, which is absurd. There is no real zero by Theorem~\ref{thm:zwddegrees}, and reflection excludes zeros on the other edge. Decreasing the implied constant for the finitely many small ordinates proves \eqref{eq:zwiregion} in full.

\smallskip\noindent
\emph{The choice of circle.}
By reflection take $z_0=\rho-1/2$ with $x_0=\Re(z_0)\ge0$, $|\Im(z_0)|\le T$. If $x_0<2/T$ the conclusion is immediate on enlarging $A_3$. Otherwise take a circle about $z_0$ of radius between $1/(2T)$ and $1/T$ whose circumference has distance at least $d=c_3/(T\log(2+T))$ from every zero of $F$. Indeed each zero $z$ within distance one of $z_0$ excludes at most the interval of radii of length $2d$ with midpoint $|z-z_0|$, by the reverse triangle inequality. By Lemma~\ref{lem:zwhdisk} there are $O(\log(2+T))$ such zeros. The total excluded length is less than $1/(2T)$ for small enough $c_3$. The disk may contain zeros other than $z_0$. Throughout the disk $\Re(v)\ge1/T$ and $1/2-\Re(v)\gg1/\log(2+T)$ by \eqref{eq:zwiregion}. Hence
\[
 |K_0(1/2+v)|^{-1}\ll (2+T)^2\log(2+T),\qquad
 |e^{vt}+e^{-vt}|^{-1}\ll e^{-x_0t}.
\]
Indeed $|1-2^{v-1/2}|\ge1-e^{-L(1/2-\Re(v))}\gg1/2-\Re(v)$ and $|1-2^{-1/2-v}|\ge1-2^{-1/2}$. The product $|(1/2+v)(1/2-v)|$ is $O((2+T)^2)$. For the second estimate $t\Re(v)\ge1/2$ and $|t(\Re(v)-x_0)|\le1$, so
\[
   |e^{vt}+e^{-vt}|\ge e^{t\Re(v)}(1-e^{-2t\Re(v)})
                      \ge e^{x_0t-1}(1-e^{-1}).
\]

\smallskip\noindent
\emph{The kernel on the circle.}
We use the two bounds of Lemma~\ref{lem:zwhkernel} on different parts of the integral. Near $u=0$ we must keep the dependence on the height of the zero small. For large $|u|$ we may allow a factor exponential in $T$, provided that the decay in $u$ makes up for it already at $|u|=S$. We verify these two estimates in turn. The distance $d$ chosen above gives
\[
             |J_v(u)|\ll e^{C_6\log^2(2+T)}e^{-2|u|}.
\]
For $|u|\le S$ we have $|t+u|\le T-S$. Thus \eqref{eq:zwiabs} gives
\[
 \int_{|u|\le S}|J_v(u)C(t+u)|\,du
 \ll e^{C_6\log^2(2+T)}
            \left(1+\int_0^T C_-(u)\,du\right).
\]
Outside this interval we may use the full reciprocal of the two gamma factors. Indeed $|\Im(v)|\le T+1$, so by the bound for $D_vJ_v$ and \eqref{eq:zwhdisk},
\[
 |J_v(u)|\ll
 \exp\big(\pi(T+1)/2+C_7\log^2(2+T)-a_2 e^{|u|/3}\big).
\]
Use $|C(t+u)|\ll e^{(T+|u|)/2}$ and keep half of the decay to integrate $e^{|u|/2}$. The integral of the absolute value over $|u|>S$ is bounded by a constant times
\[
 \exp\big((\pi+1)T/2+C_7\log^2(2+T)-(a_2/2)e^{S/3}\big).
\]
This is $O(1)$ since $e^{S/3}=(2+T)^{4/3}$. Thus the second use of the average over the units allows us to take a logarithmic distance from the endpoint.

\smallskip\noindent
\emph{Conclusion.}
The integer in \eqref{eq:zwiinteger} is at least one since the center is a zero. The length of the circle is at most $2\pi/T$. Thus the two denominator estimates give
\[
 1\ll \frac{(2+T)^2\log(2+T)}{T}e^{-x_0t}
        \sup_{v\in\Gamma}\int_\R |J_v(u)C(t+u)|\,du .
\]
Substituting the two estimates for this integral and absorbing the polynomial factor in the exponential, we obtain, for some constant $C_8>0$,
\[
        1\le \exp\big(C_8\log^2(2+T)-x_0t\big)
                          \left(1+\int_0^T C_-(u)\,du\right).
\]
Since $x_0(T-t)=2Sx_0\le S$, taking logarithms proves \eqref{eq:zwicount} with an absolute constant for this field.

For each fixed zero let $T$ tend to infinity and then take the supremum over zeros. This gives the lower limit in \eqref{eq:zwirate}. If that supremum is $\Delta$, the series \eqref{eq:zwdC} gives $|C(u)|\le e^{\Delta|u|}\sum_\rho |K_0(\rho)|$. Hence
\[
 \log\left(1+\int_0^T C_-(u)\,du\right)
     \le \Delta T+\log\left(1+T\sum_\rho |K_0(\rho)|\right).
\]
This gives the matching upper limit even when $\Delta=0$. Neither argument requires that a zero attain the supremum.
\end{proof}

\subsection{Two consequences}\label{subsec:countcons}

We compare Theorem~\ref{thm:zwicount} with the case of a curve and with the finite surfaces of \cite{D}, and we deduce the first assertion of Theorem~\ref{thm:introwindow}.

\begin{para}\label{par:frobenius}
\emph{Comparison with Frobenius.} For a curve the normalized intersections of $v_0$ with $v_j$ are bounded by $2g$. Summing their negative parts for $0\le j\le n$ gives at most $2g(n+1)$. In \eqref{eq:zwirate} even a subexponential integral along one unbounded sequence suffices. What makes \eqref{eq:zwiinteger} useful is that distinct zeros inside the circle contribute with the same sign, however close they are to one another.

The same exponent occurs on the finite surfaces of \cite{D}. For each of the two completed functions form the matrix of $-E\cdot\iota^*E'$ on the classes of \cite[Thm.~3.22]{D} attached to $\phi_j$, $1\le j<N$, after normalizing each test function to have $L^2$ norm one. Let $\lambda_{1,N}$ be the largest eigenvalue of the negative part of this matrix, with value zero if the matrix is positive semidefinite. Then \cite[Thm.~3.26]{D} identifies $\lim_{N\to\infty}\log(1+\lambda_{1,N})/\log N$ with the supremum of $\Re(\rho)-1/2$ over the zeros of the function. The corresponding parameter in \eqref{eq:zwirate} is $T=\log N$. By reflection the larger of the two exponents is the right hand side of \eqref{eq:zwirate}, since we have the factorization of $\zeta_K$. Thus the same exponent is obtained here from one sign of the mixed pairing of a single interval. The identity of the exponents uses no comparison of the eigenvectors of the two matrices.
\end{para}

We now combine Theorem~\ref{thm:zwicount} with Corollary~\ref{cor:zwhheight}. The result is the first assertion of Theorem~\ref{thm:introwindow}.

\begin{thm}\label{thm:zwifinite}
There is a constant $A_2$ such that, for sufficiently small $\alpha>0$, with
\[
          L_\alpha=\log(2/\alpha),\qquad
          T_\alpha=A_2\alpha^{-1}L_\alpha^2 ,
\]
the inequality
\begin{equation}\label{eq:zwifinite}
           \int_0^{T_\alpha} C_-(t)\,dt\le \exp(L_\alpha^2)
\end{equation}
implies \eqref{eq:zwhheight}, hence \eqref{eq:zwftangent} with the number of powers and the finite list of translates in Corollary~\ref{cor:zwhheight} and~Theorem~\ref{thm:zwhnorm}. All constants can be chosen independently of $\alpha$. The implication uses no comparison of arithmetic tensors in the sense of \cite{D}.
\end{thm}

\begin{proof}
Fix $A_2>(2+4A_3)/a_0$. For all sufficiently small $\alpha$ we have $T_\alpha\ge A_0\alpha^{-1/3}$ and $\log(2+T_\alpha)\le2L_\alpha$. Under \eqref{eq:zwifinite} the logarithm in \eqref{eq:zwicount}, with $T=T_\alpha$, is at most $\log2+L_\alpha^2\le2L_\alpha^2$. Hence for $|\Im(\rho)|\le A_0\alpha^{-1/3}$,
\[
 |\Re(\rho)-1/2|\le\frac{(2+4A_3)L_\alpha^2}{T_\alpha}
                      =\frac{2+4A_3}{A_2}\alpha<a_0\alpha .
\]
This proves \eqref{eq:zwhheight}, so Corollary~\ref{cor:zwhheight} applies.
\end{proof}

\section{A lower bound for the number of powers}\label{sec:zwkstart}

\noindent
In this section we prove the converse assertions of Theorem~\ref{thm:introwindow}: if the approximation \eqref{eq:zwftangent} holds along a sequence of angles tending to zero, then all the zeros lie on the critical line, and the number $k$ of powers cannot be much smaller than the number which suffices by Corollary~\ref{cor:zwhheight}. We also show that a zero of high multiplicity requires more powers.

\subsection{The lower bound}\label{subsec:powersstatement}

Our aim is to prove that the approximation \eqref{eq:zwftangent} requires a number $k$ of powers which is at least of order $\alpha^{-2}\log(1/\alpha)$.

\begin{para}\label{par:length}
\emph{The length of the construction.} In Corollary~\ref{cor:zwhheight} the sufficient number of powers is of order $\alpha^{-2}\log^2(2/\alpha)$. We give a lower bound within a factor of order $\log(2/\alpha)$. We use the whole strip of convergence guaranteed by the weighted norm. Precisely, we shall prove the following.
\end{para}

\begin{prop}\label{prop:zwknecessary}
On any sequence $\alpha\downarrow0$ satisfying
\eqref{eq:zwftangent}, one has $k\alpha\to\infty$ and
\[
      \liminf\frac{k\alpha^2}{\log(k\alpha)}\ge\frac16,
       \qquad
      \liminf\frac{k\alpha^2}{\log(1/\alpha)}\ge\frac16 .
\]
\end{prop}

Here, as in Theorem~\ref{thm:introwindow}, the integer $k$ and the finite sum of translates may depend on $\alpha$. The proof has four steps. The first shows that the hypothesis places all the zeros on the critical line and that $k\alpha$ tends to infinity. The second is a statement on the density of the zeros at a large height. In the third and fourth steps we show that, if $k\alpha^2$ were too small, the transform of the corrected measure would be close to an oscillating exponential on a long interval, which is impossible for the transform of a measure of small total variation.

\begin{proof}[Proof of Proposition~\ref{prop:zwknecessary}]
First, the assumed sequence places every zero on the critical line. If $z=\rho-1/2$ has non-zero real part then it also has non-zero imaginary part, since $F$ is strictly positive on the real axis. Thus $w(z)$ is non-real, and we may choose the conjugate with $\Im(w(z))<0$. By \eqref{eq:zwhsquare}, $\log M_\alpha\ge|\Im(w(z))|\alpha+O_z(\alpha^2)$, whereas the lower bound of Theorem~\ref{thm:zwhnorm} requires $\log M_\alpha<\alpha^2$. This is impossible for small $\alpha$. We use this consequence only to derive necessary conditions on a successful sequence.

Write $T=k\alpha$ and let $\nu$ be the corrected measure, that is, $\nu=\mu_\alpha^{*k}-\sum_lc_l\tau_{a_l}r$ for a sum satisfying \eqref{eq:zwftangent}. The Dirac measure $\delta_0$ occurs in $\nu$ with coefficient one, so $\|\nu-\delta_0\|_*<e^{k\alpha^2}-1$. Put
\[
 U(z)=\int e^{izu}\,d\nu(u),\qquad
 V(z)=\big(1+(e^{i\alpha}-1)w(iz)\big)^k .
\]
On $|\Im(z)|<1/2$ we have
\[
           U(z)-V(z)=-F(iz)\sum_l c_l e^{iza_l}.
\]
Thus at an ordinate $\gamma$ of multiplicity $m$ the difference vanishes to order at least $m$. In particular the derivatives of orders $0,\ldots,m-1$ agree, even if the exponential sum also vanishes there. If $T\to0$ along a subsequence then $V(\gamma)=1+iTw(i\gamma)+o(T)$ for a fixed zero while $U(\gamma)=1+O(T\alpha)$, because $|U(\gamma)-1|\le\|\nu-\delta_0\|_*$; this contradicts $U(\gamma)=V(\gamma)$, since $w(i\gamma)>0$. There are zeros at arbitrarily large heights. Otherwise the even Hadamard product from the proof of Theorem~\ref{thm:zwicount} would be a polynomial, contrary to Stirling's formula and the Euler product on the positive real axis. If $T$ tends to a finite positive limit $T_0$, take a zero so high that $0<T_0w(i\gamma)<2\pi$. Then $V(\gamma)$ tends to a number different from one, whereas $U(\gamma)\to1$. Hence $T\to\infty$.

\smallskip\noindent
\emph{The local density.}
For a smooth compactly supported function $\varphi$ one has
\begin{equation}\label{eq:zwkdensity}
  \frac1{\log y}\sum_\gamma\varphi(\gamma-y)
             \longrightarrow\frac1\pi\int_\R\varphi(v)\,dv
                 \qquad(y\to\infty).
\end{equation}
Here $\gamma$ runs over the ordinates of the zeros. We have already deduced from the approximation that the zeros are on the critical line. Under this condition \eqref{eq:zwkdensity} gives a local asymptotic formula after smoothing, with leading density $(\log y)/\pi$. This agrees with the leading terms in the global counting formulas for $\zeta(s)$ and $L(s,\chi_8)$ in \cite[Chs.~15--16]{Dav}. We justify this use of the explicit formula. First take $\varphi$ rapidly decreasing with smooth compactly supported Fourier transform. Apply the residue theorem to $\varphi((s-1/2)/i-y)$ times the logarithmic derivative of $8^{s/2}\pi^{-s}\Gamma(s/2)^2\zeta_K(s)$ on the lines $\Re(s)=2$ and $\Re(s)=-1$. Fourier inversion gives entire continuation of the function $\varphi$ with rapid decay in every fixed horizontal strip of its argument. For the horizontal sides choose heights at distance $\gg1/\log(2+|t|)$ from every ordinate using the local count. The logarithmic derivative there is $O(\log^2(2+|t|))$ in this fixed strip. Indeed subtract its value at $2+it$ in the partial fractions of the entire completion. The ordinates within distance one give this bound. The others contribute $O(\log(2+|t|))$ by summing inverse squares in unit intervals. The two removed linear factors and the value on the right line satisfy the same bound by Stirling's formula and the Euler product.

On transferring the residues at zero and one to the other side, their contribution is $\varphi(i/2-y)+\varphi(-i/2-y)$, which is bounded for real $y$. Reflection gives the two functions with arguments $v-y,-v-y$ on the critical line after moving the conductor and gamma terms there. In the Euler product terms Fourier inversion leaves only prime powers whose logarithms lie in the fixed symmetric interval containing the Fourier support. Indeed each exponential $m^{-s}$ permits moving its individual integral to the critical line. With $\widehat\varphi(x)=\int_\R\varphi(v)e^{ixv}\,dv$, the prime terms are
\[
 -\frac1{2\pi}\sum_{m\ge2}
       \frac{(1+\chi_8(m))\Lambda(m)}{\sqrt m}
       \big(m^{-iy}\widehat\varphi(-\log m)+m^{iy}\widehat\varphi(\log m)\big).
\]
The two factors depending on $y$ have modulus one, so this finite sum is bounded independently of $y$. To compute the integral from the conductor and the gamma factors, write it first as
\[
 \frac1{2\pi}\int_\R
  \big(\varphi(v-y)+\varphi(-v-y)\big)
  \left(\log(\sqrt8/\pi)+
       \frac{\Gamma'}{\Gamma}(1/4+iv/2)\right)\,dv .
\]
In the second term replace $v$ by $-v$. This conjugates the logarithmic derivative. Hence, even for complex $\varphi$, the integral is
\[
 \frac1\pi\int_\R \varphi(v-y)
   \left(\log(\sqrt8/\pi)+
       \Re\left(\frac{\Gamma'}{\Gamma}(1/4+iv/2)\right)\right)\,dv .
\]
By Stirling's formula the parenthesis differs from $\log y$ by $O(1+\log(2+|v-y|))$ for $y\ge2$. Thus \eqref{eq:zwkdensity} holds for these functions. For general smooth compactly supported $\varphi$, multiply its Fourier transform by smooth cutoffs equal to one on increasing intervals, obtained by dilation of a fixed cutoff. The inverse transforms converge in the Schwartz space by rapid decay of every derivative. The local count gives $\sum_\gamma(1+|\gamma-y|^2)^{-1}\ll\log(2+y)$, so convergence in the norm $\sup_v(1+v^2)|\varphi(v)|$ suffices for passage to the limit. In particular for each fixed function $\varphi$ the error in \eqref{eq:zwkdensity} tends to zero uniformly for $Y\le y\le2Y$ as $Y\to\infty$, since the limit holds for all real $y\to\infty$.

\smallskip\noindent
\emph{Using the full width of the strip.}
Suppose $k\alpha^2\le c_4\log T$ on a subsequence with $0<c_4<1/6$. Put $Y=T^{1/3}$ and fix $3c_4<a<1/2$. To see why we choose this interval, observe that on $[Y,2Y]$ the absolute values of the first and second derivatives of $Tb^2/(b^2+y^2)$ are of order $T/Y^3$ and $T/Y^4$, respectively. Thus the first is bounded and the second has order $1/Y$. The first estimate will allow us to work in disks of fixed size about $y$, and the second will give a bound of order $\sqrt Y$ for the integral at the end of the proof. In both arguments we must allow for a factor $T^{c_4}=Y^{3c_4}$. The first requires $3c_4<a$, the second $3c_4<1/2$. This explains the constant $1/6$. For $Y\le y\le2Y$ use the disk coordinate
\[
       z=y+(4a/\pi)\operatorname{arctanh}\eta,\qquad
                      |\eta|\le r_0<1 .
\]
Since $(1+\eta)/(1-\eta)$ has positive real part, $|\Im(z)|<a$, and $|z-y|$ is bounded for fixed $r_0$. There $|U(z)|\le T^{c_4}$ and $|V(z)|\ll1$. Indeed $|U(z)|\le\|\nu\|_*<e^{k\alpha^2}$, while $w(iz)=O(Y^{-2})$, $\Im(w(iz))=O(Y^{-3})$ by differentiation from $y$, and the exponent in $V$ is $iT w(iz)+O(k\alpha^2Y^{-2})$. In particular $V(y)=\exp(iT w(iy))+o(1)$ uniformly on the real interval.

At the center of the disk, division by the Blaschke factors for the ordinates corresponding to points strictly inside the disk $|\eta|<r_0$ gives
\[
 |U(y)-V(y)|\ll T^{c_4}
       \exp\left(-\sum_\gamma
       \left(\log\frac{r_0}{|\tanh(\pi(\gamma-y)/(4a))|}\right)_+\right).
\]
In fact in the variable $\eta/r_0$ a zero at $d_0$ contributes $(\eta/r_0-d_0)/(1-\bar d_0\eta/r_0)$, of modulus one on the boundary and $|d_0|$ at the center. Apply the maximum principle to the quotient, counting multiplicities. The ordinate $\gamma$ corresponds to $\eta=\tanh(\pi(\gamma-y)/(4a))$. Those on the boundary contribute zero to the sum. If $y$ itself is an ordinate, the left side vanishes and the inequality holds directly.

As $r_0\uparrow1$ the integral of the weight as a function of $\gamma-y$ increases to
\[
        \frac{8a}{\pi}\int_0^\infty\log\coth u\,du=\pi a .
\]
Indeed expanding the two logarithms gives $2\sum_{n\ge1,\ n\ {\rm odd}} e^{-2nu}/n$, so the integral is $\sum_{n\ {\rm odd}}n^{-2}=\pi^2/8$. Choose $r_0$ close enough to one to admit a non-negative smooth compactly supported minorant with integral greater than $3\pi c_4$; this is possible because $a>3c_4$. Such minorants are obtained by cutting off near zero and at the ends of the support, since the singularity is integrable. By \eqref{eq:zwkdensity} the sum exceeds $(3c_4+\epsilon)\log Y$ for all large $Y$ throughout the interval, for some $\epsilon>0$. More explicitly, apply \eqref{eq:zwkdensity} to the fixed minorant. After division by $\log y$ its sum tends to its integral divided by $\pi$, and $\log y/\log Y\to1$ uniformly on $[Y,2Y]$. Thus one can first fix $r_0$ and the minorant and only then let $Y$ tend to infinity. No lower bound on the distance between ordinates enters here. Hence $U(y)-V(y)=o(1)$ there, since $T^{c_4}=Y^{3c_4}$.

\smallskip\noindent
\emph{The contradiction.}
It follows that
\[
          \int_Y^{2Y} U(y)e^{-iT w(iy)}\,dy=(1+o(1))Y.
\]
On inserting the integral for $U$, the inner integrals are $O(\sqrt Y)$ uniformly in $u$. In fact the second derivative of $uy-Tb^2/(b^2+y^2)$ is $-2Tb^2(3y^2-b^2)/(b^2+y^2)^3$, of constant sign and absolute value at least a constant times $1/Y$. The portion where the first derivative has modulus at most $Y^{-1/2}$ has length $O(\sqrt Y)$. On either remaining interval integrate by parts using the monotone reciprocal of the first derivative, bounded in modulus by $\sqrt Y$. This proves the second derivative estimate of van der Corput in the case at hand. See \cite[Lem.~4.4]{Tit86}. Since $|\nu|(\R)\le\|\nu\|_*\le T^{c_4}$, Fubini gives the bound $O(\sqrt Y\,T^{c_4})=O(Y^{1/2+3c_4})=o(Y)$, since $c_4<1/6$. This contradicts the preceding asymptotic formula, and proves the first lower limit. In particular $k\alpha^2>1$ eventually, whence $T>1/\alpha$ and the second follows.
\end{proof}

\subsection{Multiplicities}\label{subsec:multiplicity}

We determine the effect of a multiple zero on the number of powers, and we complete the proof of Theorem~\ref{thm:introwindow}.

\begin{para}\label{par:genus}
\emph{Why the genus matters.} For a fixed curve over $\F_q$ the $2g$ eigenvalues give, on repeating their ordinates with period $2\pi/\log q$, a bounded number of ordinates in each interval of length one. Here the two real places give the increasing density in \eqref{eq:zwkdensity}. It is this increase, together with the width of the strip given by the two degrees, that leads to a logarithmic factor in the number of powers. For a multiple zero the lower bound improves as follows.
\end{para}

\begin{cor}\label{cor:zwkmult}
Suppose \eqref{eq:zwftangent} holds along a sequence
$\alpha\downarrow0$. If $\gamma$ is an ordinate of multiplicity
$m$ for $\zeta_K$, then
\[
          \liminf\frac{k\alpha^2}{\log(k\alpha)}
                \ge \frac{m-1}{1+w(i\gamma)(1-w(i\gamma))/2}.
\]
In particular a uniform bound $k\ll\alpha^{-2}\log(1/\alpha)$
on such a sequence would bound all the multiplicities.
\end{cor}
\begin{proof}
Use $U,V,T$ of the proof of Proposition~\ref{prop:zwknecessary} and take $d=m-1$. For $d=0$ the assertion follows at once. Otherwise $U^{(d)}(\gamma)=V^{(d)}(\gamma)$, and
\[
 |U^{(d)}(\gamma)|\le \sup_{u\in\R}(|u|^d e^{-|u|/2})
                                  \,\|\nu\|_*\ll_d e^{k\alpha^2}.
\]
On a fixed small complex disk about $\gamma$ write $V=\exp(k\log(1+(e^{i\alpha}-1)w(iz)))$, taking the logarithm near one. Its exponent is $iT w(iz)+O_\gamma(T\alpha)$, also after any fixed number of differentiations on a smaller disk by Cauchy's estimate. In $V^{(d)}/V$ the product of $d$ first derivatives of the exponent is the only term with $d$ factors, by the product rule. Each other term is $O_{\gamma,d}(T^{d-1})$. Since $\gamma\ne0$, the derivative of $b^2/(b^2+z^2)$ at $\gamma$ is non-zero. Thus $|V^{(d)}(\gamma)|\gg_{\gamma,d} T^d |V(\gamma)|$ for large $T$. Finally \eqref{eq:zwhsquare} gives
\[
 \log|V(\gamma)|=-k\alpha^2\big(w(i\gamma)(1-w(i\gamma))/2+O(\alpha^2)\big).
\]
Combining the upper and lower bounds on the derivative gives
\[
 d\log T\le \big(1+w(i\gamma)(1-w(i\gamma))/2+O(\alpha^2)\big)k\alpha^2
                         +O_{\gamma,d}(1).
\]
Divide by the coefficient of $k\alpha^2$ and then by $\log T$, which tends to infinity. This gives the first claim. For the last one use $T>1/\alpha$ eventually and $w(i\gamma)(1-w(i\gamma))\le1/4$, since $w(i\gamma)=b^2/(b^2+\gamma^2)$ belongs to $[0,1]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:introwindow}]
The implication from the finite integral follows from Theorem~\ref{thm:zwifinite} and~Corollary~\ref{cor:zwhheight}. The converse assertions are proved in Proposition~\ref{prop:zwknecessary} and the first paragraph of its proof.
\end{proof}

\section{The mixed intersection and the arithmetic comparison}\label{sec:liu}

\noindent
We return to the original interval and its translate by $t=\log X$. First we express $C(t)$ as a sum over prime powers, including the term at the ramified prime and the contribution of both real places. We then restrict both the sum and the values of $X$ to split primes, and return to the two components of the exceptional classes in the introduction. In this section the arithmetic inequality enters only in the proof of Corollary~\ref{cor:intro}, which is given in Section~\ref{subsec:proofintro}.

\subsection{The mixed pairing and the primes}\label{subsec:mixed}

The explicit formula for $C(\log X)$ separates the contributions of the two degrees, the real places and the prime powers between $X/2$ and $2X$.

\begin{para}\label{par:polarization}
\emph{The weight function and the two sums.} For $y>0$ put
\[
  k(y)=\int_{1/2}^1\one_{[1/2,1)}(yu)\,du,\qquad
  S(X)=\sum_{m\ge2}\ell(M_m) k(m/X),\qquad \kappa=L/2.
\]
Only $1/2<y<2$ contributes. Directly $k(y)=1-1/(2y)$ on $[1/2,1]$ and $k(y)=1/y-1/2$ on $[1,2]$. In particular $k(y)=y^{-1/2}R_f(\log y)$, by the formula for $R_f$ in the proof of Proposition~\ref{prop:explicit}. Thus $S(X)$ is a finite sum over the prime powers $m$ with $X/2<m<2X$, with the coefficients $\ell(M_m)$ of Proposition~\ref{prop:indices}. For $X\ge2$ define
\[
                T(X)=2\sum_{j\ge1}K_0(-2j)X^{-2j}.
\]
All terms are positive by the integral for the transform of $R_f$, namely $K_0(s)=\int_\R R_f(u)e^{(s-1/2)u}\,du$ with $R_f\ge0$. In fact
\[
  K_0(-2j)=\frac{(1-2^{-2j-1})(2^{2j}-1)}{2j(2j+1)}.
\]
At $X=2$ the summands are $O(j^{-2})$. Hence $T(X)$ is bounded for $X\ge2$ and is $O(X^{-2})$ for $X\ge4$. The numbers $0,-2,-4,\dots$ are the poles of the factor $\Gamma(s/2)^2$ of $\Xi_K$; the sum $T(X)$, together with the term $2K_0(0)=2\kappa$, is the contribution of the two real places to the formula which follows. The next proposition gives the mixed pairing $C(\log X)$ in terms of the sum $S(X)$.
\end{para}

\begin{prop}\label{prop:mixed}
For $X\ge2$ we have
\begin{equation}\label{eq:mixed}
            S(X)=\kappa(X-1)-\sqrt X\,C(\log X)-T(X).
\end{equation}
\end{prop}
\begin{proof}
Put $t=\log X$. Apply \eqref{eq:explicit} to $f+\tau_t f$, subtract the two diagonal identities for $f$ and for $\tau_tf$ and divide by two. By symmetry the left side becomes $C(t)$. Since $\Phi_{\tau_t f}(1)=\sqrt X\,\Phi_f(1)$ and $\Phi_{\tau_t f}(0)=\Phi_f(0)/\sqrt X$, the two degree terms give
\[
 \Phi_{\tau_t f}(1)\Phi_f(0)+\Phi_f(1)\Phi_{\tau_t f}(0)
       =\kappa(\sqrt X+1/\sqrt X).
\]
In each of the other terms the function $R_h$ must be replaced by
\[
 \frac{R_{f+\tau_t f}(v)-R_f(v)-R_{\tau_t f}(v)}2
                  =\tfrac12\big(R_f(v-t)+R_f(v+t)\big).
\]
Since $t\ge L$ and $R_f$ vanishes for $|v|\ge L$, this expression is zero at $v=0$, and the second summand is zero for every $v\ge0$. Thus the finite contribution, including the factor $-2$ in \eqref{eq:explicit}, is
\[
 -\sum_{m\ge2}\ell(M_m)\frac{R_f(\log(m/X))}{\sqrt m}
           =-\frac{S(X)}{\sqrt X}.
\]
The term $c_\infty R_h(0)$ disappears, and the two real places contribute
\[
                  -\int_0^\infty k_\infty(v)R_f(v-t)\,dv .
\]
For $v>0$ expand $k_\infty(v)=2e^{-v/2}/(1-e^{-2v})$ and integrate the non-negative terms. Since the support of $R_f(v-t)$ lies in $[0,\infty)$, the integral without the minus sign equals
\[
      2\sum_{j\ge0}X^{-1/2-2j}
          \int_\R e^{(-1/2-2j)u}R_f(u)\,du
                 =\frac{2\kappa+T(X)}{\sqrt X}.
\]
Here the integral in the $j$-th term is $K_0(-2j)$, with $K_0(0)=\kappa$. This includes the touching endpoints at $t=L$, since $R_f(v-L)$ vanishes linearly at zero. Combining the three contributions and multiplying by $\sqrt X$ gives $\sqrt X\,C(t)=\kappa(X+1)-S(X)-2\kappa-T(X)$, as asserted.
\end{proof}

Thus, after the two degrees and the real places have been accounted for, only prime powers in $[X/2,2X]$ occur in \eqref{eq:mixed}. The identity holds for every $X\ge2$ without any hypothesis on the zeros.

\subsection{The two sides of Liu's inequality}\label{subsec:twosides}

We specialize the two sides of Liu's inequality, recalled in \S~\ref{intro:liu}, to two intervals on the identity component, and we compare them with the mixed pairing.

\begin{para}\label{par:twocomponents}
\emph{The two group elements.} For $K/\Q$ the group in \cite[\S2]{Liu} has two elements. In the notation of \S~\ref{intro:liu} we take $D=8$ and the cutoff $B=2$. We take the function on the non-identity component to be zero, that is, $h_{-1}=0$. On the identity component put
\[
              h(u)=\one_{[0,L)}(u)+\sqrt X\,\one_{[t,t+L)}(u),
                           \qquad t=\log X\ge L .
\]
Thus $h=h_1$ is the sum of two intervals of width $L$, which start at $0$ and at $t$ and have the heights $1$ and $\sqrt X$; they are disjoint because $t\ge L$. The two quantities of the interval comparison reduce to
\begin{align*}
 \mathcal P(h)&=\sum_{\substack{p>2,\ j\ge1\\ \chi_8(p^j)=1}}
          (\log p)\int_\R h(u-j\log p)h(u)e^{-u}\,du,\\
 \mathcal M(h)&=\tfrac12\left(\int_\R h(u)\,du\right)
                    \left(\int_\R h(u)e^{-u}\,du\right).
\end{align*}
At an odd prime the Frobenius element of $\operatorname{Gal}(K/\Q)$ is the identity if the prime splits and the non-trivial automorphism if it is inert. Its $j$-th power therefore fixes the identity under left translation exactly when $\chi_8(p^j)=1$. The factor $1/2$ in $\mathcal M$ is the reciprocal of the group order. Since $e^{-u/2}h(u)=f(u)+\tau_t f(u)$, the two integrals in $\mathcal M$ are precisely the two degrees,
\[
      \int_\R h(u)\,du=L(1+\sqrt X),\qquad
      \int_\R h(u)e^{-u}\,du=\tfrac12(1+X^{-1/2}).
\]
The omission of the prime two in $\mathcal P$ will account for a constant. The mixed pairing is expressed by these two quantities in the next lemma.
\end{para}

\begin{lem}\label{lem:liuid}
One has
\begin{equation}\label{eq:zwgliu}
 C(\log X)=2\big(\mathcal M(h)-\mathcal P(h)\big)
                   -L-\frac{3\kappa+T(X)}{\sqrt X}.
\end{equation}
\end{lem}
\begin{proof}
For odd $p$ there is no contribution within one interval, since $j\log p>L$. The translate of the first interval can meet the second only. Setting $v=e^u/X$ gives
\[
 \int h(u-j\log p)h(u)e^{-u}\,du
       =X^{-1/2}\int_1^2\one_{[p^j/X,2p^j/X)}(v)\frac{dv}{v^2}
       =X^{-1/2} k(p^j/X),
\]
where in the last step we put $w=1/v$. Indeed $dv/v^2=-dw$, and $p^j/X\le v<2p^j/X$ becomes $1/2<(p^j/X)w\le1$. This gives exactly the integral defining $k$, up to endpoints of measure zero. If $2^a\le X<2^{a+1}$, then $a\ge1$ and the two possibly non-zero weights at the powers of two sum to
\[
 k(2^a/X)+k(2^{a+1}/X)
     =1-\frac{X}{2^{a+1}}+\frac{X}{2^{a+1}}-\frac12
     =\frac12 .
\]
By \eqref{eq:index} the corresponding sum in $S(X)$ is $(\log2)/2=\kappa$, whereas each non-zero odd coefficient is $2\log p$. Consequently
\[
  2\sqrt X\,\mathcal P(h)=S(X)-\kappa,\qquad
  2\mathcal M(h)=\kappa(\sqrt X+2+X^{-1/2}).
\]
It follows that $2\sqrt X(\mathcal M(h)-\mathcal P(h))$ equals $\kappa(X+2\sqrt X+1)-S(X)+\kappa$. Substituting \eqref{eq:mixed} and using $2\kappa=L$ gives \eqref{eq:zwgliu}.
\end{proof}

By \eqref{eq:zwgliu} an upper bound for $\mathcal P(h)-\mathcal M(h)$ is the same as a lower bound for $C(\log X)$. In particular the two-interval case of Liu's inequality at $X$ is a lower bound for the mixed pairing at $t=\log X$; the constants are compared in Remark~\ref{rem:twointervals}.

\subsection{First restrictions at split primes}\label{subsec:splitprimes}

We now show that the first powers of the split primes, and the values of $X$ at these primes, suffice to determine the supremum of the distances of the zeros from the critical line.

\begin{cor}\label{cor:splitprimes}
For $X,Y\ge2$ put
\[
 S_1(X)=2\sum_{\chi_8(p)=1} k(p/X)\log p,\qquad
 M(Y)=\max_{\substack{p\le Y\\ \chi_8(p)=1}}
        \left(\frac{S_1(p)-\kappa p}{\sqrt p}\right)_+ ,
\]
where $p$ runs over rational primes. An empty maximum is taken
to be zero. Then, without any hypothesis on the zeros,
\begin{equation}\label{eq:splitlimit}
 \lim_{Y\to\infty}\frac{\log(1+M(Y))}{\log Y}
               =\sup_\rho|\Re(\rho)-1/2|.
\end{equation}
More precisely, for all sufficiently large $Y$ and every zero
with $|\Im(\rho)|\le\log(Y/2)$,
\[
 |\Re(\rho)-1/2|\log Y
       \le \log(1+M(Y))+O\big(\log^2(2+\log Y)\big).
\]
\end{cor}

\begin{proof}
\emph{Removing the higher powers.}
By Proposition~\ref{prop:indices} the term of $S_1(X)$ at $p$ is the contribution of $M_p$ to $S(X)$. We first estimate the effect of omitting the higher powers and the ramified prime. The powers of two contribute $\kappa$ by the calculation in Lemma~\ref{lem:liuid}. Since $0\le k\le1/2$ and $k(y)=0$ for $y\ge2$,
\[
 0\le S(X)-S_1(X)\le \kappa+
 \sum_{2\le j\le \log(2X)/\log 2}\ \sum_{p\le(2X)^{1/j}}\log p
 \ll\sqrt X .
\]
Indeed the product of the primes $n<p\le2n$ divides $\binom{2n}n\le4^n$. Summing this bound for the logarithms over $(2^{i-1},2^i]$ up to the least power of two greater than or equal to $x$ gives $\sum_{p\le x}\log p\ll x$. The term $j=2$ is therefore $O(\sqrt X)$ and all the terms with $j\ge3$ together are $O(X^{1/3}\log(2X))$.

By \eqref{eq:mixed},
\[
 -C(\log X)=\frac{S_1(X)-\kappa X}{\sqrt X}
      +\frac{S(X)-S_1(X)+\kappa+T(X)}{\sqrt X}.
\]
The second term is non-negative and bounded by a fixed constant $B_1$ for $X\ge2$, by the estimate just proved and the bound for $T(X)$, including $X=2$. Since $0\le (a+b)_+-a_+\le b$ for $b\ge0$, we have
\begin{equation}\label{eq:spliterror}
 0\le C_-(\log X)-
       \left(\frac{S_1(X)-\kappa X}{\sqrt X}\right)_+\le B_1.
\end{equation}

\smallskip\noindent
\emph{The points at which to evaluate the sum.}
We next restrict $X$ itself to split primes. Fix $p$ and let $X$ increase. The weight $k(p/X)$ is zero up to $p/2$, equals $X/p-1/2$ from $p/2$ to $p$, equals $1-X/(2p)$ from $p$ to $2p$, and is zero thereafter. Its successive slopes are
\[
                  0,\qquad 1/p,\qquad -1/(2p),\qquad 0 .
\]
The only decrease occurs at $p$.

For the interpolation truncate only the sum over primes, writing
\[
 S_{1,Y}(X)=2\sum_{\substack{p\le Y\\ \chi_8(p)=1}}
                      k(p/X)\log p .
\]
The values defining $M(Y)$ still involve the full sum $S_1$. List the split primes up to $Y$ in increasing order and adjoin $2$ and $2Y$ as endpoints. On an interval between consecutive points of the list, every change of slope in the interior is an increase. The truncated sum is therefore convex there. At a listed prime $p$ we have
\[
       S_{1,Y}(p)\le S_1(p)\le\kappa p+M(Y)\sqrt p .
\]
The first inequality uses non-negativity, including for primes between $Y$ and $2p$. At $X=2$ the truncated sum is zero since the smallest split prime is $7$. At $X=2Y$ it is also zero, since $p/(2Y)\le1/2$ throughout the sum.

Let $a<b$ be consecutive points of the list and write $X=(1-\lambda)a+\lambda b$, $0\le\lambda\le1$. Convexity of $S_{1,Y}$ and concavity of the square root give
\begin{align*}
 S_{1,Y}(X)&\le(1-\lambda)S_{1,Y}(a)+\lambda S_{1,Y}(b)\\
 &\le\kappa X+M(Y)\big((1-\lambda)\sqrt a+\lambda\sqrt b\big)\\
 &\le\kappa X+M(Y)\sqrt X .
\end{align*}
This also applies when the list consists of the two added endpoints alone. If $2\le X\le Y/2$, every contributing prime is strictly less than $2X\le Y$, so $S_{1,Y}(X)=S_1(X)$. Taking positive parts and applying \eqref{eq:spliterror} gives
\begin{equation}\label{eq:splitinterpolation}
      C_-(\log X)\le M(Y)+B_1\qquad(2\le X\le Y/2).
\end{equation}
In particular the two comparisons go in opposite directions. For $Y\ge2$ they give
\[
 M(Y)\le\max_{\substack{p\le Y\\\chi_8(p)=1}} C_-(\log p)
       \le\sup_{2\le X\le Y}C_-(\log X)\le M(2Y)+B_1 .
\]
The first inequality uses \eqref{eq:spliterror} at the listed primes, and the last uses \eqref{eq:splitinterpolation} with cutoff $2Y$.

\smallskip\noindent
\emph{The growth rate.}
By continuity on $[0,L]$ and \eqref{eq:splitinterpolation} with $X=e^u$, for $Y\ge4$ we have
\begin{align*}
 1+\int_0^{\log(Y/2)}C_-(u)\,du
 &\le 1+\int_0^L C_-(u)\,du
      +(\log(Y/2)-L)(M(Y)+B_1)\\
 &\ll (1+M(Y))\log Y .
\end{align*}
Apply \eqref{eq:zwicount} with $\log(Y/2)$ in place of $T$. The additional $\log\log Y$ on taking logarithms is absorbed in the error, and replacing $\log(Y/2)$ by $\log Y$ on the left adds at most $L/2$. This proves the stated finite estimate. Divide by $\log Y$, let $Y$ tend to infinity for a fixed zero and then take the supremum. This gives the lower limit in \eqref{eq:splitlimit}. For the upper limit put $\Delta=\sup_\rho|\Re(\rho)-1/2|$. By \eqref{eq:spliterror} and \eqref{eq:zwdC}, for every split prime $p\le Y$,
\[
        \left(\frac{S_1(p)-\kappa p}{\sqrt p}\right)_+
        \le C_-(\log p)\le Y^\Delta\sum_\rho |K_0(\rho)|.
\]
Taking the maximum gives $\log(1+M(Y))\le\Delta\log Y+\log(1+\sum_\rho|K_0(\rho)|)$ since $Y^\Delta\ge1$. This is the matching upper bound, including $\Delta=0$.
\end{proof}

\begin{para}\label{par:otherweights}
\emph{Comparison with other criteria.} In \cite[Cor.~12.3]{Scott} the weight at an unramified rational prime $p$ includes the number of prime ideals of norm $p$ in a fixed number field. For $K$ this number is $1+\chi_8(p)$, precisely the coefficient of $k(p/X)\log p$ in $S_1(X)$. Scott forms a determinant from four weighted moments and subtracts a square. Here the same split primes serve a second purpose. They give the values $X=p$ at which the slope of $S_1(X)$ can decrease. This is what allows us to pass from the values at these primes to \eqref{eq:splitinterpolation}.

The weight in \cite[\S8a, Thm.~E]{Andante}, evaluated at $X/(2p)$, is exactly $k(p/X)$. Indeed its two non-zero pieces become $X/p-1/2$ for $X\le p<2X$ and $1-X/(2p)$ for $X/2<p<X$. The corresponding Mellin transform is
\[
 \int_0^\infty k(1/(2u))u^{-s}\,\frac{du}{u}
    =2^s\int_0^\infty k(y)y^s\,\frac{dy}{y}=2^s K_0(s),
\]
where the last equality follows from $k(y)=y^{-1/2}R_f(\log y)$. Spencer-Buff and K\"orner take primes outside the class of one modulo a factorial and integrate the cube of the positive part of the error with a power weight. They require convergence for arbitrarily large fixed factorial moduli. Here the field is fixed in Corollary~\ref{cor:splitprimes}, and the limit uses only the running maximum over split primes. We shall use the same weight at inert primes in Corollary~\ref{cor:inertgrowth}.
\end{para}

\begin{para}\label{par:exampleseven}
For instance, take $X=7$. The only split prime strictly between $7/2$ and $14$ is $7$ itself. As $k(1)=1/2$, the first restriction contributes $\log7$. The two powers $4,8$ contribute $\kappa$ in all, and the inert prime $3$ enters through $k(9/7)=5/18$. Thus
\[
        S_1(7)=\log7,\qquad S(7)=\log7+\kappa+\tfrac59\log3 .
\]
This is the calculation of the two restrictions at $3$ and $7$ in Example~\ref{ex:threeandseven}, now with their intersection weights.
\end{para}

\subsection{The two components under inversion}\label{subsec:components}

We return to the intersection formula of Proposition~\ref{prop:zwlbridge} and express the preceding results by the two components, under inversion, of the classes attached to test functions. The equivalence of the first and the fourth assertion below is Weil's criterion for the class of test functions used here.

\begin{cor}\label{cor:zwlsign}
Fix $\sigma>1/2$ and a prime over which to construct the two
chains of Proposition~\ref{prop:zwlbridge}. For a real class $E$ in the
completed orthogonal sum of their spaces of slopes put
$\|E\|^2=-E\cdot E$, $E^\pm=(E\pm\iota^*E)/2$, and write
\[
                    E_t=Z_\sigma(g+\tau_tg).
\]
The following assertions are equivalent.
\begin{enumerate}
\item $\|Z_\sigma(h)^-\|\le\|Z_\sigma(h)^+\|$ for every test function
as in Proposition~\ref{prop:zwlbridge} with $a>\sigma$.
\item $\|E_t^-\|\le\|E_t^+\|$ for every $t\ge0$.
\item $\|E_{\log p}^-\|\le\|E_{\log p}^+\|$ for every sufficiently
large split prime $p$.
\item All the non-trivial zeros of both factors of $\zeta_K$
are on the critical line.
\end{enumerate}
Moreover, without assuming these assertions,
\begin{equation}\label{eq:splitclasses}
 \lim_{Y\to\infty}\frac1{\log Y}
  \log\left(1+\max_{\substack{p\le Y\\\chi_8(p)=1}}
       \big(\|E_{\log p}^-\|^2-\|E_{\log p}^+\|^2\big)_+\right)
       =\sup_\rho|\Re(\rho)-1/2|.
\end{equation}
\end{cor}

\begin{proof}
\emph{The sign.}
Inversion is an isometry for the negative of the intersection form and has square one. Since $\iota^*E^+=E^+$ and $\iota^*E^-=-E^-$, applying inversion to both arguments gives $E^+\cdot E^-=-E^+\cdot E^-$, so the two components are orthogonal. For $E=Z_\sigma(h)$ we therefore have
\[
  \|E^+\|^2-\|E^-\|^2
    =-(E^++E^-)\cdot(E^+-E^-)
    =-E\cdot\iota^* E=\mathcal W_K(h,h).
\]
Here the last equality is \eqref{eq:zwlbridge}. Since the two norms are non-negative, their order is the order of their squares.

For every fixed $a>\sigma$, $f$ has compact support and bounded variation, and $r$ is integrable with weight $e^{a|u|}$. Thus $g=f-r*f$ and $dg=df-r*df$ satisfy the required bounds. A translation by $t$ increases either weighted norm by at most a factor $e^{a|t|}$. In particular $E_t$ is defined for every $t$, and the first assertion gives the second. The second gives the third by taking $t=\log p$.

For $E=E_t$, expand the self-pairing by \eqref{eq:zwdsub}. The two diagonal terms are $g_0$, and the cross terms are $C(t)$ and $C(-t)=C(t)$. Thus
\[
       \|E_t^+\|^2-\|E_t^-\|^2=2g_0+2C(t).
\]
Under the third assertion $C(\log p)\ge-g_0$ for every sufficiently large split prime. Including the finitely many smaller ones, we obtain a uniform bound for $C_-(\log p)$ at all split primes. By \eqref{eq:spliterror} this bounds $M(Y)$ for all $Y$. Taking $Y=2X$ in \eqref{eq:splitinterpolation} bounds $C_-(t)$ for every $t\ge L$, and continuity deals with $[0,L]$. This proves the fourth assertion by Corollary~\ref{cor:zwdRH}. Conversely, on the critical line $\Phi_h(1-\rho)=\overline{\Phi_h(\rho)}$ for real $h$. Hence the self-pairing is $\sum_\rho|\Phi_h(\rho)|^2\ge0$, which gives the first assertion. The equivalence uses only the interpolation in Corollary~\ref{cor:splitprimes} and the one-sided criterion.

\smallskip\noindent
\emph{The size of the difference.}
Without assuming any of the four assertions, we have
\[
     \big(\|E_t^-\|^2-\|E_t^+\|^2\big)_+=2(-C(t)-g_0)_+ .
\]
Since $|x_+-y_+|\le |x-y|$, the right side differs from $2C_-(t)$ by at most $2g_0$. At $t=\log p$, \eqref{eq:spliterror} therefore gives
\[
 \left|
   \big(\|E_{\log p}^-\|^2-\|E_{\log p}^+\|^2\big)_+
       -2\left(\frac{S_1(p)-\kappa p}{\sqrt p}\right)_+
 \right|\le 2(g_0+B_1).
\]
The difference of two maxima over the same finite set is bounded in absolute value by the maximum of the absolute differences. Thus the maximum in \eqref{eq:splitclasses} differs from $2M(Y)$ by at most $2(g_0+B_1)$, also if both maxima are empty. For $x,y\ge0$ one has $|\log(1+x)-\log(1+y)|\le |x-y|$, and replacing $2M(Y)$ by $M(Y)$ inside the logarithm changes it by at most $\log 2$. Division by $\log Y$ and \eqref{eq:splitlimit} prove \eqref{eq:splitclasses}. In fact the finite estimate of Corollary~\ref{cor:splitprimes} holds with $M(Y)$ replaced by the maximum in \eqref{eq:splitclasses}, since the logarithm changes by at most $2(g_0+B_1)+\log 2$.
\end{proof}

\subsection{\texorpdfstring{Proof of Corollary~\ref{cor:intro}}{Proof of the corollary of the introduction}}\label{subsec:proofintro}

\begin{proof}[Proof of Corollary~\ref{cor:intro}]
Take $X=p$ with $p$ split, and use $h$ as in \S~\ref{par:twocomponents}. We check the specialization of \cite[Thm.~2.1]{Liu}, as recalled in \S~\ref{intro:liu}. We assign both intervals to the identity element of $\operatorname{Gal}(K/\Q)$ and take the function on the other component to be zero. Their starting points are $0,\log p$. Since $p\ge7$, the two half-open intervals of width $L$ are disjoint. The heights $1,\sqrt p$ are positive real numbers, as allowed in that theorem. The field discriminant is eight and the group order is two. The cutoff $2$ excludes exactly the ramified prime. Each Frobenius conjugacy class above the cutoff is a singleton, so the average over the class introduces no additional factor. The two coefficients in Liu's upper bound are $1^2 e^0=1$ and $(\sqrt p)^2 e^{-\log p}=1$. Thus the inequality reads
\[
 \mathcal P(h)-\mathcal M(h)\le2C_K(L),\qquad
 C_K(L)=\frac{1-e^{-L}}{2}
   \left(\frac{\log8}{2}-\gamma_E-\log(2\pi)
             -\log(1-e^{-L})+\frac{L}{e^L-1}\right).
\]
Here $C_K(L)=(\tfrac72\log2-\gamma_E-\log(2\pi))/4$; in the notation of \S~\ref{intro:liu}, $C_K$ is the function $C_D$ for $D=8$. By Lemma~\ref{lem:liuid}, $2\sqrt p\,\mathcal P(h)=S(p)-\kappa$. Its terms of exponent one at odd primes give precisely $S_1(p)$. All remaining terms are non-negative. It follows that
\begin{align*}
 S_1(p)&\le 2\sqrt p\,\mathcal P(h)
          \le 2\sqrt p\,\mathcal M(h)+4C_K(L)\sqrt p\\
       &=\kappa(p+1)+(2\kappa+4C_K(L))\sqrt p .
\end{align*}
By Proposition~\ref{prop:explicit} we have $2\kappa+4C_K(L)=g_0+\log(32/27)>0$. Subtracting $\kappa p$ and dividing by $\sqrt p$, we obtain
\[
             M(Y)\le g_0+\log(32/27)+\kappa/\sqrt7
\]
for every $Y$, since $7$ is the least split prime.

By \eqref{eq:splitinterpolation} with $Y=2X$ and continuity on $[0,L]$, $C_-(t)$ is bounded for all $t\ge0$. This proof of boundedness uses only the interpolation in Corollary~\ref{cor:splitprimes}. We may now apply Corollary~\ref{cor:zwdRH} to obtain the critical line for both factors. On that line $K_0(\rho)=|\Phi_f(\rho)|^2$, so \eqref{eq:zwdC} gives $|C(t)|\le C(0)=g_0$, with the value in Proposition~\ref{prop:explicit}.
\end{proof}

For comparison with Liu's argument it is useful to keep the constants in the two-interval inequality.

\begin{rem}\label{rem:twointervals}
Liu's use of a fixed width in \cite[\S7]{Liu} and his comparison in \cite[Thm.~12.1]{Liu} motivate this calculation. The latter theorem treats all conjugacy classes with a common width at most $1/10$. For the width $\log2$ in Corollary~\ref{cor:intro} we use his general Theorem~2.1 on the identity component alone. Note that we passed to the mixed term of the explicit formula in Proposition~\ref{prop:mixed} while we still had an equality. We apply the arithmetic inequality just once for each $p$, to the non-negative sum of the two weighted indicators.

We now compare the constants. Substitution of the arithmetic inequality into \eqref{eq:zwgliu} gives, at a split prime $p$,
\[
 C(\log p)\ge-g_0-\log(32/27)-\frac{3\kappa+T(p)}{\sqrt p},
\]
since $L+4C_K(L)=g_0+\log(32/27)$. This lower bound suffices for boundedness after interpolation. The stronger inequality $C(t)\ge-g_0$ follows from the critical line in the last step of the proof. Boundedness also gives $\int_0^T C_-(u)\,du=O(T)$, so the hypothesis of Theorem~\ref{thm:introwindow} holds for every sufficiently small $\alpha$. This gives the finite approximations in \eqref{eq:zwftangent} throughout the stated range of $k$.
\end{rem}

\begin{para}\label{par:closingliu}
On a curve the Hodge index theorem gives the sign after subtraction of the two fiber degrees. On our arithmetic surface the ordinary negative of the intersection form gives the two squared lengths. It cannot order them on the entire space, since a non-zero class with $\iota^*E=-E$ has $E^+=0$. Formula \eqref{eq:splitclasses} identifies the comparison that remains for the classes arising from test functions. It suffices to compare the two lengths for $g+\tau_{\log p}g$ at split primes. The growth of the excess of the squared length of the anti-invariant component over that of the invariant component gives precisely the exponent in \eqref{eq:zwirate}.
\end{para}

\section{Two restrictions of the determinant line for a quadratic field}\label{sec:fields}

\noindent
We now allow the quadratic field to vary. Over a split prime Frobenius fixes both sheets of the cover. Over an inert prime it interchanges them. In the first case we have compared a test function with its translate on the same sheet. We shall see what the second comparison measures and why it is useful to make it for a family of fields. In this section we carry out, for an arbitrary quadratic field, the calculations of Sections~\ref{sec:geometry} and~\ref{sec:liu}: the restrictions of the determinant line, the expression of the two mixed pairings by prime powers, and the intersection formula. The consequences for the zeros are drawn in Section~\ref{sec:inert}.

\subsection{The model on a double cover}\label{subsec:doublecover}

We begin with the model: for a separable double cover of the projective line over a finite field we consider, together with the graph of a power of Frobenius, the graph of that power followed by the covering involution. The two graphs have the same two degrees.

\begin{para}\label{par:twographs}
\emph{The two graphs on a curve.} Let $Y\to\mathbb P^1$ be a separable double cover over $\F_q$, with $Y$ smooth, projective and geometrically connected. Let $\jmath$ be the covering involution and $F$ the $q$-power Frobenius. We consider the two graphs of $F^n$ and $\jmath F^n$ for $n\ge1$. At an unramified closed point of degree $r$ on the base, put $\chi=1$ or $-1$ according as the point splits or is inert. If $r\mid n$, put $j=n/r$. On each of the $r$ geometric fibers in the orbit, the two numbers of fixed points are
\[
                        1+\chi^j,\qquad 1-\chi^j .
\]
Indeed $F^r$ acts on the two points as the identity or the transposition, and composition with $\jmath$ reverses the two possibilities. At a ramified point with $r\mid n$ each geometric fiber contributes one to each count. When $r\nmid n$ neither map has fixed points over the orbit. These are intersection counts with the diagonal, since the differential of either map is zero.

Both maps have degree $q^n$. In the notation of \S~\ref{par:curve} subtract $H+q^nV$ from either graph and divide by $q^{n/2}$. The resulting class has square $-2g_Y$, where $g_Y$ is the genus, by the same calculation with the normal bundle. Its intersection with the diagonal corrected by $H+V$ is $q^{-n/2}(\#\operatorname{Fix}-1-q^n)$. The corrected diagonal also has square $-2g_Y$. Its sum with either normalized graph is orthogonal to both fibers and hence to their ample sum. The Hodge index theorem gives
\[
  0\ge -4g_Y+2q^{-n/2}(\#\operatorname{Fix}-1-q^n),
\]
whence $\#\operatorname{Fix}\le1+q^n+2g_Yq^{n/2}$ for either map. In particular the change of graph leaves the two degrees unchanged. This is the reason for using the same product of degrees in the two arithmetic comparisons.
\end{para}

\subsection{The two characters and the two pairings}\label{subsec:characters}

Next we fix a quadratic field $K_D$ and introduce its character, the two completed functions, their Weil pairings and the two mixed pairings $C_{D,\pm}$.

\begin{para}\label{par:fields}
\emph{The two characters.} Let $D\ne1$ be a fundamental discriminant, $d=|D|$ and $K_D=\Q(\sqrt D)$. The primitive quadratic character attached to $K_D$ is $\chi_D=(D/\,\cdot\,)$, with the Kronecker symbol. Its conductor is $d$. For instance the fields with $D=8$ and $D=-8$ give different characters of conductor eight. Write $a=0$ if $D>0$ and $a=1$ if $D<0$, so that $\chi_D(-1)=(-1)^a$. We identify the two elements of $\operatorname{Gal}(K_D/\Q)$ with $1,-1$ by their action on $\sqrt D$. The Frobenius at $p\nmid d$ is then $\chi_D(p)$, and the primes dividing $d$ are ramified. These assertions and the classification of quadratic characters by their inducing primitive characters are the usual quadratic reciprocity and discriminant formulas \cite{Dav,Neu}. In particular $\zeta_{K_D}(s)=\zeta(s)L(s,\chi_D)$, by the Euler factors.
\end{para}

\begin{para}\label{par:completions}
\emph{The completed functions.} We use the entire functions
\[
 \xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s),\qquad
 \xi_D(s)=(d/\pi)^{(s+a)/2}\Gamma((s+a)/2)L(s,\chi_D).
\]
Here $\xi_D(s)=\xi(s,\chi_D)$ in the notation of \cite{D}. We use the classical continuation and functional equations of $\zeta$ and primitive Dirichlet $L$-functions \cite{Dav}. In particular the two completions have order one, are real on the real axis, and are invariant under $s\mapsto1-s$. Their zeros are precisely the zeros of the respective functions in the open critical strip. For the sign of the functional equation of $\xi_D$ one may divide the functional equation for the completed Dedekind zeta function of $K_D$ by the one for $\Q$. In fact, with the complex factor $(2\pi)^{-s}\Gamma(s)$, the completed product satisfies
\[
 2\xi(s)\xi_D(s)=(2\sqrt d)^a s(s-1)d^{s/2}
 \big(\pi^{-s/2}\Gamma(s/2)\big)^{2-2a}
 \big((2\pi)^{-s}\Gamma(s)\big)^a\zeta_{K_D}(s).
\]
For $a=1$ this uses the duplication formula for $\Gamma$. The right side is invariant under $s\mapsto1-s$ by \cite{Neu}. Since $\xi(1-s)=\xi(s)$, division and analytic continuation give $\xi_D(1-s)=\xi_D(s)$ for both parities.

We recall the argument on the boundary of the strip; it uses no information about zeros at the center. For $\sigma>1$ put $B(t)=-\Re\big((\zeta_{K_D}'/\zeta_{K_D})(\sigma+it)\big)$. The Euler product gives $3B(0)+4B(t)+B(2t)\ge0$ by the trigonometric inequality in the proof of \eqref{eq:zwiregion}. For fixed $t\ne0$, multiply by $\sigma-1$ and let $\sigma$ decrease to one. The simple pole at one gives $3-4m(t)-m(2t)\ge0$, where $m(t)$ is the order of vanishing at $1+it$. Thus $m(t)=0$. At one the simple pole also gives $L(1,\chi_D)\ne0$, and reflection deals with the other edge. Indeed, away from $s=0,1$ on the two edges neither the gamma factors nor the conductor factor has a zero or a pole. At $s=0,1$ the completed functions are non-zero by the functional equations and the values at one.
\end{para}

\begin{para}\label{par:hermitian}
\emph{The two Hermitian pairings.} For $\eta=\xi$ or $\xi_D$ let $\rho$ run over the zeros of $\eta$, with multiplicity, in a sum indexed by $\eta(\rho)=0$. For compactly supported complex functions of bounded variation put
\[
 \mathcal W_\eta(h,l)=
    \sum_{\eta(\rho)=0}\Phi_h(\rho)
                         \overline{\Phi_l(1-\bar\rho)} .
\]
This form is Hermitian by the symmetry $\rho\mapsto1-\bar\rho$ of the set of zeros; it is Weil's pairing for the function $\eta$, in the notation of \cite[\S2.2]{D}. For real $h,l$ we have $\overline{\Phi_l(1-\bar\rho)}=\Phi_l(1-\rho)$, so that for the field $K=K_8$ the pairing $\mathcal W_K$ of \S~\ref{intro:pairing} is $\mathcal W_\xi+\mathcal W_{\xi_8}$. To see absolute convergence, apply Jensen's formula as in Lemma~\ref{lem:zwhdisk} to $\xi(s)\xi_D(s)$ on the disk of radius five about $2+iy$. Multiplication by $e^{\pi|y|/2}$ gives a polynomial upper bound in $2+|y|$ there by Stirling's formula and the classical bounds in fixed strips. At the center the Euler products give a lower bound by a negative power. The disk of radius four therefore contains $O_D(\log(2+|y|))$ zeros. This gives the local count for each factor. Each transform in the sum is $O((1+|\Im(\rho)|)^{-1})$ by integration by parts.

With $f,L,K_0$ as in \eqref{eq:test} and \eqref{eq:zwdC}, set for $\delta=\pm1$
\begin{align}
 C_{D,\delta}(t)
   &=\mathcal W_\xi(\tau_t f,f)+\delta\mathcal W_{\xi_D}(\tau_t f,f)
                                                          \notag\\
   &=\sum_{\xi(\rho)=0}K_0(\rho)e^{(\rho-1/2)t}
       +\delta\sum_{\xi_D(\rho)=0}K_0(\rho)e^{(\rho-1/2)t}.
                                                 \label{eq:signedzeros}
\end{align}
Both functions are real, even and continuous by the symmetries of the zeros and locally uniform absolute convergence. We abbreviate the two signs to $+,-$; thus $C_{8,+}=C$. The sum counts a common zero with the sum of its multiplicities. In the difference it is the difference of the multiplicities that matters.
\end{para}

\subsection{The two restrictions of the power maps}\label{subsec:tworestrictions}

We first realize the two arithmetic weights by restrictions of the power maps of Section~\ref{sec:geometry}. The proof includes the primes of the discriminant, since their two weights must agree even when several primes ramify.

\begin{prop}\label{prop:zwpdet}
Keep the notation of \S~\ref{par:fields}. Let $\zeta_d=e^{2\pi i/d}$, $U=\Z[\zeta_d]$ and for
$\delta=\pm1$ put
\[
 d_\delta(Z)=\prod_{\substack{v\bmod d\\\chi_D(v)=\delta}}
                                  (Z-\zeta_d^v).
\]
For a prime power $p^j$, $j\ge1$, let $m_{p^j,\delta}\in U$
be the value at $Z=\zeta_d$ of the following polynomial,
performing any indicated division before evaluation,
\[
 \begin{cases}
 d_\delta(Z^{p^j})/d_{\delta\chi_D(p)}(Z^{p^{j-1}})&(p\nmid d),\\
 d_\delta(Z^{p^j})&(p\mid d).
 \end{cases}
\]
Then multiplication by $m_{p^j,\delta}$ is injective and
\begin{equation}\label{eq:zwpdet}
 \frac{2}{\varphi(d)}\log[U:m_{p^j,\delta}U]
                 =(1+\delta\chi_D(p^j))\log p .
\end{equation}
At $p\nmid d$ the image is $pU$ or $U$ according as
$\chi_D(p^j)=\delta$ or $-\delta$. At $p\mid d$ both images
are $\mathfrak p U$, with $\mathfrak p$ the ramified prime of
$K_D$ above $p$.
\end{prop}
\begin{proof}
The group of the cyclotomic extension acts on the two sets of roots through $\chi_D$. For completeness, let $G_r=\sum_{v\bmod d}\chi_D(v)\zeta_d^{rv}$; for $(r,d)=1$ a permutation of the terms gives $G_r=\chi_D(r)G_1$. For any $p\mid d$ there exists a unit $u\bmod d$ with $u\equiv1\bmod d/p$ and $\chi_D(u)=-1$. Indeed the reduction on unit groups is onto by the Chinese remainder theorem, and triviality on the kernel would contradict primitivity. When $p\mid r$ this substitution gives $G_r=-G_r$, so that $G_r=0$ whenever $r$ is not prime to $d$. Finite Fourier orthogonality now yields $\varphi(d)|G_1|^2=d\varphi(d)$, and conjugation gives $\overline{G_1}=\chi_D(-1)G_1$, so $G_1^2=D$. Thus the fixed field of $\ker\chi_D$ is $K_D$ and $d_\delta$ has coefficients in $\mathcal O_{K_D}$. Only the square of the Gauss sum $G_1$ is needed here.

Suppose $p\nmid d$. With $Y=Z^{p^{j-1}}$ the quotient factors as
\[
 \prod_{w:\,d_{\delta\chi_D(p)}(w)=0}
                       \frac{Y^p-w^p}{Y-w}.
\]
Indeed the $p$-th power map carries this set bijectively to the roots of $d_\delta$. Each quotient is a polynomial. At $x=\zeta_d^{p^{j-1}}$ the factor for $w=x$, when present, is $p x^{p-1}$. Each other factor is $x^{p-1}(1-\omega^p)/(1-\omega)$ with $\omega=w/x\ne1$, and it is a unit: the ratio is a geometric sum, and its reciprocal is a geometric sum in $\omega^p$ by choosing a positive inverse of $p$ modulo the order of $\omega$. The factor $w=x$ occurs exactly when $\chi_D(p^j)=\delta$.

Suppose $d=p^e n$ with $p\nmid n$, $e\ge1$. Write $\Phi_n^{\rm cyc}$ for the cyclotomic polynomial. The product of the two values is $\Phi_d^{\rm cyc}(\zeta_d^{p^j})$. The polynomial identity
\[
 \Phi_d^{\rm cyc}(Z)=
       \Phi_n^{\rm cyc}(Z^{p^e})/
       \Phi_n^{\rm cyc}(Z^{p^{e-1}})
\]
follows by listing the roots of the two monic polynomials. Now $(\zeta_d^{p^j})^{p^{e-1}}$ has order $n$. The same factor calculation, this time over all primitive $n$-th roots, gives $p$ times a unit, including $n=1$. The automorphism $\zeta_d\mapsto\zeta_d^u$ chosen above fixes $\zeta_d^{p^j}$ and interchanges the two values. It preserves each prime of $U$ above $p$, since $\zeta_d^{u-1}$ is a $p$-th root of unity and reduces to one at each such prime. Thus the automorphism sends every polynomial in $\zeta_d$ to a congruent element modulo that prime. Since the two ideals are supported above $p$, the automorphism interchanging them fixes all their prime factors. Thus their prime ideal factorizations agree, and their product is $pU=(\mathfrak p U)^2$. Uniqueness of factorization in the ring of cyclotomic integers gives the claim, using the classical description $U=\mathcal O_{\Q(\zeta_d)}$ and quadratic ramification \cite{Neu}. In all cases the values are non-zero. Finally $[U:pU]=p^{\varphi(d)}$, and in the ramified case the two equal indices multiply to this number. The formula \eqref{eq:zwpdet} follows.
\end{proof}

The product of the two restrictions has a simpler interpretation. At an unramified prime one image is $pU$ and the other is $U$. At a ramified prime both images are $\mathfrak p U$, where $\mathfrak p^2=p\mathcal O_{K_D}$. In either case
\[
 m_{p^j,+}m_{p^j,-}U=pU,\qquad
 \frac{1}{\varphi(d)}\log[U:m_{p^j,+}m_{p^j,-}U]=\log p.
\]
Compare Le Blanc \cite[\S2, (2.6)]{LeBlanc}. Let $m\ge1$. On the multiplicative group over $\Z$ the intersection of $Z^m-1=0$ with $\Phi_{p^j}^{\rm cyc}(Z^m)=0$, where $\Phi_{p^j}^{\rm cyc}$ is the cyclotomic polynomial, has degree $m\log p$. Indeed the quotient by the first equation is free of rank $m$ over $\Z$ and the second reduces to $\Phi_{p^j}^{\rm cyc}(1)=p$. Division by $m$ gives the same degree as above. Keeping the two restrictions separate in \eqref{eq:zwpdet} also records the value of the quadratic character at $p^j$.

There is also a way to read the two degrees directly from the local Euler factors. Form the matrix whose diagonal entries are the coefficients of $(p^j)^{-s}$ in $-\zeta'(s)/\zeta(s)$ and whose other two entries are the corresponding coefficients in $-L'(s,\chi_D)/L(s,\chi_D)$. Then
\[
 (\log p)
 \begin{pmatrix}1&\chi_D(p^j)\\ \chi_D(p^j)&1\end{pmatrix}
 \begin{pmatrix}1\\ \delta\end{pmatrix}
   =\frac{2}{\varphi(d)}\log[U:m_{p^j,\delta}U]\begin{pmatrix}1\\ \delta\end{pmatrix}.
\]
Indeed the eigenvalue on the left is $(1+\delta\chi_D(p^j))\log p$, so the equality follows from \eqref{eq:zwpdet}. For $p\nmid d$ this is the matrix of rank one for the characters $1,\chi_D$ in the local calculation of Sono \cite[Thm.~2.4(c)]{Sono}. For $p\mid d$ the off-diagonal entries vanish and both eigenvalues are $\log p$. Thus the two restrictions give integral lattices whose indices recover the two eigenvalues, also at the ramified primes.

\begin{para}\label{par:oneline}
\emph{Putting the restrictions on one line.} For $X\ge2$ set
\[
 S_{D,\delta}(X)=\sum_{\substack{p\ {\rm prime}\\ j\ge1}}(1+\delta\chi_D(p^j))(\log p)\,k(p^j/X),
\]
with $k$ as in \S~\ref{par:polarization}; only finitely many weights are non-zero. For rational $X$ choose a positive integer $l$ clearing the denominators of the weights $k(p^j/X)$. On the determinant line $\bigwedge_{\Z}^{\varphi(d)}U$ take the map induced by multiplication by
\[
         \prod_{k(p^j/X)>0}m_{p^j,\delta}^{\,l k(p^j/X)} .
\]
Then $S_{D,\delta}(X)$ is $2/(l\varphi(d))$ times the logarithm of the index of its image. This follows by multiplication of determinants, with absolute value giving the index. Equivalently, after any preceding product $M$ the quotient of $MU$ by $M m_{p^j,\delta}U$ is $U/m_{p^j,\delta}U$ by injectivity. Thus this is a succession of restrictions in the sense of \S~\ref{par:kernels}. For $D=8$ we have $d_\delta(Z)=Z^2-\delta\sqrt2 Z+1$ and the factor $2/\varphi(d)$ is $1/2$. The positive sign gives exactly the line used for Proposition~\ref{prop:indices} under $Z\mapsto\zeta_8$, and $S_{8,+}(X)$ is the sum $S(X)$ of \S~\ref{par:polarization}.
\end{para}

For example, consider again the primes $3$ and $7$ of Example~\ref{ex:threeandseven}. In the order $+,-$, the two indices at $7$ are $7^4,1$, whereas at $3$ they are $1,3^4$. At $3^2$ they are $3^4,1$, since the square of the non-trivial Frobenius element is the identity. At $2$ both indices are $4$. Indeed $\varphi(8)=4$ and \eqref{eq:zwpdet} gives $\frac12\log[U:m_{2,\delta}U]=\log2$ for either sign. In each case half the logarithm of either index is $\log p$ times the corresponding number of fixed points on a geometric fiber in \S~\ref{par:twographs}.

\subsection{The two mixed pairings}\label{subsec:twomixed}

We next separate the contributions of the finite and infinite places for the two choices of sign. For $D=8$ and $\delta=1$ the result specializes to Proposition~\ref{prop:mixed}. For $\delta=-1$ it gives the difference of the mixed pairings for $\zeta(s)$ and $L(s,\chi_D)$.

\begin{prop}\label{prop:archfamily}
For $\nu=0,1$ put
\[
             \Omega_\nu(X)=\sum_{j\ge0}K_0(-\nu-2j)X^{-\nu-2j}.
\]
For $X\ge2$ we have $0\le \Omega_1(X)\le \Omega_0(X)\ll1$ and
\begin{align}
 \sqrt X\, C_{D,\delta}(\log X)
       &=\kappa(X+1)-S_{D,\delta}(X)-\Omega_0(X)-\delta \Omega_a(X),
                                                   \label{eq:archfamily}\\
 C_{D,+}(0)&=g_0+\tfrac12\log(d/8)+a\log(32/27).  \label{eq:diagfamily}
\end{align}
In particular the two degrees give exactly the same term for
the two signs.
\end{prop}
\begin{proof}
For the sum we use the explicit formula for $K_D$. For the difference we subtract that formula from twice the formula for $\Q$. Indeed, a zero of $\zeta$ of multiplicity $m$ and of $L(s,\chi_D)$ of multiplicity $n$ has multiplicity $m+n$ in the product, and $2m-(m+n)=m-n$. Here either multiplicity may be zero. In a single calculation we can therefore take the combination with coefficients $1-\delta,\delta$ for $\Q,K_D$ respectively.

Apply the unconditional explicit formula \cite[\S2, (1)--(2), pp.~358--359]{BF}, recalled in \S~\ref{par:BF}, as in Propositions~\ref{prop:explicit} and~\ref{prop:mixed}, using the even function
\[
          \tfrac12\big(R_f(v-t)+R_f(v+t)\big),\qquad t=\log X.
\]
It is the function used in the proof of Proposition~\ref{prop:mixed}, so the regularity conditions follow from Proposition~\ref{prop:explicit}. At a zero $\rho$ the transform gives
\[
  \tfrac12 K_0(\rho)
       \big(e^{(\rho-1/2)t}+e^{-(\rho-1/2)t}\big).
\]
Replacing $\rho$ by $1-\rho$ in the second sum gives \eqref{eq:signedzeros}. Each field has the same pole term. As the two coefficients sum to one, it contributes $\kappa(\sqrt X+1/\sqrt X)$. The logarithmic coefficients at $p^j$, divided by $\log p$, combine to give
\[
       (1-\delta)+\delta(1+\chi_D(p^j))=1+\delta\chi_D(p^j).
\]
Thus the finite term is $-S_{D,\delta}(X)/\sqrt X$, also at ramified primes. All constant terms multiply $R_f(t)=0$.

For a field of degree $n$ with $r$ real places, the kernel in the remaining integral for this function is
\[
 \frac12\left(\frac{n}{2\sinh(v/2)}+\frac{r}{2\cosh(v/2)}\right).
\]
The minus sign in front of this integral comes from the difference of the values of the function at zero and at $v$. For $\Q$ the pair $(n,r)$ is $(1,1)$, and for $K_D$ it is $(2,2-2a)$. Thus for $v>0$ the combined kernel is
\[
 \frac{1+\delta}{4\sinh(v/2)}
      +\frac{1+\delta(1-2a)}{4\cosh(v/2)}
     =\frac{e^{-v/2}(1+\delta e^{-av})}{1-e^{-2v}}.
\]
Each of its two parts before taking the sign can be integrated separately. Indeed for $\nu=0,1$,
\begin{align*}
 \int_0^\infty\frac{e^{-(1/2+\nu)v}}{1-e^{-2v}}R_f(v-t)\,dv
 &=\sum_{j\ge0}X^{-1/2-\nu-2j}
                \int_\R e^{(-1/2-\nu-2j)u}R_f(u)\,du\\
 &=X^{-1/2}\Omega_\nu(X).
\end{align*}
For the first equality expand the reciprocal of the denominator, use monotone convergence and put $u=v-t$. The support lies in $v\ge0$ and at $t=L$ the function $R_f(v-t)$ vanishes linearly at $v=0$. The integral proves the ordering, and $\Omega_0(X)=\kappa+T(X)/2$ is bounded by \S~\ref{par:polarization}. This proves \eqref{eq:archfamily}, which for $D=8$ and $\delta=1$ reduces to \eqref{eq:mixed}.

For the diagonal take $R_f$ itself and subtract the formula for $K_8$ from the formula for $K_D$. The pole terms cancel, and the prime terms vanish since $R_f(\log m)=0$ for $m\ge2$. The discriminant contributes $\tfrac12\log(d/8)$ since $R_f(0)=1/2$. Only the number of real places can contribute further: when $a=1$ it drops by two, and the change is then
\begin{align*}
 \pi R_f(0)-2\int_0^\infty
       \frac{R_f(0)-R_f(v)}{2\cosh(v/2)}\,dv
  &=2\int_0^L\frac{R_f(v)}{2\cosh(v/2)}\,dv\\
  &=\int_1^2\frac{2-x}{x(1+x)}\,dx
    =\log(32/27).
\end{align*}
Here we used $\int_0^\infty(2\cosh(v/2))^{-1}\,dv=\pi/2$ and $x=e^v$. For $a=0$ there is no change, and \eqref{eq:diagfamily} is proved.
\end{proof}

\subsection{Inversion and the covering involution}\label{subsec:inversionfamily}

It remains to interpret the two mixed pairings $C_{D,\pm}$ as intersection numbers on the arithmetic surface.

\begin{para}\label{par:inversionfamily}
We describe the classes whose intersections occur in this calculation. For $\eta=\xi,\xi_D$ let $Z^\eta(h)$ be the class in Proposition~\ref{prop:zwlbridge} with $\sigma=1$ and $\Xi_K'/\Xi_K$ replaced by $\eta'/\eta$. We extend both branch maps complex linearly. For the compactly supported test functions of \S~\ref{par:hermitian},
\begin{equation}\label{eq:eachclass}
   \mathcal W_\eta(h,l)
      =-Z^\eta(h)\cdot\overline{\iota^* Z^\eta(l)} .
\end{equation}
Indeed, on $\Re(s)=3/2$ each logarithmic derivative is $O_D(\log(2+|\Im(s)|))$ by Stirling's formula and the Euler product. The local count in \S~\ref{par:hermitian} permits the same horizontal sides as in Proposition~\ref{prop:zwlbridge} for both factors at once. Subtraction of the logarithmic derivative at $2+i\Im(s)$ in the Hadamard expansion gives the same $O_D(\log^2(2+|\Im(s)|))$ bound there, since each factor is of order one. Both transforms are $O((1+|\Im(s)|)^{-1})$ in the fixed strip. The residue and Plancherel calculations of that proposition now apply to each factor separately for real test functions. For complex test functions both sides of \eqref{eq:eachclass} are linear in $h$ and conjugate linear in $l$. This proves the formula by taking real and imaginary parts.

Take the orthogonal direct sum of two copies of the space in Proposition~\ref{prop:zwlbridge}. By \eqref{eq:signedzeros} and \eqref{eq:eachclass} the mixed pairing is the negative of the following intersection
\[
 C_{D,\delta}(t)=
 -\big(Z^\xi(\tau_t f),\,\delta Z^{\xi_D}(\tau_t f)\big)
 \cdot\iota^*\big(Z^\xi(f),\, Z^{\xi_D}(f)\big).
\]
Adding the translated class, with its indicated sign, to the original class gives
\[
 E_{D,\delta}(t)=
  \big(Z^\xi(f+\tau_t f),\,Z^{\xi_D}(f+\delta\tau_t f)\big).
\]
The covering involution acts by $1$ on the trivial character and by $-1$ on the quadratic character. It is this action on the translated test function that changes $\delta$. Inversion $\iota$ exchanges the two exceptional chains \emph{within each copy}. As in Corollary~\ref{cor:zwlsign}, write $E^\pm=(E\pm\iota^*E)/2$ for $E=E_{D,\delta}(t)$. By \eqref{eq:eachclass},
\begin{equation}\label{eq:signedindex}
 \|E^+\|^2-\|E^-\|^2=-E\cdot\iota^*E
                 =2C_{D,+}(0)+2C_{D,\delta}(t).
\end{equation}
Indeed both diagonal terms in each copy have the same sign since $\delta^2=1$. The two mixed terms agree by evenness and acquire the sign $\delta$ in the second copy. In particular a change of sheet affects just the mixed intersection.

We can now compare the two constructions for $D=8$. Take $\sigma=1$ in Corollary~\ref{cor:zwlsign}, so that $E_t=Z_1(g+\tau_tg)$. Then
\[
 -E_{8,+}(t)\cdot\iota^*E_{8,+}(t)
      =2C(0)+2C(t)=-E_t\cdot\iota^*E_t .
\]
The first equality follows from \eqref{eq:signedindex} and $C_{8,+}=C$. For the second, expand the self-pairing of $g+\tau_tg$ and use \eqref{eq:zwdsub} on each of its four terms. Thus one may first subtract both degrees and work with the product, or first separate the two factors and keep the original interval. The equality concerns the differences of squared lengths. It does not identify the individual lengths in the two constructions.
\end{para}

\section{A comparison at inert primes for the whole family}\label{sec:inert}

\noindent
In Section~\ref{sec:liu} we placed both intervals on the identity component. We now place the second one on the other component. For a fixed field we determine exactly which zeros enter this comparison. We then let the field vary. The argument in this section does not use the conclusion of Corollary~\ref{cor:intro}. The main results are Theorem~\ref{thm:orders}, which describes what the comparison at inert primes means for one field, and Theorem~\ref{thm:allfields}, from which Theorem~\ref{thm:introfamily} follows.

\subsection{The inequality assumed}\label{subsec:inertinput}

We begin by writing out the two-interval case of Liu's inequality in which the second interval lies on the other component.

\begin{para}\label{par:inertinput}
Fix $D$ as in \S~\ref{par:fields}. We choose an integer $B\ge2$ at least as large as every prime dividing $D$; it stays fixed as $X$ varies. We call such an integer an \emph{admissible} cutoff for $D$. For $X\ge2$, $t=\log X$, take
\[
 h_1(u)=\one_{[0,L)}(u),\qquad
 h_{-1}(u)=\sqrt X\,\one_{[t,t+L)}(u).
\]
In the notation of \cite[\S2]{Liu}, recalled in \S~\ref{intro:liu}, the two expressions to be compared are
\begin{align*}
 \mathcal P_D(X)
 &=\sum_{\substack{q>B\\ j\ge1}}(\log q)\sum_{\tau=\pm1}
       \int_\R h_\tau(u-j\log q)
           h_{\chi_D(q)^j\tau}(u)e^{-u}\,du,\\
 \mathcal M(X)
 &=\tfrac12\left(\sum_{\tau=\pm1}\int_\R h_\tau(u)\,du\right)
           \left(\sum_{\tau=\pm1}\int_\R h_\tau(u)e^{-u}\,du\right)
   =\tfrac{\kappa}{2}(\sqrt X+2+X^{-1/2}).
\end{align*}
Here $q$ runs over rational primes. The group has order two, giving the factor $1/2$, and each Frobenius conjugacy class above the cutoff is a singleton. Multiplication by its $j$-th power sends $\tau$ to $\chi_D(q)^j\tau$.

We record the exact specialization of \cite[Thm.~2.1]{Liu}. The starts $0,t$ are non-negative, the widths are $L>0$, and there is just one interval on each component. The heights are positive real numbers. Their squares times the exponentials of minus the starts are $1$ and $Xe^{-t}=1$. Finally the logarithm of the absolute discriminant divided by the degree is $(\log d)/2$, $1-e^{-L}=1/2$ and $L/(e^L-1)=L$. Consequently the asserted inequality for these intervals is
\begin{equation}\label{eq:inertinput}
 \mathcal P_D(X)-\mathcal M(X)\le2c_D,\qquad
 c_D=\tfrac14\left(\tfrac12\log d-\gamma_E-\log(2\pi)+2L\right).
\end{equation}
In the notation of \eqref{eq:introliu}, $c_D=C_D(L)$. We will use it only at $X=p$ for sufficiently large inert primes $p$. In particular no uniformity in $D$ is needed.
\end{para}

\subsection{The mixed intersection}\label{subsec:inertslack}

The following lemma is the counterpart of Lemma~\ref{lem:liuid}. Twice the difference between the right and left sides of \eqref{eq:inertinput} is the sum of $C_{D,+}(0)+C_{D,-}(\log X)$, the constant $(1-a)\log(32/27)$ and a non-negative term of order $O_{D,B}(X^{-1/2})$. The constant vanishes for an imaginary quadratic field.

\begin{lem}\label{lem:inertslack}
Let $R_{D,B}(X)$ be the sum of the terms of $S_{D,-}(X)$
at the primes $q\le B$. For $X\ge2$ we have
\begin{align}
 2\big(2c_D+\mathcal M(X)-\mathcal P_D(X)\big)
    &= C_{D,+}(0)+C_{D,-}(\log X)+(1-a)\log(32/27)\notag\\
    &\quad+\frac{R_{D,B}(X)+\Omega_0(X)-\Omega_a(X)}{\sqrt X}.
                                                    \label{eq:inertslack}
\end{align}
The last fraction is non-negative and $O_{D,B}(X^{-1/2})$.
\end{lem}
\begin{proof}
Since $j\log q>L$, the only possible meeting is from the earlier to the later interval. It occurs on the required component only if $\chi_D(q)^j=-1$, that is, if $q$ is inert and $j$ is odd. The substitution $v=e^u/X$ gives the integral in Lemma~\ref{lem:liuid}, namely $X^{-1/2}k(q^j/X)$. Thus
\begin{equation}\label{eq:inertodd}
 2\sqrt X\,\mathcal P_D(X)
  =2\sum_{\substack{q>B,\ \chi_D(q)=-1\\ j\ge1,\ j\ {\rm odd}}}
               (\log q)\,k(q^j/X)
  = S_{D,-}(X)-R_{D,B}(X).
\end{equation}
At a ramified prime the coefficient $1-\chi_D(q^j)$ in $S_{D,-}$ is one for every $j$. All these terms occur in $R_{D,B}$, since every ramified prime is at most $B$. For an unramified prime at or below the cutoff the coefficient is two at odd powers of inert primes and zero otherwise. This accounts for all the terms subtracted in \eqref{eq:inertodd}.

Using \eqref{eq:archfamily} and the formula for $\mathcal M$ gives
\[
 2(\mathcal M(X)-\mathcal P_D(X))
    = L+C_{D,-}(\log X)
          +\frac{R_{D,B}(X)+\Omega_0(X)-\Omega_a(X)}{\sqrt X}.
\]
By \eqref{eq:diagfamily} and the value of $g_0$ in Proposition~\ref{prop:explicit}, $4c_D+L=C_{D,+}(0)+(1-a)\log(32/27)$. At each excluded prime at most three powers can lie in $[X/2,2X]$ by their ratio, so $0\le R_{D,B}(X)\ll_B1$. Now use Proposition~\ref{prop:archfamily}.
\end{proof}

\begin{para}\label{par:scott}
\emph{Comparison with the identity of Scott.} We give the precise comparison with \cite[Thm.~11.1, (71)--(72)]{Scott}. His identity applies here since the only non-trivial irreducible Artin function is the entire function $L(s,\chi_D)$. Put $t=\log X$ and multiply (72) there by two. Each interval contributes $c_D$ before doubling, so the left side becomes the left side of \eqref{eq:inertslack}. After multiplication by $e^{-u/2}$ the two test functions are $f$ and $\tau_t f$. For the two diagonal terms the function is $R_f(v)$, and for the two mixed terms the functions are $R_f(v-t),R_f(v+t)$. In (71) the factor $1/2$ from the group order cancels the factor two from the equal diagonal terms. The mixed terms also give equal sums by reflection. The two characters take the values $1$ and $-1$ at the non-identity element. Thus Scott's sum over zeros is
\[
 C_{D,+}(0)+C_{D,-}(t)
      =\tfrac12\big(\|E^+\|^2-\|E^-\|^2\big),
       \qquad E=E_{D,-}(t).
\]

At an omitted prime $q$ the weight of the non-identity element at the $j$-th power is $(1-\chi_D(q^j))/2$. At a ramified prime this is $1/2$ by averaging over the inertia group. The omitted prime sum in the doubled formula is therefore $R_{D,B}(X)/\sqrt X$. The functions of the mixed terms vanish at zero since $t\ge L$, and the two intervals lie on different components. Thus both the conductor term for the mixed pair and the integral with denominator $2\sinh(v/2)$ vanish.

It remains to consider complex conjugation. In a real quadratic field it fixes each component, giving
\[
 2\int_0^L\frac{R_f(v)}{2\cosh(v/2)}\,dv=\log(32/27).
\]
In an imaginary quadratic field it interchanges the components. For $v>0$ only $R_f(v-t)$ can contribute, and
\[
 \int_0^\infty\frac{R_f(v-t)}{2\cosh(v/2)}\,dv
       =\frac{\Omega_0(X)-\Omega_1(X)}{\sqrt X}
\]
by Proposition~\ref{prop:archfamily}. This accounts for every term of \eqref{eq:inertslack}. The identity holds without any assumption on the location of the zeros. The question is whether a bound for one sign at the logarithms of inert primes controls the mixed intersection for all translations.

For example, when $D=8$ and $B=2$, the two powers of two in Lemma~\ref{lem:liuid} again give $R_{8,2}(X)=\kappa$. The two gamma terms now cancel. For $D=-4$ and $B=2$ the same finite term occurs, but the gamma terms give $\Omega_0-\Omega_1$, and the constant $(1-a)\log(32/27)$ vanishes. Thus the change of parity is visible even though the same prime ramifies.
\end{para}

\subsection{Interpolation at inert primes}\label{subsec:inertinterp}

As in Corollary~\ref{cor:splitprimes}, a bound at the primes of one kind gives a bound for all $X$. Here the primes are the inert ones, and the bound which we assume is weaker than \eqref{eq:inertinput}: any constant is allowed on the right.

\begin{lem}\label{lem:inertinterp}
Suppose that, for some finite $A_D$,
\begin{equation}\label{eq:inertweak}
            \mathcal P_D(p)-\mathcal M(p)\le A_D
\end{equation}
at all sufficiently large inert primes $p$. Then $C_{D,-}(t)$
is bounded below for $t\ge0$.
\end{lem}
\begin{proof}
Keep only the terms with $j=1$ in \eqref{eq:inertodd} and put
\[
            J(X)=2\sum_{\substack{q>B\\\chi_D(q)=-1}}
                           (\log q)\,k(q/X).
\]
For a sufficiently large inert prime $p$,
\[
 J(p)\le2\sqrt p\,\mathcal P_D(p)
      \le\kappa(p+1)+(2\kappa+2A_D)\sqrt p .
\]
The constant $A_D$ need not be positive. Taking $A\ge \max(0,3\kappa+2A_D)$ absorbs the constant $\kappa$ since $\sqrt p\ge1$. Increasing $A$ for the finitely many exceptions, we have $J(p)\le\kappa p+A\sqrt p$ at every inert prime $p>B$.

Fix $X\ge2$, take $Y=2X$ and truncate the sum defining $J(v)$ to $q\le Y$. As in Corollary~\ref{cor:splitprimes}, the only downward change of slope of the term at $q$ is at $v=q$. Thus the truncated sum is convex between successive primes in the list, with $1$ and $2Y$ adjoined. We use $1$ as left endpoint since $q=3$ can now occur. The sum vanishes at both endpoints and at a listed prime $p$ is bounded above by $J(p)$. Since $v\mapsto\kappa v+A\sqrt v$ is concave, comparison with its chords bounds the truncated sum by this function on the entire interval, even if the list of primes is empty. At $v=X$ no contributing term has been omitted, and this proves $J(X)\le\kappa X+A\sqrt X$.

Above the cutoff only odd powers occur. Each prime contributing a power with $j\ge3$ is at most $(2X)^{1/3}$ and contributes at most $\log(2X)$ in all, since $2k\le1$ and $j\log q\le\log(2X)$. Hence
\[
 0\le S_{D,-}(X)-J(X)
     \le R_{D,B}(X)+(2X)^{1/3}\log(2X)\ll_B\sqrt X .
\]
Now \eqref{eq:archfamily} gives a lower bound for $C_{D,-}(\log X)$ for $X\ge2$, and continuity deals with $0\le t\le L$.
\end{proof}

\subsection{The comparison for one field}\label{subsec:orders}

For a fixed field the comparison at inert primes determines whether the two factors of $\zeta_{K_D}$ have the same zeros, with the same multiplicities, to the right of the critical line. Recall that $E_{D,-}(t)$ is the class of \S~\ref{par:inversionfamily} and that $C_{D,-}$ is defined in \eqref{eq:signedzeros}.

\begin{thm}\label{thm:orders}
For a fixed $D$ the following assertions are equivalent.
\begin{enumerate}
\item The upper bound \eqref{eq:inertweak} holds at all sufficiently
large inert primes, with some finite constant $A_D$.
\item At every $s$ with $1/2<\Re(s)<1$ the orders of vanishing
of $\zeta(s)$ and $L(s,\chi_D)$ agree.
\item The function $C_{D,-}$ is bounded on $\R$.
\item For $E=E_{D,-}(t)$ the difference
$\|E^-\|^2-\|E^+\|^2$ is bounded above independently of $t$.
\end{enumerate}
In the second assertion the order is taken to be zero at a
point where the function does not vanish.
\end{thm}
\begin{proof}
\emph{The one-sided estimate.}
Assume the first assertion. By Lemma~\ref{lem:inertinterp} choose $A>0$ with $H(t)=A+C_{D,-}(t)\ge0$ on $t\ge0$. We use the argument at the abscissa of convergence as in \cite[\S7]{Liu}. For the classical argument of Landau, see \cite[\S15.1]{MV07}. We apply this argument to the Laplace transform in \eqref{eq:orders}, allowing for a possible real zero of $L(s,\chi_D)$. The purpose of adding $A$ is to have a non-negative integrand for real $z$ without changing any residue in $\Re(z)>0$. Only a lower bound for $C_{D,-}$ is needed to choose $A$. For $\Re(z)>1/2$,
\begin{align}
 \int_0^\infty H(t)e^{-zt}\,dt
   &=\frac A z+
       \sum_{\xi(\rho)=0}
             \frac{K_0(\rho)}{z-(\rho-1/2)}
      -\sum_{\xi_D(\rho)=0}
             \frac{K_0(\rho)}{z-(\rho-1/2)} .\label{eq:orders}
\end{align}
Termwise integration follows from absolute summability of $K_0$ over both sets of zeros and the bound $e^{t/2}$ for the exponentials in \eqref{eq:signedzeros}. The right side is meromorphic with at most simple poles by normal convergence of the tails on compact sets.

Let $\sigma_c$ be the infimum of real $\sigma$ for which the integral converges. Thus $-\infty\le\sigma_c\le1/2$. The integral is holomorphic for $\Re(z)>\sigma_c$ by domination at a smaller real argument. It agrees there with the meromorphic continuation in \eqref{eq:orders}.

Suppose $\sigma_c>0$. If the continuation were regular there, choose $r>0$ such that it is holomorphic for $|z-\sigma_c|<r$. At $s_0=\sigma_c+r/4$ its Taylor series converges at $s_0-r/2$. Its terms at that argument are
\[
  \frac{(r/2)^j}{j!}\int_0^\infty t^j H(t)e^{-s_0t}\,dt
                      \qquad(j\ge0).
\]
Differentiation is justified by domination at $\sigma_c+r/8$. Since the terms are non-negative, monotone convergence gives convergence of the integral at $\sigma_c-r/4$, contrary to the definition of $\sigma_c$. Hence the continuation must have a pole at $\sigma_c$.

\smallskip\noindent
\emph{The sign at a real zero.}
There is no real zero of $\xi$ in $1/2<s\le1$. For $0<s<1$ the alternating Dirichlet series $\sum_{n\ge1}(-1)^{n-1}n^{-s}$ is strictly positive by grouping consecutive pairs and equals $(1-2^{1-s})\zeta(s)$ by continuation. At $s=1$ the residue of $\zeta$ gives $\xi(1)=1/2$. Consequently a pole at $\sigma_c>0$ could only arise from a real zero of $\xi_D$ of multiplicity $m$. Its residue would be
\[
                         -mK_0(1/2+\sigma_c)<0,
\]
since both factors in $K_0$ are positive on the real axis by their integral representations. The right side of \eqref{eq:orders} would tend to $-\infty$ as real $z$ decreases to $\sigma_c$ from above, whereas the left side is non-negative. Therefore $\sigma_c\le0$.

Thus \eqref{eq:orders} is holomorphic for $\Re(z)>0$. If $1/2<\Re(s)<1$, its residue at $z=s-1/2$ is $K_0(s)$ times the difference of the two orders of vanishing. Since $K_0(s)$ is non-zero there by \eqref{eq:zwdC}, the orders agree.

\smallskip\noindent
\emph{Returning to the two classes.}
Assume the second assertion. Reflection gives the same equality of orders in $0<\Re(s)<1/2$. At each common zero off the line the contributions to $C_{D,-}(t)$ cancel. At the remaining zeros $K_0(\rho)=|\Phi_f(\rho)|^2$ and $|e^{(\rho-1/2)t}|=1$. The sum of the absolute values of these weights for both functions is finite by \S~\ref{par:hermitian}. This proves the third assertion, which implies the fourth by \eqref{eq:signedindex}. Finally the fourth bounds $C_{D,+}(0)+C_{D,-}(t)$ below. By \eqref{eq:inertslack} this gives \eqref{eq:inertweak}, in fact for every $X\ge2$, and proves the equivalence.
\end{proof}

\begin{para}\label{par:quantitative}
The distinction between the two components is also quantitative. In the sum over zeros used in Corollary~\ref{cor:splitprimes}, the multiplicities of a common zero add. On the other component only their difference can contribute. The corresponding growth exponent is given by the next corollary.
\end{para}

\begin{cor}\label{cor:inertgrowth}
Fix $D$ and the cutoff $B$. Let $\Delta_D$ be the supremum of
$\Re(s)-1/2$ over the points $s$ in $1/2<\Re(s)<1$ at which
the orders of vanishing of $\zeta(s)$ and $L(s,\chi_D)$ differ.
Put $\Delta_D=0$ if there are no such points. Then
\begin{equation}\label{eq:inertgrowth}
 \limsup_{\substack{p\to\infty\\ \chi_D(p)=-1}}
 \frac{\log\big(1+(\mathcal P_D(p)-\mathcal M(p))_+\big)}
      {\log p}=\Delta_D .
\end{equation}
The same limit superior is obtained on replacing
$\mathcal P_D(p)-\mathcal M(p)$ either by the difference
$\|E^-\|^2-\|E^+\|^2$ for $E=E_{D,-}(\log p)$ or by
\[
                 \frac{J(p)-\kappa p}{\sqrt p},
       \qquad J(X)=2\sum_{\substack{q>B\\ \chi_D(q)=-1}}
                              (\log q)\,k(q/X),
\]
where $q$ runs over primes. In particular, if for every
$\epsilon>0$ we have $\mathcal P_D(p)-\mathcal M(p)
\le A_{D,\epsilon}p^\epsilon$ at all sufficiently large inert
primes, then \eqref{eq:inertweak} holds there.
\end{cor}

\begin{proof}
There are arbitrarily large inert primes. Indeed, given a finite list of them, choose a positive integer in a residue class modulo $d$ on which $\chi_D$ is $-1$ and congruent to one modulo every prime in the list. This is possible by the Chinese remainder theorem. At least one of its prime factors must be inert.

In \eqref{eq:signedzeros} with the minus sign, collect the terms at each distinct zero $\rho$ of either function. The coefficient of $e^{(\rho-1/2)t}$ is
\[
 K_0(\rho)\big(\operatorname{ord}_{\rho}\zeta
                   -\operatorname{ord}_{\rho}L(\,\cdot\,,\chi_D)\big).
\]
Thus a common zero contributes if and only if the two multiplicities differ. Whenever the coefficient is non-zero and $t\ge0$, we have $|e^{(\rho-1/2)t}|\le e^{\Delta_D t}$. Absolute summability of the coefficients gives $|C_{D,-}(t)|\ll_D e^{\Delta_D t}$. By \eqref{eq:inertslack} this proves the upper bound in \eqref{eq:inertgrowth}, and also the equality if $\Delta_D=0$.

Suppose that the limit superior is strictly smaller than $\Delta_D$ and choose $\theta$ strictly between them. Thus $0<\theta<1/2$. For all sufficiently large inert primes $p$ we have $\mathcal P_D(p)-\mathcal M(p)\le p^\theta$. For the first powers in Lemma~\ref{lem:inertinterp} this gives
\[
 J(p)\le\kappa(p+1)+2\kappa\sqrt p+2p^{1/2+\theta}
       \le\kappa p+A p^{1/2+\theta},
\]
where $A\ge0$ may be increased to cover every inert $p>B$. The function $v\mapsto\kappa v+A v^{1/2+\theta}$ is concave. The same comparison with chords as in Lemma~\ref{lem:inertinterp} therefore gives $J(X)\le\kappa X+A X^{1/2+\theta}$ for $X\ge2$. The omitted primes contribute $O_B(1)$ and the odd powers of exponent at least three above the cutoff contribute $O(X^{1/3}\log(2X))$. Thus \eqref{eq:archfamily} gives
\begin{align*}
 \sqrt X\,C_{D,-}(\log X)
 &=\kappa(X+1)-S_{D,-}(X)-\Omega_0(X)+\Omega_a(X)\\
 &\ge -A X^{1/2+\theta}-O_B(\sqrt X).
\end{align*}
Divide by $\sqrt X$, put $X=e^t$ and use continuity on $[0,L]$ to obtain
\[
                 A'e^{\theta t}+C_{D,-}(t)\ge0
                       \qquad(t\ge0)
\]
for some $A'>0$.

In the Laplace transform \eqref{eq:orders} the only change is that $A/z$ is replaced by $A'/(z-\theta)$. If the abscissa of convergence exceeded $\theta$, the Taylor series argument in Theorem~\ref{thm:orders} would give a real pole there. The added term is regular there, and a real pole of the difference has negative residue. This again contradicts non-negativity of the integral. The transform is therefore holomorphic for $\Re(z)>\theta$. Taking residues at $z=s-1/2$ and using $K_0(s)\ne0$ in the strip gives equality of the orders at every $s$ with $1/2+\theta<\Re(s)<1$. This contradicts $\theta<\Delta_D$ and proves \eqref{eq:inertgrowth}. It suffices that one point with unequal orders lie to the right of $1/2+\theta$. The supremum need not be attained.

To return to the surface, eliminate the mixed term $C_{D,-}(\log p)$ between \eqref{eq:signedindex} and \eqref{eq:inertslack}. The two diagonal terms cancel, giving the exact identity
\begin{align*}
 \|E^-\|^2-\|E^+\|^2
   &=4\big(\mathcal P_D(p)-\mathcal M(p)\big)-8c_D
     +2(1-a)\log(32/27)\\
   &\quad+\frac{2}{\sqrt p}\big(R_{D,B}(p)+\Omega_0(p)-\Omega_a(p)\big).
\end{align*}
The last line is non-negative and $O_{D,B}(p^{-1/2})$ by Lemma~\ref{lem:inertslack}. Since $|x_+-y_+|\le |x-y|$, we have
\[
 \left|\big(\|E^-\|^2-\|E^+\|^2\big)_+
          -4\big(\mathcal P_D(p)-\mathcal M(p)\big)_+\right|
            \ll_{D,B}1 .
\]
On $x\ge0$ the derivative of $\log(1+x)$ is at most one, and $0\le\log(1+4x)-\log(1+x)\le\log4$. Hence the two numerators in the limit superior differ by $O_{D,B}(1)$, and the second assertion is proved.

For the assertion about $J$ recall that $2\sqrt X\,\mathcal M(X)=\kappa(X+2\sqrt X+1)$. By \eqref{eq:inertodd} the difference $2\sqrt X\,\mathcal P_D(X)-J(X)$ is a sum over odd powers of exponent at least three. As in Lemma~\ref{lem:inertinterp} it is $O(X^{1/3}\log(2X))$. Consequently
\[
 2\big(\mathcal P_D(X)-\mathcal M(X)\big)
   =\frac{J(X)-\kappa X}{\sqrt X}-2\kappa
                         +O\big(X^{-1/6}\log(2X)\big).
\]
The term $-\kappa/\sqrt X$ has been included in the error. The same argument with positive parts and logarithms applies. In terms of \S~\ref{par:oneline}, $J(p)$ is the degree obtained by keeping just the restrictions with $\delta=-1$, $j=1$ and $q>B$ in the sum at $X=p$.

Under the hypothesis of the final assertion the limit superior is at most $\epsilon$ for every $\epsilon>0$. Thus $\Delta_D=0$, so there is no point in the open right half of the strip at which the orders differ. The implication from the second assertion of Theorem~\ref{thm:orders} to the first now gives the constant bound.
\end{proof}

We give the counterpart of \S~\ref{par:exampleseven} at the inert prime $3$. Take $D=8$, $B=2$ and $X=3$. The inert primes in $(3/2,6)$ are $3$ and $5$. Since $k(1)=1/2$ and $k(5/3)=1/10$, and no higher odd power occurs, we have
\[
  2\sqrt3\,\mathcal P_8(3)=J(3)=\log3+\tfrac15\log5.
\]
For $J(3)$ we keep only the first powers of the inert primes above $B$ in the product of \S~\ref{par:oneline}. The two remaining weights have denominators $2$ and $10$, so we may take $l=10$. The two restrictions give
\[
  [U:m_{3,-}^{\,5}m_{5,-}U]=3^{20}5^4,\qquad
  \frac1{20}\log(3^{20}5^4)=J(3).
\]
Indeed $m_{3,-}U=3U$, $m_{5,-}U=5U$ and $U$ has rank four over $\Z$. The omitted powers $2$ and $4$ together contribute $\kappa$ to $S_{8,-}(3)$, and the two gamma terms cancel. Thus \eqref{eq:archfamily} gives
\[
 \sqrt3\,C_{8,-}(\log3)=3\kappa-J(3)<0,
\]
since $2^{3/2}<3$. This shows why the diagonal terms must be kept. In \eqref{eq:signedindex} the sign to be tested is that of $C_{8,+}(0)+C_{8,-}(\log3)$.

\begin{para}\label{par:andantelemma}
There is a related cancellation in \cite[Lem.~1]{Andante}. For primes outside the residue class of one, the coefficient at a zero in their expansion is the average order of vanishing over all the characters of the modulus minus the order of $\zeta$. For a quadratic field, averaging over the two characters of the Galois group and subtracting the order of $\zeta$ gives half the order of $L(s,\chi_D)$ minus half the order of $\zeta$. Multiplication by $-2K_0(\rho)$ gives exactly the coefficient in the proof of Corollary~\ref{cor:inertgrowth}. A zero common to $\zeta$ and $L(s,\chi_D)$ with equal multiplicities disappears from $C_{D,-}(t)$, although both contributions to $C_{D,+}(0)$ remain. To resolve this ambiguity we now vary the field.
\end{para}

\subsection{A first moment off the critical line}\label{subsec:moment}

We need the following elementary mean value. Mean values of real Dirichlet $L$-functions at the central point, where the problem is much deeper, go back to Jutila \cite{Jut81} and to Goldfeld and Hoffstein \cite{GH85}; here the point $s$ lies to the right of the critical line and the average is over all odd integers, so that the P\'olya--Vinogradov inequality suffices.

\begin{lem}\label{lem:zwrmoment}
Fix $s$ with $1/2<\sigma=\Re(s)<1$. For odd positive integers
$m$ put $\psi_m(n)=\big(\frac{8m}{n}\big)$, using the Kronecker
symbol. We sum over positive integers throughout. Then
\begin{equation}\label{eq:zwrmoment}
 \lim_{X\to\infty}
 \frac1{\#\{m\le X:m\ {\rm odd}\}}
       \sum_{\substack{m\le X\\m\ {\rm odd}}} L(s,\psi_m)
   =\sum_{\substack{l\ge1\\l\ {\rm odd}}}\frac{\varphi(l)}{l^{1+2s}}
   =\frac{(1-2^{-2s})\zeta(2s)}
          {(1-2^{-1-2s})\zeta(1+2s)}\ne0 .
\end{equation}
In particular at least one real quadratic field has $L(s,\chi_D)\ne0$ at the prescribed point.
\end{lem}
\begin{proof}
\emph{The characters being averaged.}
Write $m=m_0 r^2$ with $m_0$ square-free. Since $2m_0$ is square-free and congruent to $2$ modulo four, $8m_0$ is a positive fundamental discriminant, and $\psi_m$ is induced modulo $8m$ by $\chi_{8m_0}$. Indeed the additional factor $(r^2/n)$ is one for $(r,n)=1$ and zero otherwise. Every character being averaged is non-principal, since the inducing character has conductor $8m_0>1$. Using all odd $m$ permits an elementary interchange of the two sums.

\smallskip\noindent
\emph{The character sum bound.}
For clarity we give the version of the P\'olya--Vinogradov bound needed for both sums below; see \cite[Ch.~23]{Dav} and \cite[Thm.~9.18]{MV07}. For any non-principal character $\psi$ modulo $Q$ and any finite interval of integers $I$,
\begin{equation}\label{eq:zwrpv}
             \left|\sum_{n\in I}\psi(n)\right|
                       \ll\sqrt Q\log(2Q).
\end{equation}
First let $\psi$ be primitive of conductor $q>1$. Its Fourier coefficients $\sum_{u\bmod q}\psi(u)e^{2\pi i ju/q}$ vanish for $(j,q)>1$ and otherwise have absolute value $\sqrt q$. For the first assertion take a prime $p$ dividing $(j,q)$ and multiply $u$ by a unit congruent to one modulo $q/p$ on which the character is non-trivial. Such a unit exists by primitivity. For the second assertion all the coefficients with $(j,q)=1$ have equal modulus by substitution. The finite Parseval identity gives $q\sum_{u\bmod q}|\psi(u)|^2=q\varphi(q)$ for the sum of their squared moduli. The coefficient with $j=0$ vanishes. Fourier inversion and the finite geometric progression now give
\[
 \left|\sum_{n\in I}\psi(n)\right|
 \le\frac{1}{\sqrt q}\sum_{j=1}^{q-1}\frac{2}{|1-e^{2\pi i j/q}|}
 \ll\sqrt q\sum_{1\le j\le q/2}\frac1j .
\]
For a character induced from conductor $q$ impose coprimality to the primes dividing $Q$ but not $q$ by inclusion and exclusion. Each divisor of their product gives an interval sum of the primitive character times a number of absolute value at most one. The number of such divisors is at most the number of divisors of $Q/q$, hence at most $2\sqrt{Q/q}$ by pairing divisors. This establishes \eqref{eq:zwrpv}.

\smallskip\noindent
\emph{The non-squares.}
The Dirichlet series of a non-principal character converges for $\Re(s)>0$ by partial summation, giving the continuation there. By \eqref{eq:zwrpv} its tail over $n>X$ for the character $\psi_m$ is
\[
 \ll_s \sqrt{8m}\log(16m)
       \left(X^{-\sigma}+\int_X^\infty v^{-\sigma-1}\,dv\right)
 \ll_s X^{1/2-\sigma}\log(2X)=o(1)
\]
uniformly for $m\le X$. In the truncated series even $n$ contribute zero. For odd non-square $n$ the function $m\mapsto(m/n)$ is a non-principal character modulo $n$. Indeed choose a non-square unit at a prime occurring to an odd exponent and the residue one at the other primes. The Chinese remainder theorem gives value $-1$. Subtracting the sum over even $m$ from the unrestricted sum and applying \eqref{eq:zwrpv} twice gives
\[
  \left|\sum_{\substack{m\le X\\m\ {\rm odd}}}(8m/n)\right|
                     \ll \sqrt n\log(2n).
\]
After the factor $(8/n)$ is taken out, the even sum is $(2/n)$ times the sum of $(m/n)$ over $m\le X/2$. Thus the total contribution of these non-squares after averaging is
\[
       \ll \frac1X\sum_{n\le X}n^{1/2-\sigma}\log(2n)
                   \ll_s X^{1/2-\sigma}\log(2X)=o(1).
\] This explains the choice of $X$ as the length of the Dirichlet polynomial. With a length $Y\ge2$ in its place the two bounds, for the tail and for the non-squares, would have orders at most
\[
        X^{1/2}Y^{-\sigma}\log(2X)
    \quad\text{and}\quad X^{-1}Y^{3/2-\sigma}\log(2Y),
\]
respectively, with constants depending on $s$. For $Y=X$ they agree and tend to zero at every fixed point of the open half-strip.

\smallskip\noindent
\emph{The squares.}
For $n=l^2$ with $l$ odd, the symbol is $\one_{(m,l)=1}$. The odd integers in any $2l$ consecutive integers run once through the classes modulo $l$. Thus each complete block has $\varphi(l)$ admissible integers. The last incomplete block contains at most $l$ odd integers. Consequently
\[
 \frac{\#\{m\le X:m\ {\rm odd},\ (m,l)=1\}}
      {\#\{m\le X:m\ {\rm odd}\}}
     =\frac{\varphi(l)}l+O(l/X).
\]
On summing over odd $l\le\sqrt X$ with weight $l^{-2s}$, the error is bounded by a constant times
\[
             \frac1X\sum_{l\le\sqrt X}l^{1-2\sigma}
                         \ll_\sigma X^{-\sigma},
\]
since $\sigma<1$. The tail of the limiting series is $O_\sigma(X^{1/2-\sigma})$ since $\sigma>1/2$. This proves the first equality in \eqref{eq:zwrmoment}. The factor at an odd prime $q$ is
\[
  1+(1-q^{-1})\sum_{j\ge1}q^{-2js}
          =\frac{1-q^{-1-2s}}{1-q^{-2s}} .
\]
Thus the product is the quotient of the Euler products for $\zeta(2s)$ and $\zeta(1+2s)$ with the factors at two removed. Both converge absolutely and are non-zero, which proves \eqref{eq:zwrmoment}. In particular, at the given $s$ some $L(s,\psi_m)$ is non-zero. Since passing from the inducing character to $\psi_m$ only removes Euler factors, the corresponding primitive function is non-zero there as well.
\end{proof}

\subsection{The Riemann Hypothesis for the family}\label{subsec:allfields}

We can now remove the ambiguity left by Theorem~\ref{thm:orders}. If \eqref{eq:inertweak} holds at all sufficiently large inert primes in each field, a zero of $\zeta(s)$ to the right of the critical line would have to be shared by every member of the family, in contradiction to Lemma~\ref{lem:zwrmoment}. This gives the following equivalence.

\begin{thm}\label{thm:allfields}
The following are equivalent.
\begin{enumerate}
\item For every fundamental discriminant $D\ne1$, the inequality
\eqref{eq:inertweak} holds at all sufficiently large inert primes,
with the cutoff and the upper bound allowed to depend on $D$.
\item All zeros in $0<\Re(s)<1$ of $\zeta(s)$ and of every
quadratic Dirichlet $L$-function lie on $\Re(s)=1/2$.
\end{enumerate}
In the first assertion it suffices to fix one admissible cutoff
$B$ in each field. One may equivalently require
\eqref{eq:inertinput} for every admissible cutoff and all
real $X\ge2$ in each field. For the fixed cutoff one may
also replace the constant in \eqref{eq:inertweak} by
$A_{D,\epsilon}p^\epsilon$ for every $\epsilon>0$. Both the
constant and the lower bound for $p$ may depend on $D,B$ and
$\epsilon$.
\end{thm}
\begin{proof}
Suppose the first assertion holds. By Theorem~\ref{thm:orders}, for each $s$ with $1/2<\Re(s)<1$ the orders of $\zeta$ and $L(s,\chi_D)$ at $s$ agree for every $D$. If $\zeta(s)=0$, all $L(s,\chi_{8m_0})$ with $m_0$ odd and square-free would vanish. Every term in the average of Lemma~\ref{lem:zwrmoment} would then be zero. Indeed the Euler products give, for $m=m_0 r^2$,
\[
 L(s,\psi_m)=L(s,\chi_{8m_0})
        \prod_{\substack{q\mid r\\q\nmid 8m_0}}
                       (1-\chi_{8m_0}(q)q^{-s}),
\]
initially for $\Re(s)>1$ and then by continuation. The non-zero limit in \eqref{eq:zwrmoment} excludes this possibility. The field given by the lemma may depend on $s$. In particular, to exclude zeros of $\zeta$ in this region it suffices to assume \eqref{eq:inertweak} for the positive discriminants $8m_0$ with $m_0$ odd and square-free.

In excluding a zero of $\zeta$ we may even omit any fixed finite list of these fields. To see this, fix $m_0$. By the product just displayed,
\[
 \sum_{\substack{r\le\sqrt{X/m_0}\\r\ {\rm odd}}}
     |L(s,\psi_{m_0r^2})|
 \le |L(s,\chi_{8m_0})|
           \sum_{r\le\sqrt{X/m_0}}\sum_{l\mid r}1
 \ll_{s,m_0}\sqrt X\log(2X).
\]
Indeed each extra factor has absolute value at most two, and each subset of the distinct primes dividing $r$ gives a different divisor of $r$. Summing first over $l$ gives the last bound. After division by the number of odd $m\le X$ this tends to zero. Thus infinitely many distinct fields have $L(s,\chi_{8m_0})\ne0$ at the prescribed point. This observation concerns the exclusion of zeros of $\zeta$. To draw the conclusion for a particular $L$-function we use the comparison for its own field.

Thus the order of $\zeta$ in the open right half of the strip is everywhere zero. A second application of Theorem~\ref{thm:orders} gives the same conclusion for each primitive quadratic $L$-function, of either parity. Reflection excludes zeros in the open left half. If a quadratic character modulo $m$ is induced by $\chi_D$, the additional factors are $1-\chi_D(q)q^{-s}$ for $q\mid m$, $q\nmid d$. Their zeros lie on $\Re(s)=0$ by taking absolute values. For a principal character use $\zeta(s)\prod_{q\mid m}(1-q^{-s})$ in the same way. The second assertion follows.

Conversely, assume the second assertion and fix any admissible cutoff $B$ for $D$. On the critical line $K_0(\rho)=|\Phi_f(\rho)|^2$. The triangle inequality in \eqref{eq:signedzeros} gives
\begin{equation}\label{eq:bothbounds}
             |C_{D,\delta}(t)|\le C_{D,+}(0)
                      \qquad(\delta=\pm1,\ t\in\R).
\end{equation}
Thus $C_{D,+}(0)+C_{D,-}(\log X)\ge0$. Both the parity term and the last fraction in \eqref{eq:inertslack} are non-negative. This proves \eqref{eq:inertinput} for every $X\ge2$ and every such $B$, hence the first assertion with $A_D=2c_D$. For the last equivalence a constant upper bound implies the bounds with $p^\epsilon$ at once. In the other direction apply Corollary~\ref{cor:inertgrowth} separately in each field, keeping its cutoff fixed.
\end{proof}

\begin{para}\label{par:familygrowth}
\emph{The growth exponent for the family.} The supremum of $\Delta_D$ over all fundamental discriminants $D\ne1$ is exactly the supremum of $|\Re(\rho)-1/2|$ over all the zeros of $\zeta$ and of the quadratic Dirichlet $L$-functions together. Indeed, by reflection we need only consider points to the right of the line, with the convention that an empty supremum of distances is zero. Unequal orders imply that at least one of the two functions vanishes. Conversely, if $\zeta(\rho)=0$, then Lemma~\ref{lem:zwrmoment} gives a field for which $L(\rho,\chi_D)\ne0$. If $\zeta(\rho)\ne0$ and $L(\rho,\chi_D)=0$, this same $D$ already gives unequal orders. This proves the assertion. By Corollary~\ref{cor:inertgrowth} it is enough to use $J(p)$ at inert primes. We take the limit superior in each field \emph{before} the supremum over fields. Thus no estimate uniform in $D$ is required.
\end{para}

Theorem~\ref{thm:allfields} has the following consequence for the two Weil pairings, expressed in terms of the classes of \S~\ref{par:inversionfamily}.

\begin{cor}\label{cor:familypositive}
Assume \eqref{eq:inertweak} at all sufficiently large inert
primes for each $D$. Then
$\mathcal W_\xi$ and every $\mathcal W_{\xi_D}$ are positive
semidefinite on compactly supported complex functions of
bounded variation. For each such test function $h$ and either choice
$\eta=\xi,\xi_D$, the class $E=Z^\eta(h)$ satisfies
\[
  \mathcal W_\eta(h,h)
      =-E\cdot\overline{\iota^*E}
      =\|E^+\|^2-\|E^-\|^2\ge0,
       \qquad \|E\|^2=-E\cdot\overline E .
\]
\end{cor}
\begin{proof}
By Theorem~\ref{thm:allfields} we have $1-\bar\rho=\rho$ for every zero of either completion. For any two test functions we therefore have
\[
   \mathcal W_\eta(h,l)=\sum_{\eta(\rho)=0}
                  \Phi_h(\rho)\overline{\Phi_l(\rho)} .
\]
This series converges absolutely by \S~\ref{par:hermitian}. In particular the value at $l=h$ is a sum of squared absolute values. The first equality in the assertion is \eqref{eq:eachclass}. Inversion preserves the Hermitian form given by the negative of the intersection form. Its two eigenspaces are orthogonal, since applying it to both arguments multiplies their mixed product by $-1$. Expanding in these two components proves the second equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:introfamily}]
Fix $D$ and the cutoff in the statement. In \S~\ref{par:inertinput} take $X=p$, where $p$ is a sufficiently large inert prime. Since the heights are $1,\sqrt p$ and the starting points are $0,\log p$, the right side of \eqref{eq:introliu} is
\[
 C_D(L)+p e^{-\log p}C_D(L)=2c_D .
\]
Thus \eqref{eq:inertweak} holds with $A_D=2c_D$. We can make this choice for each field separately, as required in the first assertion of Theorem~\ref{thm:allfields}. The second assertion gives the Riemann Hypothesis for $\zeta(s)$ and all quadratic Dirichlet $L$-functions. The positivity assertion follows from Corollary~\ref{cor:familypositive}.
\end{proof}

\begin{para}\label{par:closing}
In particular $|C(t)|\le g_0$ by \eqref{eq:bothbounds}. This recovers the sign in Corollary~\ref{cor:zwlsign} and, by \eqref{eq:zwgliu} and $L+4C_K(L)=g_0+\log(32/27)$, the interval inequality at all split primes of $\Q(\sqrt2)$. In Section~\ref{sec:liu} we used the units of this one field. Here we used the family to exclude a common zero. In both arguments the surface gives the two squared lengths and the arithmetic inequality needed for their comparison is the indicated case of \cite[Thm.~2.1]{Liu}.
\end{para}

\subsection*{Disclosure}
The author conceived the project, formulated its principal
mathematical questions and directed the investigation.
ChatGPT (OpenAI) played a substantial role in developing the
mathematical arguments, working out the proofs and drafting the
manuscript. Claude (Anthropic) helped reorganize the exposition
and check the references. The author edited the manuscript and
takes responsibility for its contents.

\end{document}